\documentclass[11pt,a4paper]{article}
\usepackage[width=160mm,top=24mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Gibbs measures and spontaneous polarization in the symmetric eight-vertex model},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Equilibrium statistical mechanics on the square lattice}}

\numberwithin{equation}{section}
\newtheorem*{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\TV}{\mathrm{TV}}
\allowdisplaybreaks[2]
\title{\bfseries\LARGE Gibbs measures and spontaneous polarization\\
  in the symmetric eight-vertex model}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}}
  \and Peiwei Wu}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
For strictly positive symmetric eight-vertex weights on the square lattice,
the arrow Gibbs law is unique if the largest weight is at most the sum
of the other three. Otherwise there are exactly two extremal laws,
exchanged by reversal, with relative polarizations given by the two
signs of the Baxter--Kelland product. In the ordered region, reference
boundary arrows select the positive law with exponentially small error
on a growing square. We also determine the limiting mixture of the two
laws on even \(N\times N\) tori with real fields \(h_N\to0\) in the
reference direction whenever \(N^2h_N\) converges in the extended real
line. In the disordered region the influence of arbitrary admissible
exteriors decays exponentially across a macroscopic buffer. We derive the one-point equations on a common
Schmidt space and pass from cylinder spectra to plane Gibbs laws by
annular comparison and entropy. At equality we use a pressure derivative
and a height comparison.
\end{abstract}

\section*{The arrow law and its order parameter}
\markboth{Gibbs measures and spontaneous polarization}{}
\pdfbookmark[1]{The arrow law and its order parameter}{intro}
A row transfer matrix describes a cylinder. Which states can be seen at
the center of a large square whose boundary arrows are chosen arbitrarily?
Even a precise count of the largest eigenvalues leaves this question open.
We address it for the zero-field eight-vertex model, keeping the arrows as
the physical variables throughout the classification.

Give a right or up arrow on \(\mathbb Z^2\) the sign \(+1\) and the reverse
arrow the sign \(-1\). At a vertex let \(L,D,R,U\) be the signs on its left,
lower, right and upper edges. The vertex is legal if \(LRDU=1\).
With columns indexed by \((L,D)\), rows by \((R,U)\) and both pairs
ordered \(++,+-,-+,--\), the weight matrix is
\[
 R=\begin{pmatrix}
 a&0&0&d\\0&b&c&0\\0&c&b&0\\d&0&0&a
 \end{pmatrix},\qquad a,b,c,d>0.
\]
How much does a small square tell us about order? Fix the exterior
arrows of a \(2\times2\) square of vertices to a pure pattern of
type \(c\), namely the reference pattern \(\omega^0\) defined below,
in which every vertex has type \(c\). At each corner
the two internal arrows must either both agree with the pattern or
both disagree. Thus all four have the same relative sign \(\epsilon_e\).
Reversing all four changes two vertices to type \(a\) and two to
type \(b\). The only two legal fillings have weights \(c^4\) and
\(a^2b^2\), so on any internal edge
\(\mathbb E\epsilon_e=(c^4-a^2b^2)/(c^4+a^2b^2)\).
This gives \(63/65\) at \((1,2,4,1)\) and \(621/629\) at \((1,2,5,1)\).
Both means are close to one. Yet as the square grows around the edge,
the first tends to zero and the second to a strictly positive limit.

A Gibbs measure, or Dobrushin--Lanford--Ruelle (DLR) law, is supported
on legal configurations. Given the exterior of any finite edge set, its
conditional probabilities are proportional to the product of weights
at all incident vertices. Extremality refers to the entire convex set
of these laws. For \(Q_n=[-n,n]^2\cap\mathbb Z^2\) the exterior enters
the law of the internal edges only through the stubs, the edges with
just one endpoint in the square. We hold their arrows fixed and call
the exterior admissible if it permits a legal filling.

The zero-field torus gives the opposite impression. On every finite
torus reversal forces each arrow mean to vanish, for either choice of
weights. A boundary can thus break reversal symmetry in a finite box
even when its effect disappears in the plane, while a zero torus mean
can conceal two distinct pure states.

Strict positivity matters here. At \(d=0\) even the configuration with
all arrows pointing right or up is frozen. To treat all four possible
dominant weights together we multiply the arrows, including the boundary
arrows, by a pure pattern. This simply permutes the vertex types and
their weights.

\begin{mainthm}
Let \(S=a+b+c+d\) and \(M=\max\{a,b,c,d\}\). Every extremal arrow law has
periods \((1,1)\) and \((1,-1)\). The following statements hold without
any symmetry assumption on the exterior.
\begin{enumerate}
\item \textup{Disordered and critical weights.}
If \(2M\le S\), there is a unique arrow DLR law. If \(2M<S\), write
\(\mu_n^\tau\) for the square law with admissible exterior \(\tau\).
For \(r=\lfloor n/4\rfloor\) and \(E(Q_r)\) the internal edges of \(Q_r\),
\[
 \sup_{\tau,\tau'}\left\|
   \left.\mu_n^\tau\right|_{E(Q_r)}
       -\left.\mu_n^{\tau'}\right|_{E(Q_r)}\right\|_{\TV}
       \le C e^{-\kappa n}.
\]
Here \(C,\kappa>0\) depend only on the weights. More generally, for
\(0\le r<n\) the left side is at most \(C'(n+1)e^{-\kappa'(n-r)}\)
with weight-dependent constants. At equality uniqueness implies
uniform convergence on each fixed finite window.
\item \textup{Ordered weights.}
If \(2M>S\), exactly two arrow laws are extremal. Reversing every arrow
exchanges them. Every Gibbs law is a unique mixture of the two, including
every subsequential limit from arbitrary admissible exteriors varying
with the volume.
\item \textup{Polarization and selection for \(2M>S\).}
Multiply by a pure pattern as in Section~\ref{sec:III1} to put the
dominant weight at \(c\), and use \(a,b,c,d\) for the resulting weights.
For an edge from \((i,j)\) in coordinate direction \(1\) or \(2\), set
\[
 \omega^0_{(i,j),1}=-(-1)^{i+j},\qquad
 \omega^0_{(i,j),2}=(-1)^{i+j},\qquad
 \epsilon_e=\omega_e\omega^0_e .
\]
In these relative arrows the extremal laws \(\mu_+,\mu_-\) are translation
invariant. The square laws with every stub fixed to \(\omega^0\)
converge to \(\mu_+\) with total variation error \(O(e^{-\kappa n})\)
on \(E(Q_{\lfloor\delta n\rfloor})\) for some \(\delta,\kappa>0\)
depending only on the weights. On the even \(N\times N\) torus give a
configuration the additional factor \(\exp(h\sum_e\epsilon_e)\).
For each fixed edge in either direction,
\begin{align*}
 \mathbb E_{\mu_+}\epsilon_e
 &=-\mathbb E_{\mu_-}\epsilon_e
 =\lim_{h\downarrow0}\lim_{\substack{N\to\infty\\2\mid N}}
        \mathbb E_{N,h}\epsilon_e
 =\mathcal P,\\
 \mathcal P
 &=\prod_{j\ge1}\left(\frac{1+q^j}{1-q^j}
                       \frac{1-x^{2j}}{1+x^{2j}}\right)^2 .
\end{align*}
For each \(h>0\) the torus laws converge locally. Their limits
converge to \(\mu_+\) as \(h\downarrow0\).
With \(s(v)=-i\,\mathrm{sn}(iv,k)\), \(I=K(k)\) and
\(I'=K(\sqrt{1-k^2})\), the unique parameters \(0<k<1\) and
\(0<u<\lambda<I'\) satisfy
\begin{align*}
 a:b:c:d&=s(\lambda-u):s(u):s(\lambda):
                k\,s(\lambda)s(u)s(\lambda-u),\\
 q&=e^{-\pi I'/I},\qquad x=e^{-\pi\lambda/(2I)} .
\end{align*}
\end{enumerate}
\end{mainthm}

Since \(0<q<x^2<1\), every factor in the product is less than one and
the sum of its absolute logarithms converges. Thus \(0<\mathcal P<1\).
The symbol \(P\) without calligraphic font will denote a half-period.

The frozen example at \(d=0\) follows directly from the matrix.
Equal incoming signs \(L=D\) then force \(R=U=L\). With all horizontal
arrows pointing right and all vertical arrows pointing up on the
boundary, this rule determines the filling successively from the
southwest. This configuration and its reversal give distinct laws
both for \(a=b=c=1\) and for \(a=b=1,\ c=2\).

After moving the dominant weight to \(c\), a \emph{positive stub} has
\(\omega_e=\omega_e^0\), equivalently \(\epsilon_e=+1\). The law
\(\mu_L^{\omega^0}\) fixes every stub of \(Q_L\) this way.
The external field \(h_{\mathrm{ext}}\), denoted by \(h\) in the theorem
and Section~\ref{sec:III5}, couples to the same relative signs.

\paragraph{Fields on the scale of the inverse volume.}
The theorem takes the thermodynamic limit at fixed positive field
before sending the field to zero. A further conclusion in the ordered
region describes what happens when the two limits are taken together.
If real \(h_N\to0\) and \(N^2 h_N\to s\) in the extended real line,
the local limit on the even square tori is
\[
 p_s\mu_++(1-p_s)\mu_-,\qquad
 p_s=\frac{1+\tanh(2s\mathcal P)}2 .
\]
Since \(s\mapsto p_s\) is strictly increasing and the two laws differ,
local convergence for \(h_N\to0\) is equivalent to convergence of
\(N^2 h_N\) in the extended real line. The positive phase is selected
precisely when \(N^2 h_N\to+\infty\). The factor two counts edges per vertex.
The hyperbolic tangent is the familiar two-phase profile of finite-size
scaling \cite{BK90}. Here a trace estimate at zero field gives the two
masses throughout the ordered region. For fixed positive field,
Section~\ref{sec:III5} also bounds the sum of squared local boundary
effects by the perimeter. In particular the limiting law is the only
periodic field Gibbs law.

\subsection*{Earlier work and the choice of state}
Baxter solved the zero-field model by commuting transfer matrices
\cite{B71,B72} and studied the asymptotically degenerate maximum
eigenvalues and interfacial tension \cite{B73}. His eigenvector
calculation \cite{Beig} also links the row to the anisotropic Heisenberg
chain. The spontaneous order
discussed by Barber and Baxter \cite{BB73} and the arrow polarization
of Baxter and Kelland \cite{BK74} must be distinguished. In the face
representation a single arrow is a product of two adjacent spins.
A simultaneous change of all face signs leaves every arrow unchanged.
Our observable is the staggered electric polarization of
\cite[Chapter~10, especially pp.~244--245]{B82}.

Jimbo, Miwa and Nakayashiki \cite[Sections~1--2]{JMN} derived the product
from proposed difference equations for correlation functions.
Quano \cite[Section~5]{Quano} recovered the product at \(n=2\) in the
\(\mathbb Z_n\)-Baxter model, assuming analyticity for uniqueness.
Lashkevich and Pugai \cite[Section~5.3]{LP} obtained it by a free-field
construction. Sant'Ana~\cite[Section~III and Appendix~C]{SA} starts
from the product to express the order parameter in the couplings of
the \(XYZ\) chain. To make the one-point argument apply to a plane Gibbs law
one needs both the normalization of the exchange equations and the
identification of the state whose expectation they compute.

The fixed-stub and even-torus formulations used here are those of
Ma~\cite{Ma}. Bai~\cite{Bai} proves the fixed-stub formula for
\((a+b+d)/c<1/48\). In the field supplement, Theorem~A gives existence
and independence of \(u\) throughout the principal regime at fixed
\(k,\lambda\). Theorem~B evaluates the field limit for the whole family
if some \(u\) meets the same bound. The ordered example from our
four-vertex square belongs to a family for which this never happens.
Indeed, the family through \((1,2,5,1)\) has invariant \(C_0\) of
Section~\ref{sec:I5} equal to \(21/4\). Hence
\(c^2+d^2=(a+b)^2+2(C_0-1)ab\le(25/8)(a+b)^2\)
and \((a+b)/c\ge\sqrt{8/25}\).
We use the elliptic conventions, local triangularization and disk
polynomial argument of Bai. We give the calculations here, including
the estimates for the other eigenlines and the passage to the full
ordered region. In particular the calculation of the product below
does not assume the difference equations or a pressure formula.

\subsection*{From a cylinder to a square}

A signed seam illustrates the difficulty of reading a boundary
expectation from the spectrum. In the convention of Section~\ref{sec:I},
\(T_Z\) exchanges the two reversal spaces. Thus \(\langle v,T_Z v\rangle=0\)
for every reversal eigenvector \(v\), even though the row has two
large singular values. The two-dimensional sum of the leading
eigenlines splits into one direction of each reversal sign.
We count the lines of the ordinary positive transfer separately from
those testing the lift to face spins.

Even for the ordinary row, spectral separation describes a cylinder
with time to equilibrate in the long direction. A boundary in the plane
can give exponentially small weight to the leading lines. We use short
annuli to prove periods for every extreme law, then entropy of a
reflected band to recover the relevant cylinder probabilities with
bounded endpoint vectors.

A second difficulty is already present at a single cut. Consider a
pinned square with a mark on one row. Cutting immediately above and
below that row gives partition vectors \(H(x),K(y)\) at the lower and
upper words. Cutting the row on either side of an interval leaves
exterior pieces \(L_a,R_b\) at carrier signs \(a,b\), evaluated at the
corresponding parts of \(x,y\). For a marked contraction \(S^{[E]}_{b a}\)
of the interval the normalized expectation is exactly
\[
 \frac{\sum_{x,y,a,b}H(x)K(y)L_a S^{[E]}_{b a} R_b}
      {\sum_{x,y,a,b}H(x)K(y)L_a S_{b a} R_b}.
\]
Here the mark multiplies by its edge sign and every shared sign is summed once. Splitting
either row piece again and summing its new carrier gives the same denominator, by partitioning
legal fillings by that sign. Inserting a mark on the shared word uses the same formula. The
identity holds before any bulk rescaling. It also explains why a lower bound on the real
pressure alone gives insufficient information about this ratio.

In the infinite row, cutting off one more site must likewise leave
the normalization unchanged. In particular the two orientations of
the contraction must use the same normalization at the cut.
A common Schmidt decomposition gives this normalization. The passage
to a pinned square then uses a moving defect in a positive dual system,
without any holomorphic continuation of the pinned-square denominator.

The interval transport, annular comparison, band entropy and multiscale
coupling adapt arguments of Peng and Wu
\cite[Sections~7--11, 17--18 and 21--24]{PW}. The spectral transport
follows Hastings and Wen~\cite{HW} and Bachmann, Michalakis, Nachtergaele
and Sims~\cite{BMNS}. We give the needed estimates and limiting arguments
for this tensor. The critical spin and height constructions are discussed
in Section~\ref{sec:V4}. The finite calculations at the end are independent
checks.

\subsection*{Proof guide}
\pdfbookmark[2]{Proof guide}{guide}
Section~\ref{sec:I} separates the leading lines for the four seams and
establishes the Hamiltonian gap. In Section~\ref{sec:II} we follow
the two aligned rows along a gapped path and compute their polarizations
\(\pm\mathcal P\). Section~\ref{sec:III} recovers the diagonal periods,
shows that one face row determines the plane law and carries that row
to the symmetric point. Folding a band there gives the ordered
classification, from which we derive the two field limits.

Section~\ref{sec:IV} turns decay across a straight gap into exponential
mixing under arbitrary admissible exteriors. Applied away from the
dual defects, this gives selection by positive stubs in
Section~\ref{sec:IV6}. At equality, Section~\ref{sec:V} uses the same
reduction to the symmetric point without assuming a critical spectral gap. A pressure
derivative and the ordered polarization settle nonnegative four-spin
coupling. For negative coupling the remaining question is the vanishing
of a wired product mean, proved by the height comparison in
Section~\ref{sec:V5}.

\section{The massive strip}\label{sec:I}

We use the elliptic normalization of the pressure calculations in
\cite{Bai,BaiP}. The scalar construction of \cite{BaiP} addresses the
pressure in the principal region. For the Gibbs problem we need the
ordinary row, the signed row that enters the face lift, and the seams
obtained on passing to dual variables. A test on one alternating vector
can miss entire eigenspaces. We therefore construct height words spanning
the row space and use a maximum principle for the logarithm of a
four-component norm. This gives an estimate on every eigenline for
all four seams without a completeness hypothesis for Bethe vectors.

\subsection{Normalized rows and the four seams}\label{sec:I1}

We choose a common normalization for which a sweep is unitary at one
edge of the strip and unitary with the carrier reversed at the other.
Interpolation will then bound every fixed-carrier matrix element in
the interior, independently of the length of the row.

In elliptic coordinates write
\(P=\pi I'/(2I),\ \gamma=\pi\lambda/(2I),\ g=\gamma/2,\ t=\pi u/(2I),\ q=e^{-2P},\
x=e^{-\gamma}\), where \(P\) is a half-period. Fix \(0<\gamma<P\).
The functions we need are
\[
 B(r)=\theta_4(ir,q),\quad H(r)=-i\theta_1(ir,q),\quad
 E=H/B,\quad h=HB,\quad y=t-g.
\]
Then \(E(t)=\sqrt{k}\,s(u)\). In the original arrow basis set
\[
 (a,b,c,d)=(E(\gamma-t),E(t),E(\gamma),abc),\qquad
 \widehat R=\sigma R,\quad \sigma=B(\gamma)B(t)B(\gamma-t)/B(0).
\]
Here the first three entries determine the fourth. The logarithmic
scales for the gate and for its entire representative are given by
\[
 f(t)=\sum_{j\ge1}\frac{(x^{2j}-q^j)^2(1+x^{2j}-e^{-2jt}-x^{2j}e^{2jt})}
 {j x^{2j}(1-q^{2j})(1+x^{2j})},\qquad
 L(y)=\log|\sigma c|+\Re f(t).
\]
The normalized gate is \(e^{-f} R/c\). In coordinates staggered by
the reference arrows of the theorem its matrix before multiplication
by \(e^{-f}\) is
\[
 U(t)=\begin{pmatrix}1&0&0&B_1\\0&D&A&0\\0&A&D&0\\B_1&0&0&1\end{pmatrix},
 \quad A=a/c,\quad B_1=b/c,\quad D=ab .
\]
Write \(X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
for spin flip and \(Z=\operatorname{diag}(1,-1)\) for the sign matrix.
Fix an even number \(N\) of sites. Closing the horizontal carrier by
a trace against \(W=X^p Z^r\), \(p,r\in\{0,1\}\), gives the normalized
staggered row \(T_W(t)\).

More explicitly, for a bottom word \(d=(d_1,\ldots,d_N)\) and top word \(u=(u_1,\ldots,u_N)\),
\[
 (T_W)_{u,d}=\sum_{\ell_0,\ldots,\ell_N=\pm1}
 W_{\ell_0,\ell_N}\prod_{j=1}^{N}
       (e^{-f(t)}U(t))_{\ell_j u_j,\ell_{j-1}d_j}.
\]
Thus \(p\) changes the carrier at closure and \(r\) inserts a sign. In particular
\(T_W(t+i\pi)=(-1)^p T_W(t)\), by telescoping the carrier signs. These two seam bits serve a
different purpose from the two winding signs of a face lift.

\begin{theorem}[Spectral separation in the massive strip]\label{strip}
Let \((P,\gamma)\) range in a compact subset of \(0<\gamma<P\), and let \(t\) range in a closed
interior substrip of \(0<\Re t<\gamma\), a positive distance from both edges. For all
sufficiently large even \(N\) there are two leading lines for \(p=0\) and none for \(p=1\). The
leading eigenvalues have modulus \(1+O(e^{-bN})\). Every other modulus is at most \(1-\eta\),
with \(b,\eta>0\) uniform.

For \(p=0\) the leading space has even down-arrow parity and contains one dimension of each
reversal sign. For \(r=1\) the row exchanges the reversal spaces. In the untwisted staggered
row both lines have shift eigenvalue \(+1\), and both eigenvalues equal \(1+O(e^{-b'N})\). The
same exponential estimate holds for each fixed positive-order derivative of the error on
interior compacta and at the regular point \(0\).
\end{theorem}

Here parity and reversal mean the eigenvalues of \(Z^{\otimes N}\) and \(X^{\otimes N}\). The
lines in the spectral assertion are common eigenlines of the transfer family. When the seam
anticommutes with reversal the assertion about reversal concerns their sum. We first prove the
analytic identities used in Sections~\ref{sec:I2}--\ref{sec:I4}. The count, and then the local
Hamiltonian, are obtained in Section~\ref{sec:I5}.

\subsubsection*{Jacobi functions and their periods}

The elementary Jacobi identities used below can be checked from
\[
 \begin{aligned}
 H(v)&=q^{1/4}C(e^v-e^{-v})\prod_{m\ge1}(1-q^{2m}e^{2v})(1-q^{2m}e^{-2v}),\\
 B(v)&=C\prod_{m\ge1}(1-q^{2m-1}e^{2v})(1-q^{2m-1}e^{-2v}),\qquad
 C=\prod_{m\ge1}(1-q^{2m}).
 \end{aligned}
\]
In particular \(H(v+P)=e^{P/2+v}B(v),\ B(v+P)=-e^{P/2+v}H(v)\),
\(h(v+P)=-e^{P+2v}h(v)\). The only zeros of \(h\) are simple, on \(P\mathbb Z+i\pi\mathbb Z\).

To relate these functions to the elliptic integrals, we may start
with arbitrary \(P>0\). The product shows that \(E\) is odd with
\(E(v+P)=-1/E(v)\), \(E(v+i\pi)=-E(v)\) and simple zeros at
\(2P\mathbb Z+i\pi\mathbb Z\). With \(c_0=E'(0)>0\),
\[
 (E'/c_0)^2=1+T E^2+E^4 .
\]
Indeed, on subtracting \(1+E^4\) from the left and dividing by \(E^2\)
we obtain an elliptic function. Oddness removes the apparent poles
at zeros, and reciprocal symmetry removes those at poles. The quotient
is therefore constant.

The turning point on the imaginary axis determines this constant.
By symmetry \(v\mapsto-iE(iv)\) has zero derivative at \(v=\pi/2\).
Writing \(r_0=-iE(i\pi/2)>0\) for its value there, we get
\(T=r_0^2+r_0^{-2}\). Necessarily \(r_0<1\). Equality would mean
reaching an equilibrium of the differentiated equation in finite
time, and \(r_0>1\) would require crossing an interval where the
squared derivative is negative. An earlier turning point is also
impossible, since reflection there would give a zero before \(i\pi\).
With \(k=r_0^2\), integration to the imaginary turning point and to
the real pole gives respectively
\[
 c_0\pi/2=\sqrt k\,K(k),\qquad c_0 P=\sqrt k\,K(\sqrt{1-k^2}).
\]
The substitutions are \(-iE=\sqrt k\sin\theta\) and \(E=\sqrt k\tan\theta\). The ratio of these
integrals is strictly monotone with full range, by their defining integrands. Uniqueness of the
analytic solution at zero of the differential equation for Jacobi's sine now proves the stated
dictionary. We use \(K(k)=\int_0^{\pi/2}(1-k^2\sin^2 v)^{-1/2}dv\).

We use the addition identity
\[
 E(l+j)E(m+j)[1+E(l)E(m)E(j)E(l+m+j)]
 =E(l)E(m)+E(j)E(l+m+j).
\]
The difference of the two sides is elliptic in \(j\). At \(P,P-l-m\)
the coefficient of the polar factor vanishes and at \(P-l,P-m\) the
bracket vanishes, modulo \(2P,i\pi\). Hence the difference is constant
and its value at zero is zero. Dividing \(B(0)^2 B(v+w)B(v-w)\) by
\(B(v)^2B(w)^2\) gives an even elliptic
function of \(v\) with only a double pole at \(P\) modulo these periods, hence affine in
\(E(v)^2\) by subtracting the principal part. Evaluation at \(0,P-w\) gives
\(B(0)^2 B(v+w)B(v-w)=B(v)^2B(w)^2-H(v)^2H(w)^2\).

\subsubsection*{Commutation and the two unitary boundaries}

The Yang--Baxter identity is
\(R_{12}(t-s)R_{13}(t)R_{23}(s)=R_{23}(s)R_{13}(t)R_{12}(t-s)\).
For the original basis write \((a,b),(a',b'),(a'',b'')\) for the first two weights at
\(t,s,t-s\). With \(D_0=1+b''ab'c\), the three identities needed are
\[
 a''bD_0=b''a+cb',\quad a''a'D_0=b''b'+ac,\quad ba'D_0=ab'+b''c.
\]
They are the addition identity with common four arguments \(t-s,\gamma-t,s,\gamma\) and
different choices of the singled-out summand. The three remaining upper entries of the skew
difference in the even block are proportional to
\[
 b(b''b'+ac)-a'(b''a+cb'),\quad
 a''(ab'+b''c)-b(b''b'+ac),\quad
 a''(ab'+b''c)-a'(b''a+cb').
\]
These vanish by cross multiplication, and reversal gives the odd block.

In the staggered identity the initial gauges \((-,+,-)\) on the
three legs ensure that the two incoming gauges at each crossing are
opposite and both change sign. Either order gives the same final gauges.
Each transformed gate is \(cU\) and commutes with \(W\otimes W\).
The intertwiner is invertible for generic differences since at zero
it is a nonzero multiple of swap. Sliding it through the two rows
and taking the carrier traces proves commutation there, hence everywhere
by continuation.

Transposing vertical legs in the original basis gives the complementary parameter conjugated by
\(X\) on the carrier. Denoting the normalized rows in the original convention by
\(T^{\mathrm{orig}}_W\), we have \(T^{\mathrm{orig}}_W(t)^{\mathsf T}=(-1)^r
T^{\mathrm{orig}}_W(\gamma-t)\). In staggered coordinates there is no sign. These real-analytic
families are simultaneously unitarily diagonalizable, including for complex arguments.
Staggering conjugates rows by an alternating product of flips and multiplies on one side by
total reversal, up to a seam sign. Hence the singular values agree in the two conventions.

At \(t=i v\), the normalized local map is unitary. Indeed \(B_1\) is imaginary and
\(|A|^2(1-c^4B_1^2)=1-B_1^2=\exp(2\Re f(iv))\).
The first identity follows from addition, the last by taking logarithms of
\(H(\gamma+t)H(\gamma-t)B(0)^2/(H(\gamma)^2 B(t)^2)\).
In detail the coefficient of \(1-\cos(2jv)\) in the real logarithm is
\(2(x^{2j}+q^{2j}x^{-2j}-2q^j)/(j(1-q^{2j}))\) by the products. At the opposite edge the
partial transpose in the carrier is the gate at the complementary parameter. Thus a sweep there
is unitary when read with the carrier running in the opposite direction. Each fixed-carrier
matrix element of an open sweep has norm at most one throughout the strip, by interpolation
between these two unitaries. Periodicity of norms in the imaginary direction justifies the
maximum principle. Consequently all normalized cyclic rows have norm at most 2. Equivalently
the entire row made with \(\widehat R\) has norm at most \(2e^{NL(y)}\).

All these statements use the same bulk normalization. Indeed \(f(t)=f(\gamma-t)\), \(f(0)=0\),
and its defining series is locally normally convergent across both edges. A closed collar of
sufficiently small width works on each compact set of \((P,\gamma)\). In particular the local
tensors and each fixed-carrier sweep are holomorphic throughout the closed strip in this sense.

\subsection{A spanning family of height words}\label{sec:I2}

The norm bound gives the same upper estimate on every eigenline.
To determine which lines can approach the leading exponential scale
we need a functional relation
with a test vector that does not vanish on the line in question.
For each member \(\ell\) of a suitable common orthonormal basis of
left eigenvectors of the row formed with \(\widehat R\) in the
original basis, write \(\Lambda(y)\) for its eigenvalue. We shall
construct a nonzero four-component entire function \(Q\) satisfying
\begin{equation}\label{eq:I1}
 \begin{aligned}
 \Lambda(y)Q(y)&=M\{\alpha h(g-y)^N Q(y+\gamma)
                   +\beta h(g+y)^N Q(y-\gamma)\},\\
 M&=\operatorname{diag}(M_0,(-1)^r M_0),\qquad
 M_0=\begin{pmatrix}0&1\\ (-1)^p&0\end{pmatrix},\\
 |\alpha|&=|\beta|=1,\qquad \alpha\beta=\det W .
 \end{aligned}
\end{equation}
The needed automorphy in norm is
\begin{equation}\label{eq:I2}
 \|Q(y+P)\|=e^{N(P/2+\Re y)}\|Q(y)\|,\qquad
 \|Q(y+i\pi)\|=\|Q(y)\| .
\end{equation}
The first pair handles the anticommuting total sign at a spin-flip seam. Adjoining the reversal
pair makes the norm transform already at the half-period, a point needed for the maximum
principle.

The first carrier basis vector must return to its initial line after
passage through the seam. For steps \(\delta_j=\pm1,\ 0\le j<N\)
of sum \(m\), let \(v_{j+1}=v_j+\delta_j\gamma\). The four choices
of seam \(I,Z,X,XZ\) lead to the following initial heights. For the
identity seam \(v_0\) is free with \(m=0\). For the remaining three
seams the values are, respectively,
\[
 -m\gamma/2,\qquad (P-m\gamma)/2,\qquad (P+i\pi-m\gamma)/2 .
\]
With \(b_0=pm/2\) and \(r_j=v_j+\delta_j(\gamma-t)\) we take
\[
 V(y)=e^{b_0 y}\bigotimes_{j=0}^{N-1}(B(r_j),(-1)^{j+1}H(r_j))^{\mathsf T},
 \quad Q=(\ell V,\ell Z^{\otimes N}V,\ell X^{\otimes N}V,\ell (XZ)^{\otimes N}V)^{\mathsf T}.
\]
The role of the height steps is seen in the carrier basis with columns
\((1,s_j)^t,(0,1)^t\), where \(s_j=(-1)^j
E(v_j)\). On the indicated
input spin column the lower-left block vanishes. Omitting the exponential,
the two diagonal outputs are the spin columns at \(y+\gamma,y-\gamma\),
respectively, acted on by \(Z\) and multiplied by
\[
 h(\gamma-t)B(v_{j+1})/B(v_j),\qquad h(t)B(v_j)/B(v_{j+1}).
\]
For example, before multiplication by \(\sigma\) the lower-left block is
\(\left(\begin{smallmatrix}bs_j-s_{j+1}a&c-s_{j+1}ds_j\\
d-s_{j+1}cs_j&as_j-s_{j+1}b\end{smallmatrix}\right)\).
The addition identity gives the cancellation in this block and the
ratios of the output entries. To recover the first scalar coefficient
as well, we use
\[
 1-E(t)E(\gamma)E(v)E(v+\gamma-t)=
 \frac{B(v-t)B(v+\gamma)B(0)B(\gamma-t)}
 {B(v)B(v+\gamma-t)B(t)B(\gamma)} .
\]
Indeed both sides are elliptic in \(v\) with periods \(2P,i\pi\),
zeros at \(P+t,P-\gamma\) and poles at \(P,P-\gamma+t\). The value at
zero fixes the constant. Here the argument is \(v=\delta_j v_j\).
The corresponding identity for the second coefficient is
\[
 1-E(\gamma-t)E(\gamma)E(v+\gamma)E(v+\gamma-t)
 =\frac{B(v)B(v+2\gamma-t)B(0)B(t)}
 {B(v+\gamma)B(v+\gamma-t)B(\gamma-t)B(\gamma)},
\]
by the first identity with argument \(-v-\gamma\) and parameter
\(\gamma-t\). To check the column ratios, write
\(z=E(v),z'=E(v+\gamma),w=E(v+\gamma-t)\). Vanishing of the lower-left
block amounts to \(bz+az'=w(c+dzz')\) and \(d+czz'=w(az+bz')\).
After the common sign \((-1)^j\delta_j\) is removed, the diagonal
ratios are \((cz-bw)/(a-dzw)\) and \((cz'-aw)/(b-dz'w)\), respectively
\(E(v-t)\) and \(E(v+2\gamma-t)\). Each identity follows by oddness
from the four-argument addition rule.

With the exponential restored in \(V\), the choice of initial height
ensures that the seam takes the final first basis column to a multiple
of the initial one. Telescoping gives
\(\alpha=e^{-b_0\gamma}(W(B(v_N),H(v_N))^t)_1/B(v_0)\), of modulus
one by the shifts. The determinant of the triangular seam then gives
\(\beta=\det W/\alpha\). Projecting the diagonal paths against \(\ell\)
and its three transforms yields \eqref{eq:I1}, since total sign and
total flip multiply the eigenvalue by \((-1)^p\) and \((-1)^r\),
respectively. Meromorphic
calculations at exceptional arguments are interpreted by continuity. Under \(y\mapsto y+P\)
each column changes by \(XZ\) up to a scalar of modulus \(e^{P/2-\delta_j\Re r_j}\). The four
components are permuted up to signs and the shared factor. Since
\(\sum\delta_j v_j=m v_0+\gamma(m^2-N)/2\) and \(\Re(m v_0+m^2\gamma/2)=b_0P\), this proves the
real shift in \eqref{eq:I2}. The imaginary shift is immediate by total sign.

\subsubsection*{Completeness of the test family}

To ensure a nonzero projection on each line we first prove spanning
at generic parameters. At \(\gamma=0\), with \(t\) fixed and generic,
each factor after the fixed alternating signs is one of the two
columns at \(v_0\pm t\). For a nonidentity seam the two columns are
independent and every word occurs.

The identity seam allows only balanced words, but now both \(v_0,t\)
vary freely. Indeed \(v_0+t\) and \(v_0-t\) are independent, and the
two projective ratios range over open sets as values of the same
nonconstant meromorphic function. A functional vanishing on the
balanced products thus vanishes by polynomial continuation for columns
\((1,z),(1,w)\) with arbitrary \(z,w\), hence for arbitrary columns.
The span is invariant under simultaneous \({\mathrm{GL}}_2\) and
contains the entire weight-zero space, so it is the whole tensor power.
For an elementary verification, the total raising map from weight \(j\)
onto weight \(j+1\) for \(j\ge N/2\) is surjective. Its adjoint is
injective there by the commutator of total raising and lowering. Spin
reversal handles the other weights.

A finite spanning minor persists generically by analyticity. At an
exceptional parameter the minor may vanish, but for \eqref{eq:I1} we
need only a limiting eigenbasis with nonzero test functions. At fixed
width we take limits of the common eigenbases, normalizing each \(Q\)
by its maximum norm on a fundamental cell with fixed corner. By
\eqref{eq:I2} these functions form normal families with nonzero limits.
The scalar phases range over a compact set as well. This accounts for
the full spectrum with multiplicity.

\subsection{The logarithmic potential on visible eigenlines}\label{sec:I3}

Fix a compact interior substrip and take one imaginary period. A line
whose normalized modulus stays below \(1/2\) there already has the
separation we seek. We call a line \emph{visible} if it reaches at
least this value somewhere in the prescribed substrip. The parameters
may vary in a compact subset of \(0<\gamma<P\), with a convergent
subsequence understood. On visible lines we have
\begin{equation}\label{eq:I3}
 N^{-1}\log|\Lambda|\longrightarrow L\quad\text{in }L^1_{\mathrm{loc}}(-g<\Re y<g).
\end{equation}
Indeed the nonnegative superharmonic function
\(\log 2+NL-\log|\Lambda|\) is bounded at the point witnessing
visibility. Mapping the strip to a disk centered at this point and
integrating circular means gives a bounded integral on compacta,
uniformly under the indicated parameter variations.

To compare \(N^{-1}\log\|Q\|\) with a potential, we want their
difference to be periodic and subharmonic away from the translates
of the central line. The increments in \eqref{eq:I2} suggest averaging
the logarithm of \(h\) along that line. The density below is chosen
so that the two shifted terms in \eqref{eq:I1} balance on it on the
exponential scale. Let
\[
 \rho(w)=\frac1\pi\sum_{m\in\mathbb Z}\frac{e^{2imw}}{\cosh(m\gamma)},\qquad
 J(z)=\frac12\int_{-\pi/2}^{\pi/2}\log|h(z-iw)|\rho(w)\,dw .
\]
The density is positive and has mass one. Indeed it is the periodization
of \(\gamma^{-1}\operatorname{sech}(\pi w/\gamma)\). The Fourier
transform is obtained by integrating \(e^{i\xi z}/\cosh
z\) on a rectangle
of height \(i\pi\) enclosing just \(i\pi/2\), which gives
\(\pi/\cosh(\pi\xi/2)\) on the real axis. The continuous potential
\(J\) has the same additive increments as the scaled logarithm in
\eqref{eq:I2}. On \(0\le v=\Re z\le
P\) its Fourier expansion is
\begin{equation}\label{eq:I4}
 2J(z)=\log(q^{1/4}C^2)+v-
 \sum_{m\ge1}\frac{\cos(2m\Im z)}{m\cosh(m\gamma)}
 \frac{e^{-2mv}+q^m e^{2mv}}{1-q^m}.
\end{equation}
Reflection in the imaginary axis gives the expansion for negative
arguments. We need two consequences. The first identifies the scale
of the forward shift on the left half of the strip,
\begin{equation}\label{eq:I5}
 L(y)+J(y)=\log|h(g-y)|+J(y+\gamma),\qquad -g\le\Re y\le0,
\end{equation}
and the reflected identity holds on the right. In fact the right side less \(J(y)\) has zero
normal derivative at the midline by \eqref{eq:I4}, using
\(2\alpha=(1+\beta)\operatorname{sech}(m\gamma)\) for
\(\alpha=\sinh(m(P-\gamma))/\sinh(mP),\ \beta=\sinh(m(P-2\gamma))/\sinh(mP)\).
At the left boundary, \(J(y+\gamma)=J(y)\), so it equals \(\log|h(\gamma-i\Im y)|\), which
equals \(L\) there by the unitary normalization. Even reflection and the maximum principle give
\eqref{eq:I5}.

Second, at \(y=-g+iv\) there is a strictly positive deficit
\begin{equation}\label{eq:I6}
 \Delta(v)=\log|h(\gamma-iv)/h(iv)|+J(g+iv)-J(3g+iv)>0.
\end{equation}
At the singular point the value is positive infinity. To see the sign
elsewhere, let \(d=P-\gamma\) and consider the Dirichlet Green function
on the cylinder \(|u|<g,\ v\bmod\pi\) with source at zero,
\[
 G(u,v)=g-|u|+\sum_{m\ge1}
 \frac{\sinh(2m(g-|u|))}{m\cosh(2mg)}\cos(2mv).
\]
From \eqref{eq:I4} and the product for \(h\),
\[
 \Delta(v)=G(0,v)-
 \begin{cases}0&d\ge g,\\G(d,v)&0<d<g.\end{cases}
\]
Indeed before reducing \(3g\) modulo \(P\) the formal constant is \(g\) and the coefficients
are \(\tanh(m\gamma)/m\). When \(3g>P\), replacing the expression there by its correct
translate adds \(3g-P\) to \(J(3g+iv)\) and adds coefficients
\(\sinh(2m(3g-P))/(m\cosh(m\gamma))\). These combined series converge, with Abel limits at
\(u=0\). The Green function decreases strictly in positive \(u\), by the maximum principle for
its derivative on the half cylinder, using the logarithmic pole, symmetry at zero and the outer
boundary derivative. This proves \eqref{eq:I6}, uniformly on compact parameter sets.

The additive increments now cancel. We normalize \(Q\) so that the
periodic upper semicontinuous function
\[
 w_N=N^{-1}\log\|Q\|-J
\]
has maximum zero. We claim that on every sequence of visible lines
\begin{equation}\label{eq:I7}
 w_N\to0\quad\text{in }L^1_{\mathrm{loc}}.
\end{equation}
The scaled log norms are subharmonic and locally bounded above.
They cannot collapse to minus infinity, since we can keep a maximizing
point in a compact cell and \(J\) varies continuously in the topology
of locally uniform convergence by \eqref{eq:I4}. We may thus pass to
a subsequence converging in local \(L^1\).

For completeness, the area mean at a maximizing point bounds
the integral of the negative part on any fixed disk, since a larger
disk centered there covers it and we have a local upper bound.
Testing the Laplacian against smooth cutoffs bounds
the Riesz masses on smaller disks. The logarithmic potentials of these bounded measures are
precompact in local \(L^1\), by truncating the singular kernel with uniformly small integrated
error. The remaining harmonic parts are precompact by interior estimates.

For the upper semicontinuous subharmonic representative of the limit,
the mean inequality at the moving maximizers shows that its difference
\(w\) with \(J\) has maximum zero. This difference is periodic
with the limiting periods.

Away from \(\Re y\in P\mathbb Z\) the potential is harmonic, so the
difference is subharmonic. A maximum there forces constancy on the
intervening strip and hence everywhere by periodicity, upper
semicontinuity and nonpositivity. It remains to move a maximum on the
central line or one of its translates off the exceptional lines.
By \eqref{eq:I1} and \eqref{eq:I3}, almost everywhere in the physical strip,
\[
 L(y)+J(y)+w(y)\le\max_{\pm}
 \{\log|h(g\mp y)|+J(y\pm\gamma)+w(y\pm\gamma)\}.
\]
Here local \(L^1\) convergence persists under the translations, so
we may pass to a common almost everywhere convergent subsequence.
Small disk averages on the left and upper semicontinuity on the right
extend the inequality to every point of the central line. There both
unperturbed terms equal \(L+J\) by \eqref{eq:I5}. A maximum must
therefore propagate to a point of real part \(\gamma\) or \(-\gamma\),
strictly off the exceptional lines. This proves \eqref{eq:I7}.

\subsection{Uniform inversion and the separation of moduli}\label{sec:I4}

The potential determines the exponential scale of a visible eigenvalue.
To separate moduli by a uniform amount we need finer information.
Applying \eqref{eq:I1} twice isolates the term that survives near the
left boundary,
\begin{equation}\label{eq:I8}
 \begin{aligned}
 &[\Lambda(y)\Lambda(y+\gamma)-(-1)^r h(g-y)^N h(g+y+\gamma)^N]Q(y)\\
 &\quad=M\beta h(g+y)^N\Lambda(y+\gamma)Q(y-\gamma)
       +(-1)^p\alpha^2h(g-y)^N h(g-y-\gamma)^N Q(y+2\gamma).
 \end{aligned}
\end{equation}
On a sufficiently small fixed neighborhood of the left boundary we
claim that the bracket divided by \([h(g-y)h(g+y+\gamma)]^N\) is
exponentially small, uniformly on visible lines. At the boundary
the logarithms per site of both right-hand terms after division and
subtraction of \(J(y)\) are bounded above by \(-\Delta(v)\) in the
limit. This follows from \(w_N\le0\), the norm bound on
\(\Lambda(y+\gamma)\) and \eqref{eq:I5}.

To retain a fixed positive deficit across the boundary we need an
upper bound on the exterior side as well. The entire local tensor
bounds the log modulus of \(\Lambda\) divided by \(N\) locally from
above. After subtraction of the harmonic continuation of \(L\) across
the edge, the three-lines principle interpolates between
\((\log 2)/N\) there and a constant bound a fixed small distance
outside. Absorbing the sum of the two terms, we obtain the upper
bound \(-\epsilon-w_N(y)\) for the logarithm of the modulus of the
normalized scalar bracket divided by \(N\), away from zeros of the vector.

This last bound is useful after averaging. Fix a disk radius \(r_*>0\)
smaller than the collar margin. Modulo the imaginary period all these
disks lie in one compact set, so \eqref{eq:I7} bounds the area integral
of \(-w_N\) by \(o(1)\) uniformly in the center. The common zeros of
\(Q\) are isolated. Thus the disk averages of the scaled log modulus
are at most \(-\epsilon+o(1)\), and subharmonicity gives the same bound
at the centers since the scalar bracket is holomorphic. Failure of
uniformity would contradict this argument on a convergent parameter
subsequence.

In the normalized row the scalar product subtracted in \eqref{eq:I8} becomes \((-1)^r\)
identically near the boundary. This follows first in modulus and phase at \(t=iv\) from the
unitary normalization and conjugate complementary arguments, then by analytic continuation.
Transposition thus gives
\begin{equation}\label{eq:I9}
 \big||v(t)|\,|v(-\bar t)|-1\big|\le C e^{-bN}
\end{equation}
near the left boundary for a normalized original eigenvalue \(v\). The complementary boundary
follows by transposition. In particular there are no zeros in fixed collars of either boundary
on a visible line. The boundary moduli are \(1+O(e^{-bN})\).

If there is no zero inside, the maximum and minimum principles give
the same estimate throughout. Otherwise we can translate a zero
\(z_0\) into a bounded imaginary period. Under a conformal map \(\psi\)
of the strip to the disk, Schwarz's lemma at this zero bounds the
modulus of the eigenvalue divided by its boundary bound by
\[
 \left|\frac{\psi(t)-\psi(z_0)}
 {1-\overline{\psi(z_0)}\psi(t)}\right|.
\] On any prescribed compact interior substrip in one period the resulting modulus is at most
\(1-\eta\), since the zeros stay away from the edges. Invisible lines already satisfy the
smaller bound on the chosen substrip. A compact substrip may be enlarged first to include the
midpoint. This proves separation before counting.

On a leading line \eqref{eq:I9} gives the harmonic log-modulus bound through both edges, so
derivatives of the eigenvalue are exponentially small on smaller collars and in the interior by
Cauchy--Riemann. For clarity, these bounds first concern the original row. In the staggered row
the alternating flips and reversal described in Section~\ref{sec:I1} give the same singular
values at each point. At fixed width let \(w(t)\) be a staggered eigenvalue and \(v_i(t)\)
the original eigenvalues in the respective common eigenbases. Then
\(\prod_i(|w(t)|^2-|v_i(t)|^2)=0\). The factors are real analytic on the connected strip,
so one vanishes identically. Thus a single original line gives the modulus even through
crossings. On a common leading line the same log-modulus estimates
therefore hold inside. The all-line inversion below extends them
across zero on a fixed disk. Integration from the regular shift then
determines the phase.

\subsection{Counting leading lines and proving the Hamiltonian gap}\label{sec:I5}

We count the leading lines in the limit where the midpoint gate retains
only the all-equal entries. A compact path takes us to the ray
\(P=2\gamma\) with \(\gamma\) large. To continue to \(\gamma=\infty\)
we need separation uniform along the rest of the ray. For a normalized
staggered gate \(U_0=e^{-f}U\), the product of a sweep and an oppositely
oriented transposed sweep has local double tensor
\[
 C_{(b,b'),(a,a')}^{ij}(t)=\sum_s (U_0(t))_{b i,a s}(U_0(-t))_{b' j,a' s}.
\]
The carrier vector \(\sum_a |aa\rangle\) is fixed with physical action the identity by local
unitarity and analytic continuation. The seam \(W\otimes W\) also fixes it. Hence
\(T_W(t)T_W(-t)^{\mathsf T}-I\) is exactly the trace on the orthogonal quotient. At zero the
quotient block vanishes since the gate is swap. In particular on every compact parameter set
there is a fixed disk at zero where the error is exponentially small \emph{on all lines}.

On the last ray in \(|\Re t|\le\gamma/20\), the products for \(E,f\) give \(|A|\le C
e^{\gamma/20}\), \(|B_1|+|D|\le C e^{-9\gamma/10}\), \(|f|\le C e^{-\gamma}\). Keeping only the
entries 1 and \(A\) gives a weighted swap. Its double tensor sends every input into the
diagonal carrier space and kills diagonal differences modulo the fixed line, since for diagonal
input the two weights at opposite arguments multiply to 1 up to \(O(e^{-\gamma/2})\).
Explicitly the carrier outputs coincide with \(s\), the physical outputs are the two carrier
inputs, and \(A(t)A(-t)=(1-B_1^2)/(1-c^4B_1^2)\). Thus each two-cell product on the quotient
has norm \(O(e^{-\gamma/2})\), including the discarded terms by the preceding bounds.

The trace therefore leaves an exponentially small error uniformly on
the collar. Although the strip widens along the ray, rescaling its
width to one leaves collars of fixed relative size and a bounded
imaginary period. The zero argument of Section~\ref{sec:I4} at the
midpoint thus gives uniform separation all the way along the ray.

At fixed width as \(\gamma\to\infty\), the midpoint gate retains just the all-equal entries.
There are exactly two unit singular values when \(p=0\), supported on the constant rows, and
none otherwise. For \(p=0\), reversal commutes or anticommutes according to \(r\), and the
squared singular operator commutes with both reversal and parity. Its separated projection
continues with the stated multiplicities. For \(W=I\), translation and reversal commute with
the whole family and the shift on each leading line is \(+1\). This proves Theorem~\ref{strip}.

\subsubsection*{The local Hamiltonian and its elliptic parameters}

Let \(Y=iXZ\), and let \(XX\) denote \(X\otimes X\), with the same convention for \(Y,Z\). The
regular logarithmic derivative of the untwisted staggered transfer, after removal of the shift,
is up to a scalar and a positive factor the sum of nearest-neighbor terms
\[
 \begin{gathered}
 K=(1+J_0)XX+(J_0-1)YY+C_0 ZZ,\qquad
 J_0=\frac{c_{\mathrm{phys}}d_{\mathrm{phys}}}{a_{\mathrm{phys}}b_{\mathrm{phys}}},\\
 C_0=\frac{c_{\mathrm{phys}}^2+d_{\mathrm{phys}}^2-a_{\mathrm{phys}}^2-b_{\mathrm{phys}}^2}
               {2a_{\mathrm{phys}}b_{\mathrm{phys}}} .
 \end{gathered}
\]
Here \(J_0=E(\gamma)^2\) (all four weights in the ratio are physical).

For any \(J_0>0,C_0>1+J_0\), the two invariants determine the modulus
and crossing parameter through
\[
 k+k^{-1}=(C_0^2-1-J_0^2)/J_0,\quad k\,s(\lambda)^2=J_0,
\]
The Hamiltonian still leaves \(0<u<\lambda\) arbitrary. To match a
positive tuple on the principal branch \(c>a+b+d\), we determine \(u\)
from \(s(u)/s(\lambda)=b/c\).
The subtraction identity then gives
\((1-J_0^2 B_1^2)A^2+2B_1C_0 A+B_1^2-1=0\).
Indeed the difference rule
\(E(v+w)E(v-w)=(E(v)^2-E(w)^2)/(1-E(v)^2E(w)^2)\) and the differential equation give
\[
 E(v-w)=\frac{E(v)E'(w)-E(w)E'(v)}{E'(0)(1-E(v)^2 E(w)^2)}.
\]
The latter follows also by checking the poles in \(v\) at \(P\pm w\) modulo \(2P,i\pi\). At
\(P-w\) the numerator vanishes and at \(P+w\) the residue is \(-1/E'(0)\). The difference is
entire and antiperiodic. Thus \(C_0=E'(\gamma)/E'(0)\), giving the quadratic and the displayed
inversion.

On the branch \(c_{\mathrm{phys}}>d_{\mathrm{phys}}\), the inequality \(C_0>1+J_0\) is
equivalent to the principal inequality. As \(t\) increases from zero, the elliptic tuple stays
on this branch. Indeed \(C_0>1+J_0\) excludes a crossing of
\(c_{\mathrm{phys}}=d_{\mathrm{phys}}\) and \(D\) starts at zero. The polynomial changes from
negative to positive between 0 and \((1-B_1)/(1+J_0B_1)\), so its root in this interval is
unique.

\subsubsection*{The regular derivative and the gap}

Let \(\mathsf P\) denote swap. In the derivative at zero of \(\mathsf P e^{-f(t)} U(t)\) the off-diagonal entries
on the equal and unequal sign blocks are \(E'(0)/c\) and \(cE'(0)\), respectively. Their
diagonal difference is \(E'(\gamma)/c\). Apart from a scalar multiple of the identity this is
\(E'(0)K/(2c)\), using the identity for \(C_0\) proved above.
Differentiating the product inserts this operator once on each consecutive pair, including the
seam pair.

The two top levels of the sum are separated from the rest by a uniform positive gap on compact
paths. Indeed \(\log|v|\le\log2\) in the strip, and on a fixed disk at zero the harmonic log
has odd reflection up to exponentially small error by the all-line inversion just proved.

If the inward derivative is bounded below, the integral of the absolute
logarithm is bounded on a smaller disk. Indeed the first harmonic
Fourier coefficient on the circle can be computed on the right
semicircle by reflection. Thus the integral of
\((\log2-\log|v|)\cos\theta\) on the right semicircle is bounded. The Poisson formula with odd
reflection bounds the harmonic function on the concentric half-radius disk since the difference
of the two Poisson kernels is bounded by a constant times \(\cos\theta\).

On any sequence with derivative tending to zero or a positive value
we can therefore extract a harmonic limit. On the right half it is
at most zero by the strip theorem applied at each fixed interior point.
On complementary lines it is strictly negative at an interior point,
so the boundary point lemma makes the inward derivative strictly
negative, a contradiction. The Fourier coefficient upper bound also
excludes unbounded positive derivatives. On the leading lines the
derivative is exponentially small. This proves the gap.

\section{The single-site product}\label{sec:II}

The two leading lines of the untwisted row do not by themselves tell
us which linear combinations carry a definite sign of the polarization.
In staggered arrows this choice is clear for the aligned chain. We
transport its two states and study what happens at a cut, following
\cite[Sections~9--11]{PW}. The scalar reflections have the form proposed
in \cite{JMN} and used in \cite{Bai}. We construct both functions from a
single Schmidt decomposition and prove convergence on the closed strip.

\begin{proposition}[Polarization of the transported rows]\label{transport}
There are real orthonormal vectors \(\Omega_{+,n},\Omega_{-,n}\) spanning the leading space of
the untwisted staggered row for large even \(n\). Each vector is translation invariant, and
reversal exchanges them. Their local expectations converge, with clustering in each limit, and
\[
 \lim_{n\to\infty}\langle\Omega_{\pm,n},Z_j\Omega_{\pm,n}\rangle
 =\pm\mathcal P .
\]
The same pair works for the whole physical interval at fixed \(P,\gamma\).
\end{proposition}

\subsection{Transport from the aligned chain}\label{sec:II1}

At the classical endpoint the two aligned words give a distinguished
basis. To transport these states along a piecewise smooth path of
Hamiltonians \(-\sum K\), we need a uniform gap above the
two-dimensional low-energy spectral subspace continuing their span,
including on the initial segment of the path,
before the compact-path argument of Section~\ref{sec:I5} applies. For
this segment we take \(-\sum(ZZ+\tau XX)\), \(0\le\tau\le\tau_0<1\).
Indeed \(J_0=1,C_0=2/\tau\) gives this family up to scale. The
normalization \(-\sum K/C_0\) on the compact remainder matches it
at \(\tau_0>0\), and the open convex set of allowed \((J_0,C_0)\)
contains a path from \((1,2/\tau_0)\) to the desired endpoint.

The initial gap can be read off after rotating axes to
\(-\sum(XX+\tau YY)\). In terms of the Majoranas
\(a_j=Z_1\cdots Z_{j-1}X_j,b_j=Z_1\cdots Z_{j-1}Y_j\) and parity
\(s=\prod Z_i\), the Hamiltonian becomes
\(i\sum_j(b_j a_{j+1}+\tau b_{j+1}a_j)\), with both Majoranas extended
by \(-s\) across the seam. The matrix coupling the two lists is a
signed cyclic shift plus \(\tau\) times its inverse. Its singular
values \(|e^{iv}+\tau e^{-iv}|\) on \(e^{iNv}=-s\) are at least
\(1-\tau_0\).

Real orthogonal changes give commuting Majorana pairs, each with sign eigenvalues
independently, since every nonempty product of distinct pairs has trace zero on the full space.
Their vacuum is simple and has the correct parity at zero by the two aligned ground states,
hence throughout by continuity.

The vacuum energies are sums sampling an analytic periodic function
in a uniform strip on two shifted grids. Their difference is therefore
exponentially small, giving the required separation. The low subspace
along the rest of the path is the one in Section~\ref{sec:I}.

We denote the images of the all-plus and all-minus rows under real
orthogonal spectral transport by \(\Omega_{+,n},\Omega_{-,n}\).
The transport respects translation, reversal and reflection. Once
we know the order parameter, averages of diagonal tests will distinguish
the two vectors. For this we need locality of the transport.

\subsubsection*{Locality of the orthogonal transport}

We follow the filtered evolution of Hastings and Wen~\cite{HW} and
the spectral flow of Bachmann and collaborators~\cite{BMNS}, in the
interval form of \cite{PW}. Throughout this section rapid decay in
\(m\) means a bound \(C_p(1+m)^{-p}\) for every fixed \(p\). Write
\(H_n(s)\) for the real symmetric Hamiltonian along the piecewise
smooth path with bounded derivatives, and let \(\Delta>0\) be a
uniform separation from the other levels on large even circles.

Differentiating the spectral projection prescribes the generator only
between the two sides of the gap. This leaves us free to cut off low
frequencies. Let \(\chi\) be smooth and even, zero near zero and one
on \(|v|\ge\Delta\). The inverse transform of \(i\chi(v)/v\), in the
convention \(\int
f_0(t)e^{ivt}\,dt=i\chi(v)/v\), is real and odd.
It is bounded near zero by the bounded sine integral and decreases
rapidly at infinity by integration by parts. We take
\[
 D_n(s)=i\int f_0(t)e^{itH_n(s)}\dot H_n(s)e^{-itH_n(s)}dt,
  \qquad \dot V_n=D_n V_n,\quad V_n(0)=I .
\]
The generator is real and skew. Between eigenvectors on opposite sides
of the gap its entry is \(\dot H_{ab}/(E_b-E_a)\), precisely the value
giving \(\dot\Pi=[D_n,\Pi]\). All fixed symmetries of the path are
preserved.

To quantify locality on subintervals, for a skew generator with terms
\(D_Z\) we write
\[
 J_p=\sup_i\sum_{Z\ni i}|Z|(1+\operatorname{diam} Z)^p\|D_Z\|.
\]
For a conjugated observable on \(X\) and an observable on a disjoint \(Y\), the commutator norm is at most
\[
 2\|A\|\|B\|\, |X|\,(1+\operatorname{dist}(X,Y))^{-p}
           \exp(2\textstyle\int J_p).
\]
Indeed, only terms touching \(X\) enter the derivative of
\([V^* A V,B]\). By the Jacobi identity one contribution is the
commutator of this expression with the conjugated sum of those terms
and can be removed by unitary evolution. The remaining commutators
of the individual conjugates with \(B\) each cost a factor \(2\|A\|\).

Iterating the integral inequality for the supremum over unit observables
on the new supports gives no contribution until a chain of successive
intersections reaches \(Y\). Along such a chain the diameter weights
multiply to at least the weight of the separation. The support sizes
in \(J_p\) pay for the possible intersection sites, and the ordered
integrals sum to the displayed exponential. Exponential weights give
\(C|X|\|A\|\|B\| e^{v|t|-\operatorname{dist}(X,Y)}\) for the original
finite-range Hamiltonian evolution.

For a differentiated bond in the filter we restrict the Hamiltonian
in its evolution to the radius-\(l\) interval about the bond. Successive
differences, each supported on the whole interval, give a decomposition
ending with the full circle when the interval covers it. To bound the
error of restriction we vary the time at which we switch from one
evolution to the other. Differentiation bounds the error by the integral
of the commutator norm of the omitted terms with the partially evolved
observable. Here only the two end bonds contribute. Up to
\(|t|\le l/(2v)\) the exponential bound applies, and beyond this time
twice the original norm suffices because of the filter tail. The
differences thus decay rapidly in \(l\). With \(O(l+1)\) centers per
site, all \(J_p\) are uniformly bounded, and the terms of each fixed
radius stabilize as the volume grows.

In this interaction, or any restriction to whole terms, conjugation may itself be restricted to
the radius-\(l\) neighborhood of \(X\) at cost at most
\(C_p\|A\|(1+|X|)^2(1+l)^{-p}\).
Indeed in the switching-time bound, omitted supports within distance \(l/2\) have diameter at
least \(l/2\), and the remainder are estimated by the commutator bound with exponent \(p+2\).
There are at most \(2|X|\) nearest sites at each distance. The same reasoning applies in
reverse time. Local conjugates therefore have norm limits with rapid tails. In the transported
product backgrounds bounded local expectations converge rapidly, and correlations of fixed
windows decay rapidly in their separation by truncating to disjoint product regions. This holds
on circles with their circular distance.

In particular we can separate distant intervals at a cost localized
near their ends. Omitting all generator terms spanning a cut gives
a product \(V_{\mathrm{sep}}\) of interval transports. The generator
of \(V_{\mathrm{sep}}^* V\) consists exactly of the omitted terms
conjugated by this separated transport. We assign each term to one
cut it spans.

At radius \(l\) we retain terms of assigned radius at most \(l/5\),
conjugated by the separated evolution restricted to distance \(l\)
from the cut. The larger terms have rapidly decaying summed tails per
cut. The retained supports have buffer at least \(l/2-O(1)\), and
the polynomial size factors in the approximation are summable against
their norms. By unitarity the integrated generator error is at most
\(C_p k(1+l)^{-p}\) for \(k\) cuts. When the cuts are more than \(4l\)
apart the retained evolutions factor, and translated cuts give identical
factors.

For any fixed finite set of cuts the same estimates give a norm limit
of the relative operator, even for adjacent cuts or a further cut on
an already separated interval. On an infinite half chain the Hilbert
space is the completion of the orthonormal strings equal to the
background off finite sets. We need limits only of relative operators
and local conjugates.

\subsubsection*{The two interval ends}

Fix one of the two backgrounds. After removal of the interval evolutions
a single cut leaves a real unit vector on the two half chains. Its
Schmidt coefficients on the positive support are
\(d_i>0,\ \sum d_i^2=1\). We use the same convention at every translated
cut. Isolating one more site gives coefficients \(M^a_{ij}\), where
\(i\) labels the left half, \(a\) the spin at the site and \(j\) the
right half.

There are two orders in which to make the cuts adjacent to this site.
Indeed, if \(W_D=V_D^*V\) is the relative transport with cuts \(D\),
then \(W_{D\cup\{b\}}W_D^*=V_{D\cup\{b\}}^*V_D\) acts only on the
interval being subdivided. In either order the first separated half
chain keeps its Schmidt vectors when we pass to the relative limits.
Thus both positive support projections fix the vector. Writing the
two expansions conditional on their respective first labels gives
\[
 B^a_{ij}=M^a_{ij}/d_i,\qquad A^a_{ij}=M^a_{ij}/d_j.
\]
The right recursion \(i\mapsto(a,j)\) with coefficients \(B\) and left recursion
\(j\mapsto(i,a)\) with coefficients \(A\) are isometries. The one-site probabilities are
\(\sum_{ij}|M^a_{ij}|^2\).

The exchange relation will compare sweeps of lengths \(m\) and \(m+1\).
At the regular point we shall have to compare each of them with both
its neighbors. A separate choice of Schmidt basis at each length could
leave an unidentified change of basis in that comparison. We therefore
truncate a single cut vector and use the same labels, bases and
coefficients at all four lengths \(m-1,m,m+1,m+2\).

For \(m\) divisible by five we take radius \(\lfloor m/5\rfloor\)
and discard singular values below \(e^{-2m}\), without renormalizing.
The cut truncation has rapidly decaying error. The truncated vector
has Schmidt rank at most \(2^{m/5}\), so the norm discarded at the
common threshold \(e^{-2m}\) is at most \(2^{m/10} e^{-2m}\). To form the interval vector
\(\phi^m_{ij}\) we place the right half of cut label \(i\) at the left
end, the left half of label \(j\) at the right end, and the perfect
background in between, then apply the interval transport. At all four
lengths the end neighborhoods are disjoint for large \(m\), so the
orthonormality of the two sets of end vectors gives orthonormal
interval vectors. Expanding a cycle at \(k\ge3\) such cuts approximates
the transported vector in norm to \(O_L(km^{-L})\) for every \(L\).

In decreasing order the retained singular values converge in squared-sum
norm. Indeed, norm convergence of the cut vectors gives
Hilbert--Schmidt convergence of the associated operators, hence
convergence of the sums of squared singular values; operator norm
convergence also gives convergence of each fixed singular value. Each positive limiting value is isolated with
finite multiplicity. Integrating the resolvent of the reduced density
matrix on a small circle gives convergence of the corresponding
singular spaces.

Along a diagonal subsequence both bases converge on every positive
cluster, with matching choices at the four lengths. We use these
limiting bases in the definition of \(M\) above. This requires no
rotation of unequal finite singular values. In this convention
\begin{equation}\label{eq:II10}
 \begin{aligned}
 \phi^{m+1}_{ij}&=\sum_{a,h} B^a_{ih}|a\rangle\phi^m_{hj}+o(1),\\
 \phi^{m+1}_{ij}&=\sum_{b,h} A^b_{hj}\phi^m_{ih}|b\rangle+o(1).
 \end{aligned}
\end{equation}
Both approximations are in norm for fixed positive labels, with the
sums first cut to a finite set and that set then increased. In the
first equation the common evolution on the last \(m\) sites cancels.
The remaining relative evolution is localized at the added site and
converges there, giving the right Schmidt recursion. The chosen basis
leaves the vectors at the other end unchanged.

More explicitly the right cut vector with label \(i\), after the extra separation, has
coefficient \(M^a_{ih}/d_i\) at \(|a\rangle R_h\), by comparing its two Schmidt expansions.
Approximating that vector first by a finite combination, convergence of all fixed labels and
the localized relative unitary gives the same norm approximation on the finite interval. The
far end remains a tensor factor until the common evolution is reapplied. The same argument with
the first \(m\) sites gives the second equation. These facts also apply to inner products with
one end fixed and the other expanded by a square-summable array.

\subsection{Saturation of an open sweep}\label{sec:II2}

Why is the action of an open sweep nearly isometric on the vectors
we need? We can join arbitrarily many identical intervals into a
circle of even width. A fixed loss in norm at each interval would
then be incompatible with near saturation of the closed row. The
Schmidt weights below distribute the factors at each cut so that the
contraction has norm at most one in both orientations.

Let \(S_m(t)\) denote the left-to-right sweep of normalized staggered
gates from the left carrier and input interval to the output interval
and right carrier. It is unitary on \(\Re t=0\). On the opposite edge
it is unitary with the two carrier ends interchanged in the input and
output. For input word \(\mathbf d\), output word \(\mathbf u\) and
carriers \(a,b\), juxtaposition denoting concatenation, we have
\[
 \langle\mathbf u,b|S_m(0)|a,\mathbf d\rangle
  =\mathbf 1_{\{\mathbf u b=a\mathbf d\}},\qquad
 \langle\mathbf u,b|S_m(\gamma)|a,\mathbf d\rangle
  =\mathbf 1_{\{a\mathbf u=\mathbf d b\}}.
\]
At zero each site acts by a swap. At the other endpoint \(U(\gamma)\)
requires the two incoming signs to agree and the two outgoing signs
to agree. With \(z=t/\gamma\) we define
\begin{equation}\label{eq:II11}
 \begin{aligned}
 D_{iha,jlb}&=\langle\phi^m_{ij},b|S_m(t)|a,\phi^m_{hl}\rangle,\\
 F_{iha,jlb}&=d_i^{1-z}d_h^z d_j^z d_l^{1-z}D_{iha,jlb}.
 \end{aligned}
\end{equation}
Here and in finite formulas the \(d\)'s are the retained finite values.
Fix an even \(k\), so the circle has even width for either parity of
\(m\). For \(k\) identical intervals the cut expansion is
\[
 \widetilde\Omega_{km}=
 \sum_{i_1,\ldots,i_k}\left(\prod_{j=1}^k d_{i_j}\right)
 \bigotimes_{j=1}^k \phi^m_{i_j i_{j+1}},\qquad i_{k+1}=i_1.
\]
For this vector, abbreviated to \(\widetilde\Omega\), the cyclic
contraction is exactly
\(\operatorname{tr}F^k=\langle\widetilde\Omega,T_I(t)\widetilde\Omega\rangle\)
at width \(km\). The powers on neighboring intervals combine to give
one Schmidt value for each physical row at every seam.

To prove \(\|F\|\le1\) throughout the strip we test against unit arrays
on the two label triples. On the first edge, up to unitary phases,
the two matrices have entries \(d_i\bar\alpha_{iha}\)
and \(d_l\beta_{jlb}\), of trace norm at most one by Hilbert--Schmidt Cauchy--Schwarz. For
instance the first matrix is the product of \(\operatorname{diag}(d_i)\) and the array
\((\bar\alpha_{iha})_{i,(h,a)}\), both of Hilbert--Schmidt norm at most one. The tensor product
of the two matrices is paired with a compression of a unitary. The other edge uses \(d_h,d_j\)
and the opposite sweep. Interpolation proves the bound. At the midpoint
\(\|F\|_{\mathrm{HS}}\le2\) by summing over the four carrier choices. For each, \(|D|^2\)
viewed from \((h,l)\) to \((i,j)\) is doubly substochastic, and the squared weights are \(d_i
d_j d_h d_l\).

For every even \(k\) growing polynomially in the interval length,
the strip theorem and the norm approximation of the vectors show
that the midpoint trace tends to one with rapidly decaying error. Since
\(|\operatorname{tr} F^k|\le4\|F\|^{k-2}\), taking \(k\) even of order \(m^r\) gives
\(1-\|F\|=O_r(m^{-r})\) for any fixed \(r\). The vector and matrix for a single interval do not
depend on \(k\).

Choose maximizing unit arrays \(\alpha_m,\beta_m\) at the midpoint
with positive pairing. We claim that this same pairing tends to one
at every fixed finite boundary point. Indeed, the nonnegative harmonic
function \(1-\Re\langle\alpha_m,F(t)\beta_m\rangle\) decays faster
than any inverse power of \(m\)
at the midpoint. The conformal map of the strip to the disk sending
the midpoint to zero has nonzero derivative at the chosen boundary
point. Harnack's inequality thus costs only \(O_t(m^3)\) at distance
\(m^{-3}\) from that point along the inward normal.

For the remaining segment we use the finite truncation. In a disk of
radius \(2/m\) about the boundary point each gate differs from a
unitary in the relevant orientation by \(O_t(1/m)\). The sweep norm
is bounded by \((1+C/m)^m\), and the changes in the four powers of
the retained values cost only \(e^{O(1)}\) by the common threshold.
The trace norm estimate and Cauchy's formula at radius \(1/m\) now
bound the derivative by \(O_t(m)\), sufficient on the last segment.
Contraction turns convergence of the real part to one into complex
convergence. This applies to both \(m\) and \(m+1\) along the same
subsequence of cut bases, although the maximizing arrays may initially
differ at the two lengths.

\subsubsection*{Identifying the endpoint arrays}

Extend the finite arrays by zero on the common countable label set. At zero the shift identifies the outgoing interval
followed by \(b\) with \(a\) followed by the incoming interval. Thus
\eqref{eq:II10} gives a pairing tending to one against the limiting
unit array \(M=(M^a_{ih})\) at both ends. In fact \(F(0)\to MM^t\)
in operator norm. To see the factorization, the two bracketings of
the length-\((m+1)\) word have the same evolution on the overlapping
\(m-1\) sites. After cancellation the remaining evolutions at opposite
ends can be truncated independently, with rapid error in operator
norm before rearranging labels. The overlap then
factors. At the left end this is the overlap of the left label \(i\) of the output interval
with the sign \(a\) and the left label \(h\) of the input interval. Its limit is \(B^a_{ih}\).
At the right it is the overlap for the left recursion, with limit \(A^b_{jl}\). Hence the
weighted factors have limits \(d_i B^a_{ih}=M^a_{ih}\) and \(d_l A^b_{jl}=M^b_{jl}\). Each end
vector weighted by \(d_i\) or \(d_l\) has squared norm at most \(\sum d_i^2\le1\) by Bessel,
and its entries on positive labels converge by the Schmidt recursions. Thus both converge in
norm to \(M\).

Indeed, if the error before the label rearrangement is \(E_m\), its pairing with
unit arrays after weighting is bounded by
\(\|E_m\|\|\operatorname{diag}(d)\bar\alpha\|_1
\|\beta\operatorname{diag}(d)\|_1\le\|E_m\|\),
where the two matrix groupings are those of \eqref{eq:II11} and
\(\|\cdot\|_1\) is the trace norm. There is no factor of the Schmidt rank.

At \(\gamma\) the opposite rebracketing pairs \(|a,\phi^m_{ij}\rangle\) with
\(|\phi^m_{hl},b\rangle\). The two weights are now \(d_h,d_j\). This gives \(d_h
B^a_{hi}=M^a_{hi}\) on the left and \(d_j A^b_{lj}=M^b_{lj}\) on the right. Consequently the
maximizing arrays approach \(M\) up to a common phase, \(M^a_{hi}=\pm M^a_{ih}\) with a single
common sign, and
\begin{equation}\label{eq:II12}
 \langle M,F(iv)M\rangle\longrightarrow1 .
\end{equation}
Indeed convergence of the zero pairing and the norm convergence to a rank-one projection force
both unit arrays onto its line with the same phase. Applying the identical conclusion at the
other endpoint identifies the two real lines. The possible common transpose sign cancels on the
two sides of each trace relation below.

For imaginary \(z\), let \(B^a(z)_{ih}=B^a_{ih}(d_h/d_i)^z\) and
\(A^b(z)_{jl}=A^b_{jl}(d_l/d_j)^z\), and write \(\widehat d_i\) for
the retained singular values at the current length. Expanding the
pairing in \eqref{eq:II12} gives the overlaps below with weights
\(d_i\widehat d_i d_l\widehat d_l\), using the retained values in the
imaginary powers. Since \(\widehat d\to d\) in \(\ell^2\), these
weights differ from \(d_i^2d_l^2\) by \(o(1)\) in \(\ell^1\). Because
the overlaps have modulus at most one, the average with weights
\(d_i^2d_l^2\) also tends to one, where the overlaps are those between
the two sides of the following asymptotic identity.
\begin{equation}\label{eq:II13}
 S_m(t)\sum_{a,h}B^a(z)_{ih}|a,\phi^m_{hl}\rangle
     =\sum_{j,b} A^b(z)_{jl}|\phi^m_{ij},b\rangle+o(1).
\end{equation}
In the average the bra coefficient is conjugated, as required by \(d_j^z d_l^{-z}\). One may
first use the finite arrays in the powers, then take finite-label limits. Truncating the
limiting arrays costs their \(\ell^2\) tails by orthogonality and contraction. For fixed
positive labels \(i,l\) both vectors have limiting norm one. If the real part of a fixed
overlap stayed below \(1-\varepsilon\) on a subsequence, its positive limiting weight
\(d_i^2d_l^2\) would give a deficit in the average, since every truncated overlap has modulus
at most one. The squared distance therefore tends to zero, proving \eqref{eq:II13}. All errors
here refer to norm, independently of the growing interval dimension.

\paragraph{Exchange at consecutive lengths.}
The advantage of the common cut basis is that the same unitary on
\(m\) sites occurs on both sides of the comparison. In \eqref{eq:II13}
at length \(m+1\) we expand the extra spin at the left end on both
sides by \eqref{eq:II10}. On the incoming side the first gate leaves
a sweep of the remaining \(m\) sites. On the outgoing side the inverse
of this sweep is given asymptotically by \eqref{eq:II13} at length
\(m\). The common unitary thus cancels. Comparing the coefficients of
the incoming interval label \(k\), outgoing first spin \(r\) and
continuing carrier \(b\) gives
\begin{equation}\label{eq:II14}
 \sum_{a,s}(e^{-f(t)}U(t))_{br,as}\,B^a(z)B^s
                              =B^r B^b(z),\qquad t\in i\mathbb R.
\end{equation}
The order of the factors can be seen directly in the two expansions.
At length \(m+1\) the incoming array after the split is
\(\sum_h B^a(z)_{ih} B^s_{hk}\). On the outgoing side the coefficient
\(B^r_{ih}\) multiplies
\(\sum_{j,b'} A^{b'}(z)_{jl}|\phi^m_{hj},b'\rangle\).
Inverting \eqref{eq:II13} on this vector supplies \(B^b(z)_{hk}\).
For fixed input and output labels the isometries allow us to truncate
all intermediate sums first. No interchange of unbounded powers of
Schmidt values occurs. It is essential that \eqref{eq:II13} hold at
consecutive lengths with the \emph{same} normalization.

\subsection{Reflection equations and the one-point product}\label{sec:II3}

The exchange relation becomes scalar on taking the weighted trace
and resolving the equal-sign block into its sum and difference
directions. The two functions that occur are
\[
 F_\pm(t)=\sum_{i,j}\big((M^+_{ij})^2\pm(M^-_{ij})^2\big)
                                      (d_j/d_i)^{t/\gamma-1}.
\]
At the center of this doubled strip the sum is the total probability
of the two signs and the difference is the one-site mean. Both series converge
absolutely and continuously on \(0\le\Re t\le 2\gamma\) and are
holomorphic inside. Indeed \(M^a_{ij}=\varsigma M^a_{ji}\) with a
common sign \(\varsigma\), so on the left edge the absolute summands
for sign \(a\) are \(d_i^2|B^a_{ij} B^a_{ji}|\). For each \(i\) their
sum over \(j\) is at most \(d_i^2\), since the right recursion makes
\(B^a\) a contraction. More explicitly,
\[
 \sum_j |B^a_{ij}B^a_{ji}|
 \le \left(\sum_j|B^a_{ij}|^2\right)^{1/2}
      \left(\sum_j|B^a_{ji}|^2\right)^{1/2}\le1,\qquad
 \sum_j(M^a_{ij})^2\le d_i^2 .
\]
Transposition gives the bound at the other edge and makes both functions
even about \(\gamma\). The sum of the two bounds majorizes the series
throughout the interior.

To take the \(d^2\)-weighted trace of \eqref{eq:II14}, observe that
\[
 \sum_i d_i^2(B^a(z)B^a)_{ii}
   =\varsigma\sum_{i,j}(M^a_{ij})^2(d_j/d_i)^{z-1}.
\]
Reversing the product replaces \(z\) by \(-z\). On the equal-sign block the sum and difference
rows of \(U\) have eigenvalues \(1+B_1\) and \(1-B_1\). Canceling \(\varsigma\) yields
\begin{equation}\label{eq:II15}
 F_\pm(-t)=e^{-f(t)}(1\pm B_1(t))F_\pm(t),\qquad \Re t=0 .
\end{equation}
At \(t=i\pi\), the gate is swap times the two spin signs. The entire sweep differs from that at
zero by the two carrier-end signs since the vertical signs can be traded for horizontal signs
at each legal vertex. Thus \eqref{eq:II11} there is conjugate to \(F(0)\) by a diagonal unitary
on triples with entries \(a(d_h/d_i)^{i\pi/\gamma}\). By \eqref{eq:II12} this fixes the line of
\(M\). Its eigenvalue \(\zeta\) is a sign, since transposing labels inverts it. Consequently
\begin{equation}\label{eq:II16}
 F_\pm(t+i\pi)=\zeta F_\mp(t),\qquad F_+(\gamma)=1.
\end{equation}

The normalization at \(\gamma\) determines \(F_+\) once we construct
a nonvanishing comparison function with the same reflections. In this
way we need no assumption on zeros of an infinite-volume denominator.
Let \(c_+(t)=e^{-f(t)}(1+B_1(t))\). Since \(B_1\) is purely imaginary
on the imaginary axis and \(c_+(t)c_+(-t)=1\), there is a holomorphic
logarithm near that axis, odd, zero at 0 and of period \(2\pi i\).
Its expansion is
\[
 \log c_+(t)=\sum_{m\ge1}a_m\sinh(mt)
\]
with exponentially decreasing coefficients. Solving the reflection
equation term by term gives the comparison function
\[
 D_+(t)=\exp\left(\sum_{m\ge1}
 a_m\frac{\cosh(m(t-\gamma))-1}{2\sinh(m\gamma)}\right)
\]
which is analytic and nonzero on a neighborhood of the closed strip,
even about \(\gamma\) and has the required reflection at zero. The
ratio \(F_+/D_+\) now extends by even reflection at both edges. The
continuous boundary values match, so Morera's theorem gives holomorphy
across each line. The extension is entire and doubly periodic, hence
constant. Its value at \(\gamma\) is one. Together with \eqref{eq:II16}
this proves nonvanishing of both scalar functions.

For \(H_0=F_-/F_+\), we shall see that the two solutions differ by sign. The one positive at \(\gamma\) is
\[
 H_*(t)=\frac{L_q(qx e^t)L_q(qx^{-1}e^{-t})}
                  {L_{x^2}(x^3e^t)L_{x^2}(xe^{-t})},
 \qquad L_p(w)=\prod_{j\ge0}\frac{1+p^jw}{1-p^jw}.
\]
Indeed all four arguments have modulus less than one on the closed strip. It is even about
\(\gamma\) and an imaginary shift by \(i\pi\) reciprocates it. Write
\(\Theta_q(w)=\prod_{j\ge0}(1-q^jw)(1-q^{j+1}/w)\). Canceling products gives
\[
 \frac{H_*(-t)}{H_*(t)}=
 \frac{\Theta_q(-xe^{-t})\Theta_q(xe^t)}
      {\Theta_q(xe^{-t})\Theta_q(-xe^t)}
 =\frac{E(\gamma)-E(t)}{E(\gamma)+E(t)}.
\]
Both last expressions are elliptic with periods \(2P,2\pi i\), with simple zeros at
\(\gamma,-\gamma+i\pi\) and poles at \(-\gamma,\gamma+i\pi\) modulo these periods. This follows
from the products and the degree two of \(E\). Both take value one at zero. The same reflection
argument gives \(H_0/H_*\) constant, a sign by the reciprocal identity. Thus the absolute
one-site mean in the transported row is
\[
 \mathcal P=H_*(\gamma)=
 \prod_{j\ge1}\left(\frac{1+q^j}{1-q^j}\frac{1-x^{2j}}{1+x^{2j}}\right)^2>0.
\]
The plus transport has the positive sign by continuity from the classical
point, since the local expectation varies continuously and never crosses
zero. Reversal gives the negative mean. This proves Proposition~\ref{transport}.

\section{Periodic classification of arrow laws}\label{sec:III}

We now know the polarization in two infinite rows. Why should these
rows describe the extreme Gibbs laws of the plane? For an arbitrary
exterior the projection of a boundary vector on the leading space
may be exponentially small in the width. A spectral gap gives no lower
bound on that projection. We shall first compare short annuli to recover
two diagonal periods. Periodicity will then allow us to use entropy to
construct cylinders with controlled endpoint vectors.

We adapt the annular comparison of \cite[Section~18]{PW} and the entropy
argument of \cite[Sections~21--24]{PW} to a square plaquette interaction,
normalizing by the per-vertex bulk scale. The preliminary pressure
calculation uses the ordered gap and passes to criticality by continuity.
In the classification itself, the arguments of
Sections~\ref{sec:III1}--\ref{sec:III3} include the critical surface.
Only the ordered steps in Sections~\ref{sec:III4}--\ref{sec:III5}
require the two separated lines.

\subsection{The four gauges, face lifts and torus sectors}\label{sec:III1}

Let \(h(x,y),v(x,y)\) be the two outgoing signs of a pure pattern and put \(s=(-1)^{x+y}\). A
choice of one edge determines the pure pattern of its type by propagation. The four patterns
modulo reversal form the Klein group under multiplication, with the following action on vertex
types.
\[
 \begin{array}{c@{\qquad}cc@{\qquad}l}
 \text{type}&h&v&\text{permutation}\\ \hline
 a&1&1&\mathrm{id}\\
 b&1&-1&(a\,b)(c\,d)\\
 c&-s&s&(a\,c)(b\,d)\\
 d&s&s&(a\,d)(b\,c)
\end{array}
\]
The multiplication acts on the stubs as well. For example, if \(a\) is largest we multiply by
the pattern of type \(c\), and carry the same permutation through the weights and boundary
data. On even tori all four multipliers are periodic. On the plane they are invariant under
both diagonal unit translations. We work in the relative arrows \(\epsilon\) for type \(c\). In
order of the diagonal agreements below the weights after division by \(c\) are
\((1,A,B_1,D)=(1,a/c,b/c,d/c)\), as in Section~\ref{sec:I}.

To write \(\epsilon_e=s_f s_{f'}\), we may choose the sign of one
face and propagate it along dual paths. The product around each dual
plaquette is \(+1\), so this gives exactly two lifts on the plane.
On the torus a path can return to its starting point with the opposite
sign. The two products \(\alpha,\beta\in\{\pm1\}\) along fundamental
dual cycles are the only obstructions. We represent these holonomies
by a field \(b^{\alpha,\beta}\) equal to \(1\) off two transverse
seam sets and to the corresponding sign on each seam. Then
\[
 \epsilon_e=b^{\alpha,\beta}_e s_f s_{f'},\qquad
 Z_{\mathrm{arrow}}=\frac12\sum_{\alpha,\beta=\pm1}Z_{\mathrm{face}}^{\alpha,\beta}.
\]
Here \(Z_{\mathrm{face}}^{\alpha,\beta}\) sums over periodic face
variables with the indicated seams. The holonomies determine the sector
uniquely and the lift within it is two-to-one. This count works on
any torus in the chosen variables. For \(V\) vertices the cycle space
of minus edges has dimension \(V+1\), of which the face boundaries
span \(V-1\). The two independent windings supply the difference.

With all exterior stubs positive, exterior faces can be fixed plus and the remaining face bits are
free. In a strip, with bottom and top words \(x,y\), the plaquette at index \(i\) uses
horizontal carrier signs \(x_{i-1}y_{i-1},x_i y_i\) and vertical signs
\(x_{i-1}x_i,y_{i-1}y_i\). Its weight depends on
\[
 (x_{i-1}y_i,x_i y_{i-1})=(++),(+-),(-+),(--)
\]
respectively. All entries are positive at physical parameters.

\paragraph{Gibbs laws under the two-to-one lift.}
The image of a face Gibbs law is arrow Gibbs, and the fair two-lift of any arrow Gibbs law is
face Gibbs. For a rectangle, fixing every exterior arrow fixes the spins on the exterior
connected dual component up to a common flip. Each allowed inner change is a unique flip set of
the inner faces once this sign is fixed.

Indeed, integrating the relative products of any finite arrow change
from outside a box enclosing it gives a unique finite flip set.
Conversely, its edge boundary gives the arrow change. Thus the ratios
of conditional masses on all pairs of finite modifications
are precisely the same on the two spaces. For the fair lift, fixing a distant spin selects one
of each pair of lifts with constant conditional factor \(1/2\). For projection, summing over
that sign preserves the ratios. Positive finite specifications are determined by these ratios
on their finite fibers. It suffices to check increasing rectangles, by the tower property.

We recall the elementary extreme-point facts used below. On finite alphabets these
specifications have compact convex sets of laws, since their defining finite conditional
equalities are closed. Existence follows by taking finite box limits. A nontrivial tail event
gives a decomposition by conditioning. Conversely in a decomposition a bounded density of a
component with respect to the original law is measurable outside each box, by the common
conditional distribution there, hence is tail measurable by reverse martingale convergence.
Thus extremality is equivalent to triviality of the tail.

A closed affine identity holding at all extreme points holds throughout by compact convexity.
One can see this by maximizing a continuous linear test on the compact set, then successively
maximizing a countable separating list of cylinder probabilities on the resulting compact
faces. Their intersection is a single extreme point. In particular a finite proposed list of
extreme laws suffices if every extreme law belongs to their convex hull. The simultaneous flip
of both colors is consequently invisible to arrows.

The lift also tells us which seams enter the pressure calculation.
Let \(F_n(t)\) act from bottom face words to top face words. In each
subspace of the global sign flip, the representative \(x_0=+\)
identifies a basis with the even-parity vertical words. The resulting
blocks are the even restrictions of \(T_I,T_Z\). Indeed, in the odd
block the two horizontal initial signs enter with opposite coefficients,
accounting for \(Z\). In particular the face families are commuting
normal, have norm at most two, and
transpose corresponds to \(\gamma-t\). They have shifts \(S,S^{-1}\) at the two endpoints,
\((Sx)_i=x_{i-1}\).

We first compute the normalized physical pressure, the log partition
sum per vertex in the rectangular limit, in the ordered region. All
width limits for the cyclic row are along even widths. For width \(n\)
and even height \(k\) a sufficiently large fixed multiple of \(n\),
the normalized arrow torus sum is \(2+o(1)\) by the gap, since
\(2^n(1-\eta)^k=o(1)\). Boundedness of the interaction compares the
four face seams and the free rectangle up to a perimeter factor.

To pass to arbitrary aspect ratios we tile a large rectangle by copies
of one fixed rectangle, leaving strips at its boundary. Removing the
interactions across the cuts changes the logarithm by at most a
constant times the total cut length. The strips contribute at most a
constant times their
area. After division by the area and passage to upper and lower limits, the error is at most a
constant times the perimeter-to-area ratio of the fixed tile. Growing the tile gives the common
limit, zero by the torus computation. Applying the estimate once more to an arbitrary fixed
tile gives a uniform \(O(\text{perimeter})\) bound for the log partition sum on every
rectangle, including prescribed exterior faces.

\paragraph{The critical limit at fixed width.}
At \(c=a+b+d\) the scaled strip shrinks, so we return to the unscaled
variable \(u\). At \(k=1\) the function \(s(u)\) becomes \(\tan u\),
with \(0<u<\lambda<\pi/2\). The inverse relations are
\(\tan^2\lambda=D/(AB_1)\) and \(\tan u=B_1\tan\lambda\). In this
coordinate the normalized rows converge on compacta through both edges.

Indeed, with \(\delta=\pi/(2I)\), the series for \(f\) becomes a
Riemann sum in \(j\delta\) with \(P=\delta I'\), \(\gamma=\delta\lambda\),
\(t=\delta
u\). The summand divided by \(\delta\) is bounded at zero
and decays exponentially at infinity locally uniformly for
\(-\epsilon<\Re u<\lambda+\epsilon\), where
\(\epsilon<\min(\lambda,I'-\lambda)\). The gates converge by the
Jacobi equation or the imaginary transformation. The norm bounds thus
pass at each fixed width. The double tensor at zero gives the disk
inversion estimate directly, and continuity of the real pressure gives
the perimeter pressure bound. These are the inputs needed for the period
argument. No critical gap is claimed here.

\subsection{Annular comparison under arbitrary exteriors}\label{sec:III2}

\begin{proposition}[Two diagonal periods]\label{periods}
For the ordered and critical face interactions, every face Gibbs law is invariant under
\((1,1)\) and \((1,-1)\). Its arrow image has the same periods.

More generally the period conclusion for face spins holds for a translation-invariant
positive binary plaquette interaction with the perimeter bound of
Section~\ref{sec:III1} and the following properties in both coordinate directions.
The physical interaction is an interior member of a strip family of local
weights, holomorphic through the closed strip and real on the real axis.
At either end the local weight is the indicator of the corresponding shifted
equality of the two bits. The bulk-normalized even cyclic rows are commuting
normal matrices, of norm at most a common \(B\ge1\) on the strip,
and transpose at complementary arguments. They satisfy the disk inversion
\eqref{eq:III1} at zero.
\end{proposition}

If an extreme law differed from a diagonal translate, the two laws
could be distinguished on distant rings with error tending to zero.
We shall see that moving the middle ring of a short annulus by one
diagonal step preserves vanishing probabilities along suitable radii.
The contradiction will require both analytic bounds, to move an inserted
row across the strip, and entrywise positivity, to keep track of events
during the insertion.

In this subsection \(t\) denotes the spectral variable on either scale,
and \(u\) the physical point in that same coordinate. Thus in the
ordered strip \(u\) here is the physical parameter of the introductory
theorem multiplied by \(\pi/(2I)\), whereas at criticality we use the
unscaled parameter. With \(P_n=F_n(u)\), \(U_n(h)=F_n(h)S^{-1}\), we
have \(U_n(0)=I\) and
\begin{equation}\label{eq:III1}
 U_n(h)U_n(-h)^{\mathsf T}=I+O(e^{-cn})
\end{equation}
in a fixed complex disk by Section~\ref{sec:I5}. A uniform bound on \(P_n^\ell U_n(h)\) for
some fixed integer \(\ell\) holds on an open neighborhood of \([0,u]\).
Here \(B=2\) for the eight-vertex families. Transposition gives the
corresponding inversion at the opposite edge.

Indeed on each simultaneous eigenline the log modulus of the normalized row is harmonic in the
disk by \eqref{eq:III1}. On its inner half the area integral of the absolute log is at most
\(C(1+\log(B/|v(u)|))\) by mapping the strip to the disk centered at \(u\) and integrating
circular supermeans as in the proof of \eqref{eq:I3} in Section~\ref{sec:I}. The inverse
derivative is bounded on the image of the small half disk including its boundary arc.
Reflection by \eqref{eq:III1} supplies the other half. The mean value property on a smaller
disk gives the asserted bound on multiplying by a sufficiently high power. A line vanishing at
\(u\) costs nothing. The same bound works with either matrix transposed.

For small real \(|h|\) we also need entrywise positivity of \(P_n U_n(h)\),
even after transposing either factor. For fixed bottom and top rows,
summing over the intermediate word expresses each entry, apart from the
permutation, as the trace of a product of two-by-two matrices indexed by
the previous and current intermediate bits. At zero the last gate forces
the previous bit, or the current one for the transpose. Its sign depends
only on the fixed outer row. When the previous bit is forced, transposing
the product and reversing the scan makes this the output bit. Each
matrix then has exactly one nonzero column at zero with two strictly
positive entries, grouping consecutive sites if needed to align the
forced column.

At a cut with forced output \(s\) the useful row basis is
\(e_s-\varepsilon e_{-s},e_{-s}+e_s\).
For sufficiently small fixed \(\varepsilon\) both input basis vectors go to positive multiples
of \(e_s\), which has strictly positive coordinates in this basis. There are only finitely many
local possibilities. The transformed matrices stay strictly positive by continuity and the
changes of basis cancel in the trace. Further physical rows preserve positivity.

\subsubsection*{Inserting one shifted row}

We first show that the two factors in the inversion identity can be
varied independently in a vanishing matrix element. We suppress the
width and allow an arbitrary auxiliary identity as a tensor factor.
Suppose \(v,w\) are bounded nonnegative vectors with
\(v^tP^{2\ell}w\to0\). The two vectors
\[
 (P^\ell U(h))^t v,\qquad P^\ell U(-h)^t w
\]
are uniformly bounded and holomorphic near zero and nonnegative on
the real diameter. For the same real parameter in both vectors, their
bilinear pairing tends to zero by commutation of all row factors and
their transposes and by \eqref{eq:III1}.

The passage to independent real arguments uses positivity coordinate
by coordinate. We normalize each coordinate pair by the square root
of the circular mean of the sum of its squared moduli on a smaller
circle, omitting zero denominators. By Cauchy's formula these normalized pairs lie in
a compact family on a still smaller disk. Giving each pair weight
equal to its squared denominator produces measures of bounded mass.
In any subsequential weak limit the integral of the product vanishes
at every common rational argument on the real diameter. By
nonnegativity, almost every pair has product zero simultaneously on
this dense set. Analyticity forces one member of such a pair to vanish
identically. Its product therefore vanishes even with the arguments
chosen independently.

We may now set one argument to zero and continue in the argument of
the remaining \(U\), namely \(-h\) for the transposed factor. Every
locally uniform subsequential limit of the bounded scalar functions
vanishes near zero, hence also at \(u\) by the identity theorem.
Normality gives convergence there. This inserts \(PS^{-1}\) or its
transpose without disturbing the vanishing limit. Starting at the
other endpoint with \(F_n(\gamma-h)S\) and continuing to \(h=\gamma-u\)
gives the opposite shift, with \(\lambda\) in place of \(\gamma\) in
unscaled units. We may thus insert \(PS\) or \(PS^{-1}\), or either
transpose.

Removal of a row requires one further approximation. After multiplication
by the shifted transpose, we use a polynomial approximation to the
reciprocal of \(PP^t\) on the positive spectrum, with the remaining
powers of \(P\) controlling the contribution near zero, taking
\[
 p_k(x)=\frac{1-(1-x/(B^2+1))^k}{x},
 \qquad p_k(0)=\frac{k}{B^2+1}.
\]
For example, inserting \(P^t S\) and \(j\) pairs \(PS,P^t S^{-1}\)
gives \(P^{2\ell}P^t S\,(PP^t)^j\). At fixed \(j\) these factors are
bounded and nonnegative, so each insertion can use the original
\(2\ell\) rows by absorbing the earlier factors into one endpoint.
Taking finite linear combinations permits each fixed polynomial. The error in approximating
\(P^{2\ell-1}S^{\mp1}\) tends to zero since it is bounded by
\[
 \sup_{0\le x\le B^2} x^{(2\ell-1)/2}\bigl(1-x/(B^2+1)\bigr)^k\longrightarrow0 .
\]
The argument also applies with the physical transpose and with a
diagonal event test to one side.

\subsubsection*{Comparing translated middle rings}

For square spin rings \(S_i=\partial[-i,i]^2\), write \(\alpha_i\) for the partition sum inside
with ring fixed, including every plaquette of the square exactly once, \(\pi_i\) for its
marginal under an arbitrary face Gibbs law and \(\beta_i=\pi_i/\alpha_i\). Denote by \(L_{rs}\)
the intervening plaquette sum. The two-ring law is
\(\alpha_r(x)L_{rs}(x,y)\beta_s(y)\) by DLR. Let \(w_i=\log(\alpha_i/\sqrt{\pi_i})\),
\(H_i=\mathbb E w_i\). Then \(|w_i|\le C(i+1)\) by the pressure bound and uniform finite
energy. We take \(m=2\ell\ge2,s=r+2m\), leaving precisely the length
needed for a row insertion on either side of the middle ring.

We can afford to discard the corners because the thickness of the
annulus is fixed. On each side we keep an even interval inside
\([-r+4,r-4]\) omitting a bounded number of end sites, and close the
strip by one wrap plaquette at each depth. On the restricted endpoints
the product of the four cyclic kernels of length \(2m\) is comparable
to \(L_{rs}\) by factors depending only on \(m\). Indeed we omitted
only a bounded number of plaquettes and spins, and each local weight
lies between two strictly positive constants. Here the four matrices
are physical rows or transposes by symmetry under interchange of axes.
In the general statement each direction has its own cyclic family.
The restriction has bounded multiplicity, so the norm bound and
Cauchy--Schwarz give
\[
 \mathbb E e^{-(w_r-w_s)}
 =\sum\sqrt{\pi_r(x)}L_{rs}(x,y)\sqrt{\pi_s(y)}\le C_m.
\]
Telescoping and the linear bound give arbitrarily large radii with
\(H_r-H_s\le B\) for a fixed sufficiently large \(B\). At these radii
\(\mathbb E|w_r-w_s|\le B+2C_m\). We can therefore retain probability
at least half by keeping only pairs whose integer parts of \(w_r,w_s\)
differ by at most a fixed \(J\). This restriction lets us balance the
two endpoint vectors without changing their product. In the auxiliary
copy indexed by the bin pair \(i,j\) we take \(e^{-i}\alpha_r\) and
\(e^i\beta_s\) on the respective bins. Their entries are bounded by
\(e\sqrt{\pi_r}\) and \(e^J\sqrt{\pi_s}\), and each word appears in
at most \(2J+1\) copies. Summing over the bounded fibers of the
restrictions still gives vectors of bounded norm.

Suppose along these radii that the law on the ring of radius \(r+m\)
and its translate by \((1,1)\) or \((1,-1)\) have overlap tending to
zero, where overlap is the sum of the pointwise minima of the masses.
There are then events with probabilities tending to zero on the
original ring and to one on the translated ring.

For the corresponding diagonal test to make sense both before and
after translation, we read only indices two sites inside the retained
interval on each strip and complete the omitted spins with plus signs.
This preserves both vanishing errors. Indeed, under either law, given
the retained spins any one assignment of the discarded spins has
probability at least \(p^C\), with \(p>0\) a uniform single-site lower
bound and \(C\) independent of \(r\). The matrix element with this
projection between the four pairs of half strips tends to zero, since
extending the strips to the annulus with these finitely many middle
spins prescribed costs only a bounded factor and preserves every bit
read by the test.

A translation has a normal and a tangential component on each side.
In the coordinates \((i,\pm(r+j))\) and \((\pm(r+j),i)\), translation
by \((a,b)\) changes \((i,j)\) by \((a,\pm b)\) and \((b,\pm a)\),
respectively. Thus between the inner ring and the test we need a power
\(m\pm1\) and a shift by one in the appropriate direction. Between the
test and the outer ring we need the complementary power and the inverse
shift. The insertion argument applies successively since each change
uses an untouched length-\(m\) factor, while the other sides and the
endpoint registers remain bounded and nonnegative. The translated
matrix element still tends to zero.

But the coordinates now read by the test are exactly those on the
translated ring. The complementary projection therefore also gives a
vanishing matrix element. Adding the two tests on their common index
set removes the projection, and the opposite shifts cancel through the
commuting powers on each side. What remains is the unrestricted strip
element on the selected bins, bounded below by a constant times half.
This is impossible.

For a tail-trivial measure two distinct translates would be separated
by their ring laws with error tending to zero along \emph{every}
sequence. Indeed, the conditional probability of a distinguishing
finite cylinder given the exterior is the same function of the ring
under both laws, yet converges to different constants by reverse
martingale convergence. Thus each extreme face Gibbs measure, and
by convexity every face Gibbs measure, has periods \((1,1),(1,-1)\) in
face coordinates. This excludes all nonperiodic extremal laws in the ordered and critical cases
without assuming a phase count. The statement passes to the arrows via the fair lift. In the
original coordinates the two periods preserve the gauge.

This proves Proposition~\ref{periods}.

\subsection{Band entropy and row marginals}\label{sec:III3}

Periodicity lets us repeat a band of rows. We shall use this freedom
twice, first to show that a single row determines the plane law and
then to realize that row at the symmetric point of the strip.

A row here consists of all faces at one fixed height. Its nearest-neighbor
products form the row of crossing arrows. We write \(h\) for the entropy
per horizontal site of a finite list of rows and \(s\) for planar entropy
density, blocking pairs of columns for period two. If \(W\) is the log
normalized plaquette interaction, every periodic face Gibbs law satisfies
\begin{equation}\label{eq:III2}
 s+\overline{\mathbb E W}=0.
\end{equation}
Indeed in a rectangle the conditional entropy given the boundary is the expected log partition
function minus the expected log weight. Dropping that conditioning changes entropy by at most
the entropy of the boundary.

We shall need the converse Gibbs criterion. For any periodic law the
left side is at most zero by relative entropy, and equality implies
the Gibbs equations. Indeed, in a large rectangle we condition on the
complement of separated translates of a fixed block with a common
residue. Under the finite reference measure these blocks are then
independent with their prescribed specifications. The chain rule and
convexity bound the relative entropy below by the sum of the expected
relative entropies of the individual conditionals given a fixed finite
surrounding window, provided the spacing exceeds that window. If a
specification fails, some finite window detects it by martingale
convergence. Repeating this window gives a positive entropy cost per
site, contradicting equality.

For an even-height band between two translates of the same row law \(\rho\), the entropy of the
band less \(h(\rho)\) is at least the height times \(s\). This follows by chaining rows, or
from concavity in the number of blocks of rows of the horizontal entropy rate by strong
subadditivity. Indeed, in the chain rule on a finite word, conditioning
on the entire past in row-major order bounds each term from below.
Averaging these site conditionals over residues gives \(s\), by upper
approximation with fixed past windows and vanishing boundary fractions.

Given entire separator rows, joining independent bands costs exactly the entropy rate of the
separator at each join. For stationary horizontal processes \(A,B\), the rate \(h(A,B)-h(B)\)
equals the conditional entropy at the origin of \(A\) given its whole past and all of \(B\),
using paired sites for period two. This follows by bounding finite-word terms from below by
full conditioning and from above by fixed windows and then enlarging them. Hence the stated
rate identity for conditionally independent bands.

\begin{lemma}[Determination by a single row]\label{rowunique}
Once the two diagonal periods hold for every Gibbs law of the plaquette interaction, its Gibbs
laws are determined by the marginal of one full row.
\end{lemma}

Suppose two Gibbs laws have the same row marginal \(\rho\). We can
alternate bands of equal even height from the two laws since both
endpoint transition kernels preserve \(\rho\). The alternating kernels
define a two-sided periodic process of interface rows. Given these
rows we fill the bands independently according to their respective
conditional laws. Each band thus retains its original marginal.

The issue is whether the joins preserve the Gibbs property. For a stack
of \(k\) bands of height \(b\), the horizontal entropy rate is at least
\(h(\rho)+kbs\) if the densities coincide, and in general at least
\(h(\rho)+b\sum_{j=1}^k s_j\), where \(s_j\) is the entropy density
of the law used for band \(j\). The expected log weights add without
correction since each plaquette belongs to just one band. Dividing by
\(kb\) and passing to the limit gives a nonnegative variational sum.

The converse criterion following \eqref{eq:III2} now makes the joined
law Gibbs. Its period two in height, proved in Section~\ref{sec:III2},
identifies the laws of corresponding windows in consecutive bands.
Since the common even height can be arbitrarily large, the two original
laws agree on every finite window. This proves Lemma~\ref{rowunique}
whenever the period conclusion holds for the chosen model.

\begin{lemma}[Transfer of a row marginal to the midpoint]\label{transfermid}
The row marginal of an extreme face law at an interior real parameter occurs as the row
marginal of a Gibbs law at the midpoint of its strip.
\end{lemma}

Fix \(P,\gamma\) in the ordered case. As in Section~\ref{sec:III2},
\(u\) denotes the physical point in strip coordinates, with midpoint
\(g\). At criticality we use unscaled \(u\), and in the formulas
below \(g\) then denotes \(\lambda/2\).
Let \(\rho_0,\rho_1\) be successive row laws of the extreme state.
They differ by one horizontal shift. Tail triviality gives decorrelation
of fixed windows at diverging distances, so empirical word frequencies
along even shifts converge in probability to their respective expectations.

To preserve these frequencies as the parameter varies we first need
a lower bound at the physical point. For even length \(n\) let \(v_0,v_1\)
be the unit vectors whose entries are the square roots of the
corresponding row probabilities. Jensen's inequality for the pair of rows gives
\begin{equation}\label{eq:III3}
 v_1^t F_n(u)v_0\ge e^{-C}.
\end{equation}
Indeed, the lower bound on the logarithm is the joint word entropy
less half of each marginal entropy, plus the expected normalized log
weights. The entropy term is the average of the two conditional
entropies. Each is at least \(ns-O(1)\) by the row order argument
forwards or backwards, since one translation exchanges the row
residues up to a horizontal shift. The extensive terms cancel by
\eqref{eq:III2}, leaving only a bounded cost at the seam.

We now restrict the vectors to typical sets for increasing finite
lists of words, chosen so that the retained probabilities tend to one.
By the norm bound this costs \(o(1)\) in \eqref{eq:III3}. The trimmed
scalar matrix elements are bounded analytic functions on the strip,
and every compact-open subsequential limit is nonzero at \(u\).
Away from its isolated zeros the logarithms of the real matrix
elements divided by \(n\) therefore tend to zero along this subsequence.
On every closed real interior interval positivity and bounded log
derivatives per plaquette make these normalized logarithms equi-Lipschitz.
Approximating any zero by nearby nonzeros gives the same conclusion
there. Since this argument applies on arbitrary subsequences, we obtain
the full exponential-scale limit at the midpoint.

Normalizing the summands at the midpoint now gives a joining on cyclic
words. For the retained endpoint vectors \(v_i\) write \(q_i=v_i^2\)
entrywise. Their masses are at most one. For the normalized joint mass
\(J_n(x,y)\) proportional to \(v_1(y)F_n(g)_{y,x}v_0(x)\) and its
marginals \(p_i\), we have the exact identity
\[
 \log Z_n=H(J_n)+\mathbb E_{J_n}\log F_n(g)_{y,x}
       -\tfrac12\sum_{i=0}^1\bigl(H(p_i)+D(p_i\|q_i)\bigr).
\]
Here \(H\) is Shannon entropy and \(D(p\|q)=\sum p\log(p/q)\ge0\)
even for subprobabilities \(q\). Dropping these relative entropy terms
bounds the log normalizer above by the average of the two conditional
entropies plus the expected log weights. By concavity of conditional
entropy the bound persists when we average over even cyclic shifts.

Only after this averaging do we extend the words periodically and
take a local weak limit. Typicality gives the prescribed marginals.
Partitioning into fixed even blocks and dropping conditioning outside
each block bounds the limsup of each conditional entropy per site by
the limiting rate upon increasing the block size. The resulting
joining \(J\) therefore satisfies
\[
 h(J)-\tfrac12(h(\rho_0)+h(\rho_1))+\overline{\mathbb E_J W_g}\ge0.
\]
We concatenate \(J,J^t\) alternately with conditional independence.
Reflection preserves the midpoint interaction, so the last inequality
gives a nonnegative variational sum for the plane law. The converse
criterion following \eqref{eq:III2} gives equality and the Gibbs
property, proving Lemma~\ref{transfermid}.

For counting arrow laws one must still account for the two lifts of
a row. If two extreme face laws give the same crossing arrows in law,
their equally symmetrized row lifts coincide. The extreme row marginals
are ergodic under even shifts, and empirical frequencies separate
distinct ergodic word laws. Hence the two row laws agree up to a
global spin flip. Lemma~\ref{rowunique} then identifies the plane
laws after the same flip, if needed.

\subsection{From the symmetric strip to all ordered weights}\label{sec:III4}

\begin{proposition}[The segment of ordered arrow laws]\label{count}
At each ordered point the set of arrow Gibbs measures is a segment. Its endpoints are
translation invariant in relative arrows and have respective vertical means \(\mathcal P\) and
\(-\mathcal P\).
\end{proposition}

At the midpoint reflection allows us to close a band into a cylinder
without prescribing rare endpoint words. The entropy of this cylinder
will give a lower bound on a transfer matrix element between unit
vectors, precisely the bound missing for an arbitrary exterior.

We restrict an extreme face law to a band of height \(n/2\) with
\(4\mid
n\) and join it to a reversed copy, independent conditional on
the two endpoint rows. The cylinder is horizontally two-periodic and
agrees with the plane in either half after reflection. Writing \(B\)
for the band and \(Y_0',Y_1'\) for its two face boundaries, we obtain
the column entropy rate
\[
 2h(B)-h(Y_0',Y_1')\ \ge\ 2\bigl(h(\rho)+ns/2\bigr)-2h(\rho)=ns .
\]
The divisibility \(4\mid n\) ensures that both boundary marginals are
\(\rho\). The average normalized log weight per column is \(-ns\).

Passing to arrows preserves the entropy rate provided we retain the
arrows between successive columns. Indeed, on any finite consecutive
string the full collection of edge products determines the spins up
to one common flip.

A column word \(Y_j\) in this cylinder records the horizontal arrows
crossing the transverse cut, namely the products along a vertical face
column. The vertical arrows at all vertices between successive words
serve as transition labels. Summing them gives exactly the ordinary
periodic column matrix \(T_I(g)\), since exchanging both inputs and
both outputs preserves the staggered tensor and interchanges columns
and rows. No signed trace enters the entropy bound.

Let \(b_j\) be the unit vector of square roots of the probabilities of \(Y_j\). For each even \(k\),
\begin{equation}\label{eq:III4}
 b_j^t T_I(g)^k b_j\ge1.
\end{equation}
Indeed the finite path entropy minus its initial entropy is bounded below by the sum of its
conditional entropy rates, and the two endpoint marginals coincide. For a path with its
transition labels included, write \(\mathsf L\) for its law and \(w\) for the product of the
local weights on it. Set \(Z=b_j^tT_I(g)^kb_j\) and let \(\mathsf R\) have mass \(b_j(y_0)w
b_j(y_k)/Z\). Then
\[
 \log Z-D(\mathsf L\|\mathsf R)
 = H(\mathsf L)-H(Y_j)+\mathbb E_{\mathsf L}\log w\ \ge 0.
\]
The products of the two endpoint factors contribute \(-H(Y_j)\) because \(k\) is even. This is
the same Jensen bound as in \eqref{eq:III3} and proves \eqref{eq:III4}.

The relative entropy of this path law from the normalized summands is at most the log of the
left side. For \(k=2\), with \(\Pi_n\) the leading projection, the strip theorem gives
\[
 1\le \|T_I(g)b_j\|^2\le
 (1+Ce^{-cn})\|\Pi_n b_j\|^2+
 (1-\eta)^2\|(1-\Pi_n)b_j\|^2 .
\]
Thus \(b_j\) lies within \(o(1)\) of the leading space. As \(T_I(g)\) is the identity there up
to exponentially small error, \eqref{eq:III4} for every fixed even \(k\) and Pinsker's
inequality give the same limiting path probabilities as the contractions with the projected
endpoint vectors. The transition labels are part of this comparison. Bounded marked insertions
have uniformly bounded norm by entrywise domination by the unmarked positive matrix.

In the transported basis the compressed matrices for fixed patterns
of crossing arrows between the columns are asymptotically diagonal.
Consider first a diagonal observable on a column word. By
Proposition~\ref{transport} and the locality estimates of
Section~\ref{sec:II1}, the empirical signs on any macroscopically long
subinterval tend in probability to \(\pm\mathcal P\). Thus the vectors
have asymptotically disjoint supports, and the off-diagonal entry tends
to zero. Moreover, up to sign the two vectors are within \(o(1)\)
of nonnegative unit vectors. Indeed, transport and reversal identify
the even-parity Perron vector with the sum of the two divided by
\(\sqrt2\), with positive sign by continuity. Restricting it to each
of the two disjoint typical sets proves the assertion.

An off-diagonal entry of a general bounded insertion is now bounded by its supremum times the
off-diagonal entry of the unmarked positive power between those nonnegative approximants, plus
\(o(1)\). That entry tends to zero by orthogonality and invariance of the leading space.

We pass to a single subsequence on which the diagonal contractions in
both transported backgrounds converge for all fixed windows. The two
vectors are approximate eigenvectors of eigenvalue one, so moving an
endpoint by any fixed number of columns leaves the limit unchanged.
The nonnegative approximants show that these limits define probability
laws. The ordinary strip equations away from the ends pass to the
limit, giving arrow Gibbs laws invariant in both coordinates and
exchanged by reversal. Their observed column words have means
\(\pm\mathcal P\).

Every fixed window fits in the original half of the folded cylinder.
By \eqref{eq:III4} and the compression argument the projection of any
extreme face law at the midpoint is a mixture of these two laws. The
coefficients are subsequential limits of the squared coordinates of
the projected endpoint vector in the transported basis. To see why
the coefficients are common to all tests, fix a column origin once
and for all. We may use arbitrarily long even segments to its right
in \eqref{eq:III4} with that same endpoint vector, and period two
moves any test into such a segment.

An arrow tail event pulls back to a face tail event. Thus the projection
of an extreme face law is itself extreme and must be one of the two
laws. Compact convexity gives the assertion for all laws at the midpoint.

For arbitrary anisotropy, we first lift an extreme arrow law to an
extreme face law. Indeed the fiber is nonempty by the fair lift, and
is a compact face of the convex set of face laws since projection is
affine and the image is extreme. An extreme point of the fiber is
therefore extreme in the full set.

By Section~\ref{sec:III3} a row of this lift occurs at the midpoint.
The midpoint law realizing the marginal need not itself be extreme.
What matters is that the crossing products of the prescribed row are
ergodic under even shifts. At the midpoint their law is a mixture of
two row laws separated by their empirical means and ergodic by
quasi-locality in the measured direction. Indeed rotation preserves
the unordered pair and exchanges the directions, or one may fold in
the other direction. A nontrivial mixture would give an invariant
event of intermediate probability. There are thus at most two possible
product row laws, whose face lifts up to sign determine the plane by
the last paragraph of Section~\ref{sec:III3}.

Both possibilities occur. For the actual positive \(T_I(u)\) the
same transported endpoints have nonnegative approximants and the
leading space and eigenvalue accuracy are unchanged. The preceding
construction thus gives limiting laws with the two crossing means.
This proves Proposition~\ref{count}. Interchanging coordinates and
using the two-state bound determines the magnitude of the mean in
the other orientation.

\subsection{The two orientations and field selection}\label{sec:III5}

It remains to decide whether the horizontal and vertical means in a
given pure law have the same sign. Near the regular point the answer
comes from a single gate. With the positive row endpoint approximants
the expectations of an outgoing horizontal sign and the corresponding
incoming vertical sign differ by \(O(u)\) as \(u\downarrow0\). Indeed
the insertion difference vanishes at the swap, leaving a gate of size
\(O(u)\), while the remaining open sweep with fixed carrier ends has
norm at most one. Since the magnitudes are fixed and positive, the
two signs agree near zero.

For each fixed local mark, the analytic bound on the complementary
open intervals and boundedness of the marked gates give equicontinuity
of the endpoint matrix elements inside the real strip. All subsequential
limits in the plus background have the specified vertical mean and
therefore the same law by classification. The horizontal mean is
continuous and has constant nonzero magnitude, so it stays positive.
Reversal changes both signs and gives the assertion for the other law.

\paragraph{Selection on the even torus.}
The field argument uses the following disk polynomial calculation from \cite[Section~2 of the
field supplement]{Bai}. For a minus incidence variable on each port the polynomial has constant
and degree-four coefficients one and pair coefficients \(A,B_1,D\) on complementary pairs. For
\(|z_1|=|z_2|=1\) it can be written
\[
 C+G z_3+z_1z_2(\bar G+\bar C z_3)z_4,
 \qquad C=1+u z_1z_2,\quad G=v z_1+w z_2
\]
up to naming the three coefficients \(u,v,w\), for which \(u+v+w<1\).
Since \(|C|>|G|\), nonvanishing in the last two open disks follows
by comparing the constant and linear terms in the fourth variable.
Indeed,
\[
 |C+G z_3|^2-|\bar G+\bar C z_3|^2
        =(|C|^2-|G|^2)(1-|z_3|^2).
\]
Scaling the three coefficients together from zero preserves this
inequality. With the second variable on its circle, the argument
principle keeps the zero count in the first disk equal to zero.
With the first variable now inside, the same argument applies to the
second. Gluing sends \(C+Dx+Ey+Fxy\) to \(C+Fz\), preserving this
property since setting \(x=y\) gives \(|F|\le
|C|\) by the root product.

In units \(c=1\), the torus partition function divided by \(e^{2Vh}\) is thus a degree \(2V\)
polynomial in \(e^{-2h}\) with constant term one and all roots of modulus at least one. Its log
divided by \(V\) is locally uniformly bounded in the disk by the inverse-root series. The
pressure includes the removed term \(2h\). If \(\zeta_j\) denote the roots and \(z=e^{-2h}\),
the remaining part is
\[
 -\frac1V\sum_{j=1}^{2V}\sum_{m\ge1}\frac{z^m}{m\zeta_j^m},
 \qquad |z|<1 .
\] Real pressures converge by the bounded face representation with four twists, so normal
families give convergence of derivatives at every \(h>0\). Translation and exchange of axes
identify the single edge mean with half that derivative.

To pass from the pressure to local correlations we use the edge
variables directly, setting the fugacities on positive stubs to zero.
Compare the Lee--Yang argument in \cite[Proposition~7]{FR}. Let
\(Z(\mathbf z)\) be the multiaffine polynomial after gluing, normalized
at the all-plus configuration. The probability that every edge in
a fixed set \(F\) is plus is the ratio obtained by setting \(z_e=0\)
for \(e\in F\) in the numerator. When the other variables equal
\(z=e^{-2h}\), this ratio is bounded on \(|z|\le r<1\) by
\((1-r)^{-|F|}\). Indeed, setting one variable at a time to zero costs
at most one such factor, since the root of each nonconstant affine
polynomial has modulus at least one.

The Taylor coefficients of the ratio stabilize locally. In the formal
series for \(\log Z\) a monomial can occur only on an edge set connected
by common vertices. Setting the other variables to zero separates the
vertex products over the components of the support, so the logarithm
adds. The log ratio thus uses only connected supports meeting \(F\).
Through degree \(m\) these see just the \(m\)-neighborhood of \(F\),
the same on all sufficiently large tori and in boxes with positive stubs.
Exponentiating preserves the agreement. For a fixed window we may take
\(m\) proportional to the side on a torus or to the distance from the
boundary in a box. Cauchy's estimate on a larger disk inside the unit
disk gives exponential convergence on compact subdisks. Inclusion-exclusion
now proves local convergence for every fixed \(h>0\) with either boundary
convention, to the same law.

The fair face lift of the positive state has variational value at
field \(h\) exceeding the zero-field pressure by \(2h\mathcal P\),
since there are two edges per vertex. Thus the variational inequality
following \eqref{eq:III2} bounds
the right derivative of pressure at zero below by \(2\mathcal P\).

For the opposite bound we first take the torus local limits at fixed
field. The local equations make them field Gibbs, and continuity makes
any subsequent zero-field limit zero-field Gibbs. Classification bounds
its means by \(\mathcal P\). Convexity therefore gives exactly
\(\mathcal P\) in the required order of limits. Since the endpoint
means are distinct, every subsequent zero-field limit is \(\mu_+\).

\paragraph{Simultaneous limits.}
When the field varies with the volume we need the relative masses of
the two phases on the zero-field torus. We return to \(T_N=T_I(u)\)
in bulk normalization. Here \(u\) is again the physical point on the
scaled strip of Section~\ref{sec:III2}, obtained by multiplying the
unscaled parameter by \(\pi/(2I)\). With \(\Pi_N\) the projection onto
the two leading lines, we first show
\[
 \sup_{\sqrt N\le j\le N}\|T_N^j-\Pi_N\|_{\mathrm{HS}}=o(1).
\]
The gap alone would leave an exponential factor from the dimension.
For an even \(k\) just above \(C\log N\), at \(g+iv\) the row is Hermitian
by crossing. The sum of the \(k\)-th powers of the absolute eigenvalues
is the torus trace. Interchanging axes and using Theorem~\ref{strip}
at width \(k\) bounds this trace by \(2^k(1+C'e^{-bk})^N\),
polynomial in \(N\) for \(C\) large. This holds uniformly in \(v\).
Between this line and the nearer outer edge, let \(\alpha>0\) be the
harmonic measure of the middle line seen from \(u\), taking \(\alpha=1\)
at the midpoint. Subharmonicity of the log modulus of each eigenvalue
and Jensen's inequality give
\[
 \sum_i |v_i(u)|^{k/\alpha}
 \le 2^{k(1-\alpha)/\alpha}
      \sup_v\sum_i |v_i(g+iv)|^k .
\]
Here the outer bound is two and the harmonic measure is common to all
lines. The gap on the remaining powers and the exponentially small
errors on the two leading lines prove the estimate.

Let \(A_N,B_N\) be the averages of the vertical and horizontal relative
signs separately. At zero field,
\(\mathbb E A_N^2\to\mathcal P^2\).
Indeed for two vertical edges at sites \(i,l\) on cuts separated by
\(j\) rows, the correlation is
\[
 \frac{\operatorname{tr}(Z_i T_N^j Z_l T_N^{N-j})}
      {\operatorname{tr}(T_N^N)} .
\]
If both gaps exceed \(\sqrt N\), write \(T_N^N=T_N^j T_N^{N-j}\)
and replace both powers by \(\Pi_N\) in numerator and denominator, with uniform error \(o(1)\) by
Hilbert--Schmidt Cauchy--Schwarz. In the transported basis each
compressed sign tends to \(\operatorname{diag}(\mathcal P,-\mathcal P)\)
by Proposition~\ref{transport} and the disjoint typical sets in
Section~\ref{sec:III4}. The denominator tends to two. The excluded
pairs have vanishing proportion.

The second moment tells us which states can occur after conditioning
on the empirical averages. To make this conditioning precise, we take
a joint subsequential limit of the local configuration and \((A_N,B_N)\),
writing \((A,B)\) for the limiting averages. The conditional local law
given these averages is almost surely zero-field Gibbs. Indeed, since
resampling finitely many edges changes the averages by \(O(N^{-2})\),
any continuous test of the averages can be carried through each finite
resampling identity with an error tending uniformly to zero.
Testing against the same functions before passage to the limit and
using translation invariance identifies the conditional means as \(A,B\).
Classification gives \(A=B\) and \(|A|\le\mathcal P\). The second
moment forces equality almost surely, and reversal gives equal masses
to the conditional laws \(\mu_+\) and \(\mu_-\).

When \(N^2h_N\to s\) with finite limit, the tilt of the joint law is
\(\exp(s(A+B))\), giving precisely \(p_s\). If \(N^2h_N\to+\infty\)
and \(h_N\to0\), finite-volume convexity instead gives
\(\liminf_{N\to\infty}\mathbb E_{N,h_N}[(A_N+B_N)/2]\ge\mathcal P\tanh(2s\mathcal P)\)
for every fixed \(s>0\). Letting \(s\to\infty\) and applying
classification to the zero-field limit points gives pure positive
selection. Reversal gives the other endpoint. Considering subsequences
in the extended real line also proves necessity of the stated condition
for pure selection.

The same calculation locates the first zeros. For the field partition
sum \(Z_N(h)\),
\[
 \frac{Z_N(z/N^2)}{Z_N(0)}\longrightarrow\cosh(2\mathcal P z)
\]
locally uniformly in complex \(z\), by boundedness of the averages.
Thus the closest pair of zeros to zero is
\(\pm i(\pi/(4\mathcal P)+o(1))/N^2\), by the argument principle on
small circles about the first two simple zeros and on a circle separating
them from the rest. The zeros are imaginary by the disk property and
reversal. For the general theory of zeros at phase coexistence see
\cite{BBCKK}.

\paragraph{Arbitrary boundaries at fixed positive field.}
Let \(\nu_h\) be the local limit at \(h>0\). For any fixed nonempty finite edge set
\(F\) and any square law \(\xi\) on \(Q_n\) at this field with admissible
stubs, we have
\[
 \sum_{x:\, F+x\subset E(Q_n)}
 \|\xi_{F+x}-(\nu_h)_{F+x}\|_{\TV}^2\le C_{h,F}(n+1).
\]
By conditioning and convexity this holds for every field Gibbs law.
A periodic law differing on one window would contribute order \(n^2\)
on its translates by a full-rank period lattice. Thus \(\nu_h\) is
the only periodic law. The estimate also holds on \(c=a+b+d\):
the disk property persists there by Hurwitz's theorem applied along
complex lines through zero, since the constant coefficient stays one.

To vary the local tests independently we need each edge to belong
to at most one perturbed block. We therefore divide the translates
into finitely many residue classes, with disjoint sets \(F_i\) within
each class. Let \(f_i\) be translates of one pattern indicator on \(F\).
In the positive-stub box the insertion \(\exp(\sum_i t_i f_i)\) gives
a polynomial \(Z_t(w)\) at common minus fugacity \(w\).
Fix \(z=e^{-2h}<r<1\). For \(|w|<r\) the polynomial remains nonzero
when all complex \(|t_i|<\eta\), with \(\eta>0\) independent of the
box. Indeed each block contributes the polynomial
\[
 \sum_{D\subset F_i} e^{t_i f_i(D)} r^{|D|}\prod_{e\in D}u_e ,
\]
where \(D\) lists the minus edges. At zero tilt this is
\(\prod_{e\in F_i}(1+r u_e)\), zero-free even on the closed unit
polydisk. Small tilts preserve nonvanishing, uniformly since the
block is fixed. The same contraction as above glues each \(u_e\) to
the corresponding edge variable, with \(w/r\) on the glued edges
and \(w\) elsewhere.

As a function of \(e^{t_i}-1\) the result is affine and zero-free
in a fixed disk about zero, with the other tilts still arbitrary in
their disks. The root bound gives a uniform bound on
\(\partial_{t_i}\log Z_t(w)\) in smaller disks, and Cauchy's estimate
bounds every Hessian entry there after a further shrinking.
For \(i\ne j\) the \(ij\) entry vanishes at \(w=0\) to order at least
\(c_F\operatorname{dist}(F_i,F_j)\). To see this we subtract the log
of the all-plus term and expand first in individual edge fugacities.
The connected-support argument now joins edges sharing a vertex or
a block. A mixed derivative needs a connected support meeting both
blocks, and each step has bounded length. Schwarz's lemma at \(w=z\)
therefore gives exponentially decaying off-diagonal bounds.
The absolute row sums are uniformly bounded.

Write \(\xi^+\) for the positive-stub law. Integrating the Hessian
along the real tilt segment and then changing the stubs gives
\[
 \log \xi\!\left[\exp\left(\sum_i t_i(f_i-\xi^+ f_i)\right)\right]
 \le C(n+1)+C\sum_i t_i^2 .
\]
Indeed in the face representation both laws sum over the same free
interior spins. Only \(O(n+1)\) boundary weights, field factors and
bounded tests can change, with uniformly bounded log cost per term.
Jensen's inequality with \(t_i=\varepsilon(\xi f_i-\xi^+ f_i)\)
for sufficiently small fixed \(\varepsilon>0\) bounds the sum of
squared differences by \(C(n+1)\). Summing over classes and patterns
gives the desired bound with \(\xi^+\) in place of \(\nu_h\). The
exponential fixed-window estimate above, summed over layers of the
square, absorbs the cost of this replacement.

\section{Disordered mixing and positive stubs}\label{sec:IV}

We shall need the disordered model twice. First we compare the joint
laws on a growing inner square under arbitrary admissible exteriors.
The same comparison will then allow us to move a marked edge in the
dual of a pinned ordered box, since away from the marks the dual is
disordered. The coupling adapts \cite[Sections~7--8 and 17]{PW}.
Positivity of every plaquette weight makes all face-spin words
admissible.

\subsection{The dual transfer matrix}\label{sec:IV1}

In the order of Section~\ref{sec:III}, write the staggered weights as \((C,A,B,D)\).
Before normalization these are \((c,a,b,d)\). The orthogonal matrix
\(H_2=2^{-1/2}\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\) on every port sends
them to
\[
 (C',A',B',D')=\tfrac12(C+A+B+D,C+A-B-D,C-A+B-D,C-A-B+D).
\]
This follows by summing the four even patterns and their reversals. The transformation is an
involution. In the strict disordered region \(C'>|A'|+|B'|+|D'|\) since the eight signed
inequalities reduce to positivity of the original weights and the four strict polygon
inequalities. Multiplication by a pure pattern before staggering changes
any even number of signs among the last three dual coordinates. We may
therefore arrange \(A',B'\ge0\), at the expense of leaving the sign of
\(D'\) undetermined. This change of gauge lifts to the faces by integration
of the relative signs. The lift is periodic since its gradients have period
two, and a coupling in the new gauge gives one in the original gauge by
undoing the same sign changes in both configurations.

Suppose first that \(A'B'>0\), with the normalization \(C'=1\). The
elliptic family of Section~\ref{sec:I} gives the weights
\((1,A',B',|D'|)\), with the hyperbolic limit discussed below when
the last coordinate vanishes.

For \(D'<0\) we must reverse the sign of just the mixed straight entries.
This can be done unitarily on the four legs. Indeed, with
\(G=\operatorname{diag}(e^{i\pi/4},e^{-i\pi/4})\), multiplication on both
sides of the gate by \(G\otimes G^{-1}\) has this effect, as does
multiplication on both sides by its inverse. Alternating the two choices
around an even row makes the carrier factors telescope. The physical
row becomes \(D_a T_{W'}
D_a\), where \(D_a\) is the alternating tensor
of \(G,G^{-1}\) and \(W'\) is the original seam conjugated by \(G\) or
its inverse. The Hadamard transformation requires only the seams
\(I,X\), which become \(I\) and a unit scalar times \(XZ\).

The identity \(D_a^2=Z^{\otimes n}\) shows why rows at unequal
parameters still commute. The intervening sign operator commutes
past either row up to the same fixed sign. The signed gates also
retain both boundary unitarities.

Transforming back by the real Hadamards preserves both unitarities, commutation and
transposition. At the two endpoints the gates are unchanged by Hadamard, being swap and its
partial transpose. In the interior the inverse transform is strictly positive on allowed
patterns for real parameters by the strict principal inequality.

The physical face row splits into even restrictions with seams \(I,Z\). In dual variables the
restriction for the untwisted seam becomes reversal-even, with the alternating phases
conjugating the involution to \(Y^{\otimes n}\) up to sign in the negative case. Since both
dual leading lines have even sign parity and opposite reversal, exactly one survives. The other
seam has no leading lines. Thus on normalized physical face rows there is one simple Perron
line of eigenvalue \(1+O(e^{-cn})\), with the rest bounded by \(1-\eta\). On complex interior
substrips the corresponding assertion is a modulus estimate, uniform on the whole middle line.
The leading eigenvalue on real arguments is positive by Perron and simplicity. The pressure is
zero in this normalization by the long torus argument. The period proof of
Section~\ref{sec:III} applies because the all-line inversion near zero follows by the same
double tensor with the physical gate, which is regular there, and all other hypotheses were
just verified.

\subsubsection*{The hyperbolic limit with positive off-diagonal weights}

When \(D'=0\), the parametrization has the limit \(P\to\infty\) with
\(\gamma\) finite and positive. Here
\(A'=\sinh(\gamma-t)/\sinh\gamma, B'=\sinh t/\sinh\gamma\), and we
recover the parameter from \(\cosh\gamma=(1-A'^2-B'^2)/(2A'B')\).

To retain uniform spectral estimates as the period diverges, we divide
\(h\) and the scalar \(\sigma\) multiplying \(R\) by \(q^{1/4}C^2\)
throughout the calculation, subtracting the corresponding logarithmic
constants from \(L,J\) with coefficients 1 and \(1/2\). Since the entries
of \(R\) are \(O(q^{1/4})\), it is the rescaled product \(\sigma R\) that
has a finite limit. The physical functions in
\eqref{eq:I3}--\eqref{eq:I6} of Section~\ref{sec:I} converge on fixed
compact sets, with upper bounds at logarithmic zeros.

In \eqref{eq:I7} a maximum of the periodic difference can be chosen on the central line by
subharmonicity between exceptional lines. Thus compactness at a bounded point still holds. The
limit on the unbounded cylinder has maximum zero there and is nonpositive everywhere. The
central-line inequality forces it to vanish on at least one entire open half cylinder by the
strong maximum principle.

Suppose we have obtained vanishing only on the right half. Just inside
\(\Re y=-g\), the first vector term of \eqref{eq:I1} has full exponential
size almost everywhere along the convergent subsequence by \eqref{eq:I5}.
By \eqref{eq:I6} and continuity the second is smaller by a fixed
exponential. The reverse triangle inequality now gives equality for the
limiting potential on an open set on the left as well. Interchanging the
two halves gives the converse implication. This proves \eqref{eq:I7}
and hence uniform separation, with the same count by continuity. Both
the physical strip and the period argument thus persist.

\subsubsection*{A vanishing off-diagonal dual weight}

When \(A'B'=0\), transposition if necessary gives \(B'=0\), and the
sign choices make both remaining entries nonnegative. In units \(C'=1\)
write \(A'=a,D'=d,a+d<1\). The physical face weight then takes the form
\[
 \tfrac12(1+a\,x_{i-1}y_i+d\,x_{i-1}x_i y_{i-1}y_i)
\]
up to interchanging diagonal directions. This is a conditional probability for \(y_i\) given
the preceding rows and earlier sites of its row. The free rectangle has log sum bounded by a
perimeter constant by summing in reverse order. Hence every translation-invariant Gibbs law has
pressure equality \eqref{eq:III2}. The per-site difference from equality is the relative
entropy of its one-site conditional given the lexicographic past from this kernel, so these
conditionals coincide.

This determines every spin monomial. Indeed, replacing the last factor
of a finite nonempty monomial by its conditional expectation reduces the
sum of absolute coefficients by a factor \(a+d\) at each step, apart
from terms already reduced to constants by cancellation. The remaining
expectation is bounded by the corresponding geometric power, proving
uniqueness among invariant laws.

In this last case the same rank-one spectral estimate holds directly. For each bottom arrow in
the dual model, summing over the outgoing vertical sign gives a two-state carrier matrix with
row sums 1 for a matching carrier, \(a+d\) for the other. Its determinant is \(d\). A matching
carrier remains matching the current bottom sign. Consequently across two different consecutive
bottom signs the product has maximal row sum at most \(a+d\).

For instance, in the order \(+,-\), with the incoming carrier indexing rows, the two matrices are
\[
 \begin{pmatrix}1&0\\a&d\end{pmatrix},\qquad
  \begin{pmatrix}d&a\\0&1\end{pmatrix}.
\]
One may move the seam cyclically by flipping the passed signs if the seam is \(X\). For that
seam there is always such a change in the twisted word. For the untwisted seam there is one
except on the two constant words. For a word with a change, the closure matrix, with the flip
included if necessary, has spectral radius at most \(a+d\) and determinant of modulus \(d^n\).
Its smaller eigenvalue in modulus is at most \(d^{n/2}\). The trace after closure is at most
\(a+d+d^{n/2}\) in the changing case by the product of the two eigenvalues and the row-sum
bound. These traces are the column sums of the dual row.

The two constant words are separate eigenvectors of eigenvalue \(1+d^n\) for the untwisted row,
since all vertices preserve the ordinary sign sum when \(B'=0\).

Normality holds here too. For \(a,d>0\) the nonnegative dual gates are limits of the preceding
family with \(P-\gamma\to D_0>0\), \(t\) finite, giving \(a=\sinh D_0/\sinh(D_0+t), d=\sinh
t/\sinh(D_0+t)\) by the half-period identity. Every such pair occurs by the hyperbolic
inversion above, and zeros follow by continuity. The same sector restriction leaves one leading
line. All nonleading singular values therefore satisfy a fixed gap.

\subsection{Decay across a straight gap}\label{sec:IV2}

The spectral gap controls each nonleading singular value, whereas the
variation estimate across a gap of rows involves their squared sum.
Counting them by the dimension would cost an exponential in the width.
We shall see that a logarithmic number of rows already reduces this
cost to a polynomial. For the positive face transfer \(F_n\), normalized
by its Perron eigenvalue, we claim
\begin{equation}\label{eq:IV1}
 \|F_n^j-v_n v_n^t\|_{\mathrm{HS}}\le C n^b e^{-cj},\qquad j\ge C_1\log n,
\end{equation}
where \(v_n\) is the positive unit Perron vector. In the strip case we
temporarily return to bulk normalization. The advantage of the middle
line \(t=g+iv\) is that the row is Hermitian. For even \(j\) the sum of
the absolute eigenvalues to power \(j\) is therefore the torus trace.
By symmetry of the face tensor under coordinate exchange we can compute
the same trace at width \(j\) and height \(n\). The uniform strip theorem
bounds it by \(2^j(1+Ce^{-cj})^n\), a polynomial in \(n\) when \(j\) is
even and comparable to a sufficiently large multiple of \(\log n\).

The harmonic-measure estimate of Section~\ref{sec:III5} carries this
polynomial bound to the real physical point, still with powers of order
\(O(\log n)\). After division by the Perron value, each remaining power
contracts the orthogonal complement by the gap. This gives \eqref{eq:IV1}.

When \(B'=0\), one can instead use a direct word count. For a binary word with \(k\) changes
around the seam, at least \(\lfloor k/2\rfloor\) disjoint changing pairs can be used, and at
least one when \(k>0\). The column sums above are at most \((a+d)^{\max(1,\lfloor
k/2\rfloor)}+d^{n/2}\) for these words. The dual matrices and their transposes have the same
column sums up to reversing the order and moving the starting point (a transpose reverses the
sweep, with a reflected seam). More directly, for a fixed top sign, summing over the incoming
vertical sign while scanning backwards gives the same carrier matrix by symmetry of the local
gate.

The product of the matrix with its transpose is positive semidefinite and is bounded in
quadratic form by the diagonal of its row sums by \(2xy\le x^2+y^2\). These row sums are at
most \((1+d^{n/2})\) times the corresponding one-step row sums. We use this majorant
only at power \(j_0=\lceil C\log n\rceil\) for sufficiently large \(C\).

There are at most \(2\binom nk\) words with \(k\) changes in either seam. Indeed
\(\max(1,\lfloor k/2\rfloor)\ge k/3\) for \(k\ge1\). For fixed \(a+d<1\) and large \(n\), the
exponentially small \(d^{n/2}\) and the extra prefactor can be absorbed into \(\rho^k\) for
some \((a+d)^{1/3}<\rho<1\), by first treating bounded \(k\) and then using \(k\le n\).
Eigenvalue monotonicity for positive semidefinite matrices bounds the trace of a positive
integral power by that of the corresponding diagonal majorant. The changing words give at most
\(2(1+\rho^{j_0})^n=O(1)\). Separately, the two untwisted constant words contribute exactly
\(2(1+d^n)^{2j_0}=O(1)\) to the unnormalized moment. Restriction to the
physical face sector leaves just one Perron line. After division of the
row by \(1+d^n\) and removal of this line, the squared Hilbert--Schmidt
norm at power \(j_0\) is bounded. Each of the \(j-j_0\) further powers
contracts the norm by a fixed factor less than one, giving \eqref{eq:IV1}.

Consider now an even torus with comparable sides. The effect of replacing
\(j\) unobserved rows by the Perron projection can be measured on the two
end words of the gap. Summing over them and applying Cauchy--Schwarz
bounds the cost in total variation before normalization by the left side
of \eqref{eq:IV1} times \(\|F_n^{m-j}\|_{\mathrm{HS}}\). The latter norm
is bounded when the remaining height is macroscopic, and the normalizer
tends exponentially to one. Replacing a second gap leaves two independent
stationary strings of rows.

In particular, two tori of the same width and comparable heights give
the same stationary string once we replace a macroscopic gap outside the
observed box. Doubling the periods alternately in the two directions,
we obtain a summable geometric series of errors. Convergence is thus
exponentially fast on boxes of side at most a fixed small fraction of
the periods. Comparing arbitrary comparable periods one at a time gives
the same plane law \(\nu\), which is Gibbs. For two sets in a square
of side \(M\) separated by a coordinate gap \(j\), we obtain
\begin{equation}\label{eq:IV2}
 \|\nu_{U,V}-\nu_U\otimes\nu_V\|_{\TV}
                         \le C(M+2)^b e^{-cj}.
\end{equation}
Indeed, on tori several times larger than the square we can place one
gap between the sets and the other in the complement of the square.
For short gaps it suffices to enlarge the polynomial.

In the strip case, at the symmetric point the entropy folding of Section~\ref{sec:III4} can be
performed on \emph{face} columns themselves, with the unique leading line just proved. The same
argument using \eqref{eq:III4} determines every finite window by that line, so there is a
unique face law. By Sections~\ref{sec:III2}--\ref{sec:III3}, every extreme face row at any
physical point of this strip is the same midpoint row and determines its plane law. In the
degenerate case the invariant-law assertion above is enough for what follows.

\subsection{From a straight gap to a uniform comparison}\label{sec:IV3}

Throughout this subsection we work with the strictly disordered face interaction of Section IV.1, including the case of a vanishing dual coordinate.
The difficulty with \eqref{eq:IV2} is that an exterior surrounds the
observed set on all four sides. Cutting off the corners of a rectangle
leaves four straight pieces to which the estimate applies, but also
four openings. To close them we shall be free to vary the path through
each corner. Among many parallel rows we need only one on which the two
laws can be coupled at small average cost.

For two word laws let \(W_1\) denote the minimum expected Hamming
distance in a coupling. We use the conventions
\(D(P\|Q)=\sum_xP(x)\log(P(x)/Q(x))\) for relative entropy and
\(\|P-Q\|_{\TV}=\frac12\sum_x|P(x)-Q(x)|\) for total variation.
At any common history, positivity and bounded incident energy give a
fixed lower bound \(p>0\) on the conditional probability of either
sign at a free site. A flip at one site thus changes a marginal log
probability by at most a constant. For two such conditional word laws,
\begin{equation}\label{eq:IV3}
 D(P\|Q)\le D(P\|Q)+D(Q\|P)\le C W_1(P,Q),\qquad
 |\log(P(x)/Q(x))|\le C|x| .
\end{equation}
Indeed, the sum of the two entropies is the difference of the expectations
of the log ratio, to which we apply the Lipschitz bound in an optimal
coupling. In the next lemma \(M\) denotes a diameter.

\begin{lemma}[Average Hamming cost of parallel rows]\label{avgcost}
Let the aspect ratio of a rectangle of diameter \(M\) be bounded above and below. Uniformly
over two laws Gibbs inside it, the sum of the optimal Hamming costs of their parallel row
marginals is \(o(M^2)\).
\end{lemma}

We first estimate how much an external layer \(Y\) of a \(k\)-square
under \(\nu\) tells us about a typical row. Averaged over the choice
of row, the mutual information with \(Y\) is \(O(\log k)\). Indeed
we group the rows into classes modulo \(d=\lceil L\log k\rceil\).
Within each class the difference between summed
marginal entropies and joint entropy is \(o(1)\) by \eqref{eq:IV2}, since each row can be
coupled to a copy independent of all preceding rows in its class with error \(k^{-10}\), giving
conditional entropy loss at most \(h_2(k^{-10})+k^{-9}\log2\) by recording the error indicator.
The sum of their mutual informations with the layer is therefore at most \(H(Y)+o(1)=O(k)\) per
class.

For the same reason, if we retain blocks of length \(b=\lceil\sqrt k\rceil\)
in a row, separated by \(d\)-site gaps, the relative entropy of their
joint marginal from the product of their marginals is \(o(1)\). After
conditioning on the layer the expected relative entropy to that product
is at most the row information plus \(o(1)\).

The product law gives a common intermediate law for coupling the
conditional and unconditional rows. For either comparison, maximal
coupling one block at a time costs at most
\(b\sqrt{\lceil k/b\rceil D/2}\) by Pinsker, Cauchy--Schwarz and the
entropy chain rule. Even with the omitted gaps charged in full, the
average cost is \(o(k)\).

To pass to arbitrary exteriors, we tile the large rectangle by these
squares separated by single lines and average the grid position modulo
\(k+1\). Given the complement, the squares are independent. In each square we
couple each row marginal separately via the unconditioned reference
row at the corresponding position. For fixed \(k\) the sum of the costs in a square is a bounded
local function of its neighboring layer. Under either law the expectation
of its spatial average tends uniformly to the reference mean, since
every subsequential limit of spatially averaged translates is invariant
and Gibbs. The neglected fraction is \(O(1/k+k/M)\). Letting \(M\) tend
to infinity first and then \(k\) proves Lemma~\ref{avgcost}.

\subsubsection*{Completing a separating polygon}

Consider a rectangle whose shortest side exceeds \(6R\). Removing
\(R\) steps at each end of each side leaves four straight words.
Suppose the two laws agree on the prescribed values of these words
and are Gibbs at the remaining sites in the band of thickness \(R/2\)
to either side. We claim that a common adaptive rule can complete the
corners by paths displaced by at most \(R/4\) so that the laws \(P',Q'\)
of the records satisfy, for every fixed \(\epsilon>0\) and all large \(R\),
\begin{equation}\label{eq:IV4}
 P'\{\log(P'/Q')>\epsilon R\}\le e^{-c_\epsilon R},
 \quad \sum\min(P',Q')\ge\tfrac12e^{-\epsilon R}.
\end{equation}
The same assertion holds for a whole unpinned perimeter of length
\(O(R)\) with a band of width comparable to \(R\).

The point of allowing a displacement is that we can pay for short
connectors in return for a long stretch of small Hamming cost. We
reserve a fixed multiple of \(M\) sites at every turn and tip and
divide the remaining missing runs into segments of length \(M\), each
with margins of length \(\lfloor\delta M\rfloor\) at both ends. At a
common record we choose, in the unused middle rectangle, a parallel
row of minimum conditional cost among offsets at most \(\delta M/2\).
For fixed \(\delta\), Lemma~\ref{avgcost} gives cost \(o(M)\) for this
row. We reveal it first, then join its ends to the original line within
the margins at cost \(O(\delta M)\).

Disjoint rectangles and the reserved turns make the resulting polygon
simple. Each choice can be reconstructed from the observed spins in
either record, so the choice itself discloses no interior information.
The polygon separates the remaining sites even for the diagonal edges
of the plaquette interaction, since a unit diagonal cannot cross the
interior of a lattice edge.

By \eqref{eq:IV3} and the chain rule the conditional expectation of
the next log ratio is at most \(o(M)+O(\delta
M)\), and the increment
is bounded by \(CM\). Choosing \(\delta\) small and then fixing \(M\)
large makes the total drift less than \(\epsilon R/2\) for all large
\(R\), including the bounded leftover lengths. The bounded-increment
exponential inequality gives the first bound in \eqref{eq:IV4}.
Integration on the good event gives the second.

\subsection{Polynomial estimates on increasing length scales}\label{sec:IV4}

The coupling below will have to match a run of length \(l\) with
only a buffer of order \(l^{1/3}\) around its middle. Thus we need a
comparison on rectangles whose long side can be as large as the cube
of the buffer width. We first treat sides comparable to the buffer
and then increase the exponent by a half at a time.

For a rectangle \(A\) write \(A_t\) for its enlargement in maximum
distance and \(S_t\) for the boundary of that enlargement. Throughout
this subsection \(S\) denotes the buffer width. For every \(p>0\) we
claim that every law \(\xi\) Gibbs in \(A_S\) differs from \(\nu_A\)
on the whole of \(A\) by \(O_p(S^{-p})\) in total variation, for side
lengths at most \(C_0 S^b\) with \(b=1,3/2,2,5/2,3\). Constants may
depend on these indices.

We begin under \(\nu\) with
\(d(t)=\|\nu_{A,S_t}-\nu_A\otimes\nu_{S_t}\|_{\TV}\).
For \(S/8\le t\le S/2\) let \(B\) be the union of the four straight
parts of the boundary after trimming the corners by \(R<t/3\). Each
part has a coordinate gap of at least \(R\) from the union of the
other three and \(A_{t-R}\). We can therefore separate the four parts
successively by \eqref{eq:IV2} and then recombine their marginals.
The variation between the joint law of \(B\) and any inner set in
\(A_{t-R}\) and the product of their laws is at most \(C S^K e^{-cR}\).

Now fix a common retained word. For any two inner words on \(S_{t-R}\)
the corresponding laws on the outer boundary \(S_{t+R}\) have overlap
at least \(\delta=\frac12 e^{-\epsilon R}\). Indeed \eqref{eq:IV4}
gives this overlap for the records completing the corners. On matching
records the exterior laws are identical. This follows from the finite
DLR equation inside the polygon under the common reference law, since
the likelihood of a fixed inner word given the exterior is just the
value of the same interior kernel.

To see how much dependence survives this passage, consider the signed
difference of the laws of \((S_{t-R},B)\) with and without conditioning
on the word on \(A\). Its norm in the half-\(\ell^1\) convention,
averaged over that word, is exactly \(d(t-R)\). Indeed, we retain
\(S_{t-R}\) itself, and the conditional kernel adjoining \(B\) given
\(S_{t-R}\) is the same in both laws. Projecting to \(B\) alone gives
an average norm at most \(CS^K
e^{-cR}\).

Within each fiber of \(B\) the overlap cancels at least \(\delta\)
times the smaller of the positive and negative masses as we pass to
the outer boundary. The imbalance in each fiber is exactly what the
projection to \(B\) records. Averaging over the inner word thus gives
\[
 d(t+R)\le(1-\delta)d(t-R)+\delta C S^K e^{-cR}.
\]
For any prescribed power we take \(R=\lceil L\log S\rceil\) with \(L\)
large and then \(\epsilon
L<1/2\). Iteration to \(t_0=\lfloor S/4\rfloor\)
gives decay faster than that power, with monotonicity handling the
remainder. In particular the set \(E_0\) of boundary words at \(t_0\)
for which the conditional law of \(A\) differs from \(\nu_A\) by more
than \(S^{-p}\) has \(\nu\)-mass at most \(e^{-a_0}\) for
\(a_0=B_0\log S\) with any fixed large \(B_0\).

\paragraph{Exceptional sets under arbitrary exteriors.}
A set rare under \(\nu\) need not yet be rare under \(\xi\). We pass
outwards to events of successively smaller reference probability,
losing very little of their probability under \(\xi\). Given an event
\(E_j\) on \(A_{t_j}\) of reference mass at most \(e^{-a_j}\), let
\[
 R_j=\lceil L_1a_j\rceil,\quad t_{j+1}=t_j+3R_j+2,\quad a_{j+1}=2a_j .
\]
At the new radius let \(B\) denote the sides retained after trimming
by \(R_j\), and let \(E_{j+1}=\{\nu(E_j\mid B)>e^{-a_j/2}\}\).
By \eqref{eq:IV2},
\(\nu(E_{j+1})\le 2CS^K
e^{-cR_j+a_j/2}\le e^{-2a_j}\)
for \(cL_1>5\) and \(B_0\) large. On the other hand, once we have
completed the corners, the interior law given the record is common.
Thus \eqref{eq:IV4} bounds the conditional \(\xi\)-probability of \(E_j\)
at each fixed common retained word by
\(e^{\epsilon R_j}\nu(E_j\mid B)+e^{-c_\epsilon R_j}\).
Off the new exceptional set this is small enough to give
\(\xi(E_{j+1})\ge\xi(E_j)-2e^{-\eta a_j}\) for \(\epsilon L_1<1/8\).

We stop at the first \(a_j\ge\kappa S\). For fixed sufficiently small
\(\kappa>0\) the geometric sum of the increments keeps \(t_j<S/2\)
throughout, and increasing \(B_0\) makes the accumulated losses
\(O(S^{-p})\). The last event is now exponentially rare under the
reference law. It will suffice to find a common record enclosing
\(A_{S/2}\) inside \(A_S\) whose log likelihood ratio is at most
\(\kappa S/2\) except on a set of \(\xi\)-probability \(O_p(S^{-p})\).
Indeed the same interior kernel then transfers the last exceptional
set. For \(b=1\) the whole perimeter at depth \(3S/4\) is short
enough for \eqref{eq:IV4} to give this record.

\paragraph{Induction on the side length.}
For the passage from \(b\) to \(b+1/2\), this perimeter consists of
\(O(\sqrt S)\) runs of length at most \(S^b\). The difficulty is
confined to the ends of each run, where earlier observations may be
close. On a remaining run of length \(l>S^{1/8}\) we reveal the middle,
leaving \(\lfloor\delta
l\rfloor\) sites at either end, and repeat the
procedure on the two ends.

Each middle has a free buffer of at least \(c_\delta l^{1/b}\) from
the past and the outer edge. By the estimate at the preceding exponent
its two conditional laws differ by less than any inverse power of \(S\).
Since \(P\{P>eQ\}\le\|P-Q\|_{\TV}/(1-e^{-1})\), its log ratio is at
most 1 outside an event of superpolynomially small probability.

For sufficiently small \(\delta\) we have \(b\log2/\log(1/\delta)<1/8\),
so the recursion has \(O(S^{1/8})\) nodes per run. Even charging each
terminal run its full length up to a constant by \eqref{eq:IV3}, the
total log likelihood is \(O(S^{3/4})\) with the required tail. This
is sublinear in the buffer width and gives the desired record.

To finish each induction step, the conditional law in \(A\) given
\(S_{t_0}\) is the same kernel under \(\xi\) and \(\nu\). Hence
\[
 \|\xi_A-\nu_A\|_{\TV}\le S^{-p}+\xi(E_0).
\]
The last record comparison bounds the terminal exceptional probability by \(e^{-\kappa
S/2}+O_p(S^{-p})\). Summing the losses backwards gives
\(\xi(E_0)=O_p(S^{-p})\), completing the induction through exponent 3.
Here the subscript \(p\) denotes dependence of the constant on the
prescribed power.

\subsection{Coupling across a grid of squares}\label{sec:IV5}

We now return to the notation of the introductory theorem, so that
\(M\) is the largest weight and \(S\) the sum of the weights. The
letter \(d\) in the proposition denotes the box radius.

\begin{proposition}[Exponential mixing on the inner square]\label{spatial}
For \(2M<S\), two face laws with the given specification inside \(Q_d\) can be coupled to agree
throughout \(Q_{\lfloor d/4\rfloor}\) except with probability \(Ce^{-cd}\), uniformly in the
exteriors.
\end{proposition}

The polynomial estimate lets us match a square with high probability.
A single crossing between two matched squares may have much smaller
probability, but we have room for many trials. Once the probability
that all of them fail is small, disagreement deep inside the box will
require a long path of failures.

We first claim that a run of length \(m\) between two commonly matched
square faces, with transverse clearance at least \(m\), admits a full
agreement coupling with probability at least
\begin{equation}\label{eq:IV5}
 \exp[-C(1+\log m)^\beta],\qquad
                     \log 2/\log 3<\beta<1.
\end{equation}
Indeed, on a subrun of length \(l\) we first reveal the middle, leaving
\(\lceil l^{1/3}\rceil\) sites at either end. Its free buffer is at least
half the end length. Section~\ref{sec:IV4} therefore bounds the variation
distance of the two middle laws by \(O(l^{-2})\). A maximal coupling
costs at most \(l\) on disagreement, so
\(W_1(P,Q)\le l\|P-Q\|_{\TV}\). By \eqref{eq:IV3} the relative entropy
is \(O(l^{-1})\). The chain rule, with bounded terminal lengths treated
directly, gives \(D_l\le C+2D_{\lceil l^{1/3}\rceil}\). Induction yields
the asserted logarithmic power since \(2\cdot3^{-\beta}<1\). Jensen
and Cauchy--Schwarz give
\(e^{-D/2}\le\sum\sqrt{PQ}\le(2\sum\min(P,Q))^{1/2}\), proving \eqref{eq:IV5}.

We arrange the exploration so that every unsuccessful trial lies on
the exterior side of the eventual separating circuit. Fix a sufficiently
large odd \(m\). At the nodes of a square grid of spacing \(2m^2+m+1\)
we place squares of radius \(m^2\). Initially the reached cells are
those outside a grid patch containing \(Q_{d/2}\) and contained in
\(Q_{3d/4}\) in the free box \(Q_d\). Whenever an untested edge
separates a reached cell from an unreached one, we first couple its
two endpoint squares, retaining the outcome at any square already
tested. Each new square has clearance at least \(m/4\) from previous
tests, so its conditional failure probability is at most \(\varepsilon\)
by Section~\ref{sec:IV4}.

A mismatch at either endpoint makes the edge fail. If both squares
match, we try straight crossings of the gap in the middle half of the
facing sides, at offsets separated by \(3m\). The order matters. We
proceed from the reached cell towards the unreached one and stop at
the first success, leaving the far side of that crossing unexamined.
The corridors for distinct edges stay separated outside the squares.
By \eqref{eq:IV5} the conditional probability that all \(cm\) trials
fail is at most \(\varepsilon\) for large \(m\). Only on failure of
the edge do we add the other cell to the reached set.

The choice of the next test may depend on both records. At the selected
locations we use a maximal coupling of the two conditional laws, each
conditioned on its own observations. To check the marginals, consider
any bounded test function of one configuration. Its expectation under
that law conditional on its recorded cylinder is a martingale for the
joint exploration, by the one-step marginal of the coupling. Completing
each configuration at the end according to its remaining conditional
law therefore preserves both original marginals.

Suppose the reached set avoids the cells meeting \(Q_{d/4}\) and their
immediate neighbors. Every edge of the interface around this box has
succeeded. Along the outer boundary of the connected unreached component
we join the crossings inside their common matched squares, resolving
any repeated corner there. The resulting circuit separates the box from
every earlier mismatch. Indeed, on each successful edge all failed
trials lie on the reached side of the crossing, and at an unmatched
square every attempted incident edge failed. The two conditional laws
inside the circuit now coincide by DLR, so we fill this part identically.

In the remaining case a simple path of at least \(c_m d\) failed edges
comes from the exterior. On a specified path of length \(l\) there
are at most \(3l\) possible failures, counting a mismatch at an endpoint
square or failure of all crossing trials on an edge as one failure.
At least \(l/4\) must occur, since a square accounts for at most four
edges. For any prescribed subset \(S\) of these tests the probability
that all are performed and fail is at most \(\varepsilon^{|S|}\),
even in the adaptive order. Indeed the product, updated at each
specified test by multiplying by its failure indicator divided by
\(\varepsilon\), is a nonnegative supermartingale.
Counting paths and subsets gives
\(O(d)\sum_{l\ge c_m d}(32\varepsilon^{1/4})^l\). For \(\varepsilon\)
small this is bounded by \(Ce^{-cd}\), proving Proposition~\ref{spatial}.

The same argument allows a fixed number of extra layers around the
target square, since its distance to the starting cells remains linear
in \(d\). Given admissible exterior arrows, either choice of the outer
face sign determines the exterior faces by integration. The interior
faces have the prescribed plaquette law, so projection with a bounded
change of margins gives the estimate for all internal arrows. Letting
\(d\) grow also proves uniqueness when a dual coordinate vanishes, where
only uniqueness among invariant laws was used.

More generally the error on \(Q_{d-b}\), \(1\le b\le d\), is at most
\(C(d+1)e^{-c b}\). Indeed, starting the exploration on a patch whose
sides are within one grid spacing of radius \(d-b/2\) ensures that any
failed path connecting the starting cells to the target square or its
immediate grid neighbors contains at least \(c_m b-O(1)\) edges, with
\(O(d+1)\) possible starting edges. Increasing \(C\) covers bounded \(b\). The same bound
holds for internal arrows, allowing any fixed fraction strictly less
than one in the disordered case.

\subsection{Selection by positive stubs via a moving defect}\label{sec:IV6}

For \(C>A+B+D\) with positive weights, the two phases rule out the
preceding comparison for arbitrary boundaries of the original model.
Positive stubs allow a different use of that comparison. Under the
Hadamard transformation a marked arrow becomes a defect in a disordered
model, and one can compare the costs of moving the defect by coupling
the spins some distance away.

For internal marks \(E\) in \(Q_L\), let \(m_L(E)\) be the expectation
of \(\prod_{e\in E}\epsilon_e\) under the positive-stub law
\(\mu_L^{\omega^0}\). Applying the Hadamard matrix on every incidence
gives strictly positive, strictly disordered dual weights by the
involution and the eight inequalities in Section~\ref{sec:IV1}.
The stubs become unrestricted, with constant factors. On a marked
edge the dual signs are opposite since \(H_2 Z H_2=X\).

\subsubsection*{The port prescription}

It is convenient to record the defects on the incidences, or ports,
of the vertices. There is one spin on each bounded face and one on
each boundary arc between consecutive stubs around the square. The
sign at an incidence is the product of the two neighboring spins times
a prescribed sign \(b_{v,e}\). The four prescribed signs at each vertex
have product +1, and the product across an internal edge is negative
precisely at a mark. A path from a mark to any outside stub gives such
a prescription by changing the two ports of every traversed vertex.
For several marks we multiply the prescriptions.

Removing the prescribed signs leaves exactly two lifts of every compatible
configuration. Indeed the elementary quadrilaterals of the face complex
in the disk surround the vertices, including those at the corners.
Zero curl on them makes propagation from either initial spin consistent.
Thus
\begin{equation}\label{eq:IV6}
 m_L(E)=Z_L(b)/Z_L(1)>0,
\end{equation}
with free face spins and locally permuted dual weights. All prescriptions
with the same marks give the same sum. In a simply connected subrectangle
without marks, deterministic changes of face signs remove the prescription
even if some of its signs cross the boundary. In particular, if the path
to the boundary follows a straight row, advancing its mark by one step
changes the prescription at just one vertex. The ratio of partition
functions is then the expectation of a local multiplier bounded uniformly
above and away from zero.

\subsubsection*{From a pair correlation to the pinned mean}

Fix a horizontal edge \(e_0\) at bounded distance from the center and
write \(e_j\) for its translate by \(j\) along the row. With a left-going
path from \(e_0\) and a right-going path from \(e_j\), the multiplier
that advances the right mark is the same whether or not the left mark
is present. This suggests comparing the two costs through the ratio
\[
 R_L(j)=m_L(\{e_0,e_j\})/m_L(\{e_j\}).
\]
We claim that for \(1\ll j\le L/3\),
\begin{equation}\label{eq:IV7}
 |\log R_L(j+1)-\log R_L(j)|\le C e^{-cj}.
\end{equation}
Indeed the two measures in the ratio have the same specification
throughout the square of radius \(j/3\) about the right mark. Although
we have no mixing estimate at the mark itself, the annulus of radii
\(j/10,j/4\) contains no defects. Every test with its buffer in this
annulus can be gauged to the ordinary disordered specification. The
exploration of Section~\ref{sec:IV5}, begun on a grid patch of outer
radius \(j/5\) and declared unsuccessful if the reached cells touch
radius \(j/8\), therefore gives a matched surrounding circuit except
with probability \(Ce^{-cj}\). Inside the circuit the specifications
coincide, so the two local multipliers can be coupled exactly. Their
uniform lower bound lets us take logarithms of the expectations,
proving \eqref{eq:IV7}.

To sum this estimate we still need the value of the ratio when the
marks are macroscopically separated:
\begin{equation}\label{eq:IV8}
 \log R_L(\lfloor L/3\rfloor)-\log m_L(\{e_0\})=O(e^{-cL}).
\end{equation}
To establish \eqref{eq:IV8}, we move the left mark to the left boundary and remove its
last two prescribed ports, comparing each local ratio with and without
the distant right mark. Between the marks there remains a vertical
slab of width comparable to \(L\), free of changed ports from one free
boundary to the other. As the moving mark approaches the boundary,
there may be no room for a surrounding circuit, but a matched path all
the way from the top to the bottom of the slab serves the same purpose;
it suffices to show that such a path can be coupled except with
probability \(Ce^{-cL}\).

In the middle half of the slab we place the grid of
Section~\ref{sec:IV5} with fixed large \(m\), allowing between \(m\)
and \(2m\) free sites both between successive squares and between the
extreme squares and the free surfaces. This fits every sufficiently
large \(L\). Indeed, with \(k\) rows of squares the available heights
range from \(k(2m^2+1)+(k+1)m\) to \(k(2m^2+1)+2(k+1)m\), and successive
intervals eventually overlap. The surface sites are the boundary-arc
spins, precisely the last row of the face array along a flat side.

The exploration proceeds from the right column of cells towards the
left, including the shortened cells next to the two free surfaces.
There is no exploration from beyond those surfaces. An edge ending
on a free surface needs only one matched square. From the middle half
of its facing side we try parallel runs up to and including the surface,
in order from the reached side and spaced by \(6m\). For \(l\le2m\),
leaving \(\lceil l^{1/3}\rceil\) sites at each end of a run of length
\(l\) gives the middle a free buffer of at least half the end length,
even after earlier trials. Thus the recursion of \eqref{eq:IV5} applies
down to bounded terminal runs, where the surface spins still have
uniform finite energy. With at least \(c m\) trials the conditional
failure probability is again arbitrarily small. The same spacing
works for interior edges with the adjusted gaps.

If the left column is reached, a simple failed path has length at
least \(c_m L\), an event of probability \(O(e^{-cL})\) by the same
count. Otherwise the interface of the unreached component at the left
contains a top-to-bottom chain of successful edges. Joining the
crossings inside matched squares and resolving contacts there gives
the desired path. A failed square blocks all its incident edges, and
the first successful crossing ends the trials on that edge. Hence all
earlier mismatches lie on the reached side. No further matching is
needed beyond the endpoints on the free surfaces. On the unexamined
left part both laws have the same left defect prescription and boundary
data. As in the square exploration, each marginal is completed using
only its own recorded sites, and here the completions can be identical.

The presence of the right mark thus changes each log ratio along the
motion of the left mark by at most \(Ce^{-cL}\). Summing over \(O(L)\)
moves proves \eqref{eq:IV8} with exponential error. More generally, for two
horizontal marks on the central row in \(Q_{L/2}\) separated by at least
\(\rho L\), the same proof using the slab between them gives
\[
 m_L(\{e,f\})=m_L(\{e\})m_L(\{f\})
                   \exp\bigl(O_\rho(e^{-c_\rho L})\bigr)
\]
for each fixed \(\rho>0\).

We can now let the box grow while keeping the marks fixed. By
Section~\ref{sec:III} any subsequential pinned limit is a mixture of
the positive- and negative-mean states. Its horizontal mean is the same
\(m\ge0\) at every site by translation invariance and \eqref{eq:IV6}.
For fixed large \(K\), summing \eqref{eq:IV7} and using \eqref{eq:IV8} gives
\[
 e^{-Ce^{-cK}-o(1)}m_L(\{e_0\})m_L(\{e_K\})
 \le m_L(\{e_0,e_K\})
 \le e^{Ce^{-cK}+o(1)}m_L(\{e_0\})m_L(\{e_K\}).
\]
Along the subsequence the two single-edge means tend to \(m\). Only
now do we let \(K\to\infty\). Each extreme state is tail trivial and
invariant in staggered variables, so its two-sign correlation tends
to \(\mathcal P^2\) by reverse martingale convergence. The mixture
therefore gives \(m^2=\mathcal P^2\), forcing \(m=\mathcal P\).
This identifies the positive phase and proves convergence of the entire
pinned sequence, jointly on all fixed edges. No lower bound on a single finite dislocation
ratio was used.

\paragraph{Exponential accuracy on a growing square.}
For a rate of convergence we compare the dual laws in \(Q_L\) and
\(Q_{L'}\), \(L'\ge L\), first with no marks and then with the same
single mark \(e_0\) and the same left ray in their common part. In
either case their variation distance on the faces over
\(Q_{\lfloor L/5\rfloor}\) is at most \(Ce^{-bL}\). Indeed a separating
circuit in the annulus of radii \(L/4,L/2\) can be explored as in
\eqref{eq:IV7}. The same change of signs gauges each test rectangle in
both laws, and the interior specifications coincide even with the mark.

The slab estimate controls products of two single-edge means. Three
edges suffice to recover each mean separately, since all three means
are positive. We take horizontal edges at positions
\(0,\pm\lfloor\rho L\rfloor\) on the central row, with \(\rho>0\)
small. For each pair the intervening segment joins the two marks.
By \eqref{eq:IV6} its pair mean is the expectation in the unmarked
dual law of a product of local weight ratios bounded by \(e^{C\rho L}\).
The change from \(L\) to \(L'\) is therefore \(O(e^{-bL+C\rho L})\).
We take \(C\rho<b/2\), keeping the segment inside the comparison square.

With \(L\) fixed, we first let \(L'\to\infty\). The limiting pair
mean differs from \(\mathcal P^2\) by \(O(e^{-c\rho L})\). Indeed,
translation invariance of the limit allows us to start at the origin
and sum \eqref{eq:IV7} up to \(\lfloor L'/3\rfloor\), using
\eqref{eq:IV8} and the pinned limit. The slab estimate with separation
at least \(\rho L/2\) now gives exponential accuracy for all three
products of single means. Multiplying the two products involving the
central edge and dividing by the third gives its squared mean. Taking
the positive square root yields
\[
 m_L(\{e_0\})=\mathcal P+O(e^{-c' L}).
\]

To compare the joint laws in \(Q_r\) we need only the Fourier
coefficients of the stub word. Their number grows exponentially
in the perimeter. Let \(F\) be
any subset of the \(8r+4\) stubs. For even \(|F|\) we pair consecutive
marks in cyclic order and join each pair along the perimeter. For odd
\(|F|\) we do this for all but one mark and join the remaining mark
to \(e_0\) at the origin. The total length in either case is \(O(r+1)\).
In the odd case the extra path cancels the mark at \(e_0\) in the
one-mark prescription. Thus \(m_L(F)\) is an expectation in the
unmarked or one-mark dual law, multiplied by \(1\) or \(m_L(\{e_0\})\),
respectively. The integrand is the same local weight ratio in both
boxes and is bounded by \(e^{C(r+1)}\). The preceding comparisons yield
\[
 |m_L(F)-m_{L'}(F)|\le C e^{Cr-b' L}
 \qquad(1\le r\le L/6)
\]
with \(b'>0\) independent of \(F\). Fourier inversion on the stub
signs costs at most \(2^{8r+4}\) in total variation. For
\(r=\lfloor\delta L\rfloor\) with fixed \(\delta>0\) sufficiently
small, the exponential decay absorbs this cost as well as the growth
of the multiplier. Letting \(L'\to\infty\) gives the exponential
bound on the stub law and hence, by the common conditional kernel
inside the stubs, on the whole inner square.

\section{Critical uniqueness}\label{sec:V}

In view of Sections~\ref{sec:III1}--\ref{sec:III3}, it suffices to prove uniqueness of the
\emph{face} law at the symmetric point on the critical surface. In the normalization there the
diagonal agreement weights are
\[
 (1,A,A,D),\qquad 2A+D=1,\qquad 0<D<1.
\]
We call the two diagonal sublattices black and white. The sign of
the four-spin coupling changes at \(D=A^2\). For nonnegative coupling,
comparison of spin products lets us approach the critical surface
from the ordered side, and a pressure derivative identifies the local
expectations needed for uniqueness. For negative coupling that comparison
fails. We shall instead order the two colors of bonds in opposite
directions and reduce the problem to a height comparison. Neither
argument assumes uniform critical separation of eigenvalues.

\subsection{The normal derivative of pressure}\label{sec:V1}

\begin{proposition}[Differentiability on the critical plane]\label{normal}
At a strictly positive point of the plane \(C=A+B+D\) the pressure is differentiable in the
four log weights. In particular every Gibbs law has the same period-averaged probabilities of
the four diagonal agreement patterns.
\end{proposition}

Write \(p(w)\) for the pressure in unnormalized weights. The orthogonal
involution of Section~\ref{sec:IV1} reflects these weights across the
critical plane. Near the point in question all transformed weights
are positive, and the two contractions on periodic arrow tori coincide,
so the reflection preserves pressure. It will therefore suffice in
the normal direction to show that the derivative from the ordered side
vanishes. To approach the plane in just this direction we parametrize
\(E\) in a local coordinate independent of the changing period,
\[
 e'(v)^2=1+T e(v)^2+e(v)^4,\quad e(0)=0,\quad e'(0)=1,
 \qquad T=k+k^{-1}=2+\delta .
\]
Thus \(e(v)=\sqrt k\,s(v/\sqrt k)\). Fix \(0<u<l<\pi/2\). With
\(r=1-\delta/16\) the principal tuple is
\[
 w_\delta(u)=(1,e(r(l-u))/e(rl),e(ru)/e(rl),e(ru)e(r(l-u))).
\]
At zero \(e(v)=\tan v\). Differentiating its inverse integral gives
\[
 \partial_\delta e(rv)|_0=-\tan v\cos(2v)/16 .
\]
With \(b(u)=\sin u\sin(l-u)\cos l/8\), it follows that
\begin{equation}\label{eq:V1}
 \partial_\delta[(1+\delta b)w_\delta]|_0=(b,-b,-b,-b).
\end{equation}
For instance, at zero \(A/(1+A)=\sin(l-u)\cos l/\sin(2l-u)\) and
\(D/(1+D)=\sin u\sin(l-u)/\cos(l-2u)\). The change of scale in
\eqref{eq:V1} has removed the tangential part of the derivative,
leaving the normal \((1,-1,-1,-1)\) to \(C=A+B+D\) up to a factor.
The common scale and \(l,u\) give a smooth chart on the critical plane
by the inverse in Section~\ref{sec:III}. It remains to check vanishing
of the pressure derivative along \eqref{eq:V1}.

For \(\delta\ge0\) sufficiently small the real part of the normalized log scale \(f\) of
Section~\ref{sec:I}, in these coordinates, is the bounded harmonic extension in \(0<\Re u<l\)
of the common edge data
\[
 b_\delta(v)=\tfrac12\log(1+|e(irv)/e(rl)|^2).
\]
This follows from boundary unitarity and symmetry, and at zero by convergence of bounded
harmonic extensions. The boundary data are uniformly bounded since \(-i e(it)\) has absolute
value at most one for \(T\ge2\), by the real differential equation and its first turning point.

At each fixed interior point the strip Poisson kernel is bounded by
\(C e^{-\pi|v|/l}\). To differentiate under the integral from the right,
it suffices to control the growth of the boundary derivative. The function
\(Y(v)=-i e(irv)\) solves \(Y''=r^2(-TY+2Y^3)\). Its derivative in
\(\delta\) satisfies a linear equation with uniformly bounded
inhomogeneous term and coefficient of absolute value at most \(4+o(1)\)
for all real \(v\). Iterating the twice integrated equation gives
the bound \(C_\eta e^{(2+\eta)|v|}\). Since \(l<\pi/2\), we may take
\(2+\eta<\pi/l\) locally uniformly in \(l\), giving the required
integrable majorant.

For a gate \(G\) with unnormalized weights \(w\), the scale is
\(\|G\|_{\mathrm{HS}}/2=(\tfrac12\sum_{j=1}^4|w_j|^2)^{1/2}\).
By boundary unitarity it equals the operator norm of \(G\) on \(\Re u=0\) and of its
carrier partial transpose on \(\Re u=l\). Partial transpose preserves the Hilbert--Schmidt
norm. On both edges the logarithmic derivative of this scale for the rescaled gate vanishes
by \eqref{eq:V1}. Indeed \(1-A-B-D=0\) continues to both edges, so the real normal is
orthogonal to \(w_0(u)\) in the Hermitian inner product. Thus
\(\partial_\delta b_\delta(v)|_0=-\Re b(iv)\), and similarly on the
other side. The harmonic extension of the differentiated data is
\(-\Re
b(u)\) by uniqueness for growth below \(\pi/l\), using a
positive harmonic barrier of slightly larger exponential order on
truncated strips. At a real point the derivative \(b(u)\) of the added
log scale cancels this contribution.

Tangential differentiability follows directly by the same integral at zero, where the argument
is \(\tan\), with smooth dependence on the interior point and width. Reflection gives the same
derivatives from the disordered side.

More explicitly, the derivatives along the critical plane determine every supporting functional
there on the three tangent directions. The curve in \eqref{eq:V1} and its reflection have
opposite transverse derivatives and zero pressure derivative, forcing the fourth component by
the two supporting inequalities. The log-coordinate map is nonsingular at positive weights. In
particular every Gibbs law has the same cell-averaged expectations of the two diagonal products
and their product. Indeed by \eqref{eq:III2} of Section~\ref{sec:III}, in log weights
\(\theta\), the vector \(\pi\) of the four period-averaged probabilities satisfies
\(p(e^{\theta+v})\ge p(e^\theta)+\pi\cdot v\) for every real \(v\), and the four log weights
span these local tests. Since this pressure is finite and convex, uniqueness of its supporting
functional gives differentiability. This proves Proposition~\ref{normal}.

\subsection{Cooperative couplings}\label{sec:V2}

The plaquette interaction in spin coordinates is a constant plus
\[
 J(\sigma_1\sigma_3+\sigma_2\sigma_4)+K\sigma_1\sigma_2\sigma_3\sigma_4,
 \qquad J=-\tfrac14\log D,\quad K=\tfrac14\log(D/A^2).
\]
Suppose \(K\ge0\). We shall compare the critical plus state with the
plus state obtained by strengthening both diagonal interactions.
The comparison needed here holds for products even in the presence
of nonnegative multispin interactions.

First, the plus exterior dominates the absolute value of the expectation
of each spin monomial under any exterior. Indeed, for two replicas
\(s,t\), the first with plus exterior, we condition on their relative
signs \(z_i=s_i t_i\). Writing \(s_U=\prod_{i\in U}s_i\), the first
configuration now has effective couplings \(K_U=J_U(1+z_U)\ge0\).
Expanding the conditional weight in factors \(1+s_U\tanh K_U\) gives
nonnegative conditional monomial means. Applying this observation to
\(s_U\pm t_U\) proves the comparison.

For two identical plus exteriors the covariance of two monomials is half the mean product of
their replica differences, again nonnegative by conditioning on \(z\). Hence plus-boundary
expectations are monotone under increasing nonnegative couplings and decrease under enlarging
the volume. They define a translation-invariant plus limit.

Increasing both diagonal pair couplings \(J\) while keeping \(K\)
fixed decreases the middle weights relative to the first by
\(e^{-2\epsilon}\) and the last by \(e^{-4\epsilon}\). Their sum,
initially one, is now strictly less than one. The perturbed point is
therefore ordered, and every adjacent face-spin product in its plus
limit has expectation at most \(\mathcal P\) by the ordered
classification and Section~\ref{sec:II}.

As we return to criticality, \(k\to1\) and \(\lambda\to l<I'\) in
unscaled elliptic coordinates. Each fixed factor of the product tends
to \((l/(\pi/2))^2<1\), and every remaining factor is at most one.
Bounding by successively longer finite products shows that the upper
bound tends to zero. Thus the critical plus nearest-neighbor expectation
vanishes. By positive covariance and translation invariance it bounds
the square of the plus single-spin mean from above. The latter mean
therefore vanishes, and the absolute comparison gives the same conclusion
for every Gibbs law.

To extend the conclusion to all correlations we can dispense with a
spin FKG assertion. Since the laws have a common finite period, the
averaged equalities of Section~\ref{sec:V1} and pointwise domination
force each diagonal-pair expectation to equal its plus value at every site.

Indeed, for any Gibbs law and the plus limit consider the reweighting
of both by \(\exp(t s_B)\) at one diagonal pair \(B\). Both signs of
sufficiently small \(t\) are allowed since \(J>0\), and the comparison
persists by passage from finite volumes. If the laws agreed on a
monomial \(s_F\) before reweighting, the difference afterwards is
nonnegative with a minimum at zero. Its derivative vanishes there.
Since the expectations of \(s_B\) agree, this gives equality at
\(s_F s_B\). For the adjacent black-white pair, equality follows from
absolute domination and the vanishing just proved. Starting with the
constant, the singletons and one adjacent black-white pair, we obtain
every finite monomial by following paths on the two connected diagonal
sublattices. This proves uniqueness, including \(K=0\).

\subsection{Competitive couplings and the two-color bond law}\label{sec:V3}

When \(0<D<A^2\), the negative four-spin coefficient prevents the
nonnegative product expansion used above. We can recover a comparison
by expanding instead in indicators of equality on the black and white
diagonals at a crossing. The coefficients for opening neither, just
black, just white, or both are
\begin{equation}\label{eq:V2}
 D,\quad a=A-D,\quad a,\quad 2D.
\end{equation}
All four are positive and \(2D^2<a^2\). Given the face spins the
allowed terms are sampled independently in proportion to their
coefficients. Flipping a finite cluster of either color shows that
its sign is fair and independent given the bonds and the other signs.

Summing over spin colors gives the finite bond law with weights
\eqref{eq:V2} and a factor 2 per free cluster. The one-edge opening
odds are the coefficient ratio times 1 if the ends are already joined
and \(1/2\) otherwise. Since the crossing ratio decreases in the other
color, these odds give attraction in the order black increasing, white
decreasing, and monotone boundary comparison by coupled single-edge
resampling.

For a periodic spin Gibbs law the induced bonds are sandwiched by the black-wired white-free
and black-free white-wired limits. We give details to avoid treating mixed fixed spin data as a
monotone boundary condition. By compact convexity it suffices to take an extreme face law,
which is mixing along even translations by Section~\ref{sec:III2} and tail triviality. The
augmented law is ergodic there, being a factor with independent marks. To deal with possible
incompatible spin colors at infinity we first establish finite energy on the marginal bond
space.

\paragraph{Finite energy of the bond marginal.}
We work with the marginal on bonds so that the argument permits different spin signs on
unbounded components. In a large box its relative entropy from the free two-color bond law is
at most a perimeter constant. Indeed the original spin marginal differs from the free spin law
in likelihood by at most an exponential in the perimeter, and the conditional sampling of
internal bonds is identical.

The perimeter cost rules out even a local violation of the finite
energy bounds. Indeed the one-edge odds of the reference law keep
the opening probability in \([p,1-p]\) for some fixed \(p>0\), also
after partial conditioning. Suppose an observed pattern on a finite
set of other edges gave a probability outside this interval in the
bond marginal. We could place a positive density of separated translates
of this test with every conditioning pattern in the complement of
the translated test edges.

In the entropy chain rule we first expose this complement and then
one test edge at a time. By convexity, averaging back to the prescribed
local pattern still gives a strictly positive cost per test, the same
at every translate by periodicity. The resulting volume cost contradicts
the perimeter bound. Increasing the finite conditioning sets gives
the same bounds conditional on all other bonds. Thus insertion and
deletion are possible even when unbounded clusters carry opposite signs.

\subsubsection*{Uniqueness of unbounded components}

We record the planar counting argument also used below. In an ergodic translation-periodic law
the number of infinite components of a specified open graph is constant. A finite number
greater than one is impossible if a local modification can join all components meeting a large
box without creating new infinite components.

If there were infinitely many, a fixed box would meet three distinct
infinite components with positive probability. Joining the occupied
part inside it makes the box an encounter box, whose deletion from
its component leaves at least three infinite arms. Such boxes have
positive density on a spaced grid, whereas in a larger square their
number is at most the number of boundary exits.

Indeed, after contracting each internally connected encounter box to
a vertex, we take a spanning tree of each component inside the larger
square and prune leaves away from the boundary. Each contracted vertex
still has degree at least three because its three arms cannot be joined
without that vertex even in the full graph. A tree has fewer branching
vertices than leaves.
This proves the bound, with a bounded thickening for finite-range edges. When deletion of the
contents of any fixed box is possible, uniqueness implies at most one infinite component also
after the box is removed. For bonds, all these modifications are allowed by the entropy
argument.

Consequently for either layer the exterior of a fixed finite bond set has at most one infinite
component almost surely. Conditional on the exterior bonds, we may
therefore include all finite touching components in the spin resampling
and freeze the sign of the infinite one, if present. Each remaining
finite component after installation of the local edges gives a factor
two, and the infinite component needs no such factor. This ordinary
cluster-count rule follows for each finite choice of the touching
components by the joint specification and exhaustion. Since the answer
is independent of the frozen sign, the monotone boundary sandwich is valid.

\subsubsection*{Duality of one bond layer}

The relation to the Ashkin--Teller model goes back to Wegner~\cite{Weg}.
To track the boundary conditions along with the weights we dualize
the white bonds directly by complementation onto the black lattice.
The two colors are now in the same order. On a sphere graph with
primal edge subset \(H\), the component count of the complementary dual is
\(|H|-|V|+k(H)+1\) by Euler. The factor \(2^{|H|}\) in the weight therefore gives two
superimposed bond layers of cluster weight 2, with local coefficients
\begin{equation}\label{eq:V3}
 a,\quad 2D,\quad 2D,\quad 2a .
\end{equation}
Wiring one layer and freeing its dual corresponds to the simultaneous wired condition here, and
the opposite choice to simultaneous free. This can be implemented on a square disk with primal
boundary identified to a point and boundary edges deleted. Its planar dual has free vertices on
the other side, and the opposite convention uses the dual disk. Changing to these cofinal boxes
does not affect the extremal limits by the one-edge order comparison.

In particular a finite open edge set bounded by a primal circuit has a paired free dual edge
set, including dual vertices next to that circuit. For simultaneous duality write \(w_{ij}\)
for \eqref{eq:V3}, with \(i,j\in\{0,1\}\) the two occupation indicators. By Euler the
transformed coefficients are \(2^{i+j}w_{1-i,1-j}=2w_{ij}\). The upper and lower limits are
interchanged by this duality.

Summing the bonds in \eqref{eq:V3} gives two spin layers \(s,t\) with edge weight proportional
to \(\exp[J(ss'+tt')+U ss'tt']\), where
\[
 e^{4J}=(3a+4D)/a,\qquad e^{4U}=a(3a+4D)/(a+2D)^2,
 \quad \sinh(2J)=e^{-2U}.
\]
In this two-layer model \(J\) denotes the new pair coupling. Since \(2D^2<a^2\), we have
\(a(3a+4D)>(a+2D)^2\) and thus \(J>U>0\). Also
\[
 c_6=\frac{1}{\tanh(2J)}=\frac{2(a+D)}{a+2D}\in(\sqrt2,2).
\]
Wired means plus for both spins. Write \(\eta=st\). Suppose for the
moment that its wired mean tends to zero. The two individual spin
means are equal, and the duplicate comparison in Section~\ref{sec:V2}
bounds their product by the product-spin mean. Hence each tends to
zero. An individual mean is exactly the probability of connection
to the wired boundary in its bond layer. Since finite wired measures
dominate the limit, this also bounds the limiting probability of
connection to the exterior of the box. Neither layer percolates.

\subsubsection*{Reduction to the wired product mean}

Nonpercolation in each layer says little about their union. To deduce
equality of the joint wired and free bond laws we shall first identify
the law of \(\eta\), then the conditional law of one spin given that
product. Conditional on \(\eta\), the spin \(s\) is an Ising model
with coupling \(2J\) on the equal-\(\eta\) edges and zero elsewhere.
The finite marginal of \(\eta\) is proportional to
\[
 \prod_e e^{U\eta_i\eta_j}\ Z_{\mathrm{Ising}}(2J\text{ on equal edges}).
\]
The Ising factor splits over the plus and minus induced graphs, with
normalized spin sums at isolated unused vertices. This gives the FKG
lattice condition for the \(\eta\)-marginal. Indeed the normalized
zero-field Ising partition function is increasing and log-supermodular
in the nonnegative couplings by the two product inequalities of
Section~\ref{sec:V2} applied to its first and mixed log derivatives.
Intersections of vertex sets give intersections of induced edges, and
unions may only add edges. The lattice condition persists with the
plus boundary fixed. Positive association follows by induction on the
number of spins, conditioning on the last one. Its two conditional
laws are ordered by their increasing likelihood ratio and association
in one less variable.

In particular the free product marginal is stochastically dominated by
the wired plus product marginal. Conditioning the boundary products to
be plus increases the law by association. Requiring the boundary \(s\)
spins also to agree multiplies the likelihood by the Ising probability
of this agreement. This probability increases as the plus induced graph
grows, by the nonnegative product expansion of the equality event and
the product inequalities. Fixing the shared sign makes no further change.

The same comparisons show that product marginals decrease under increasing wired domains. One
can first condition the new exterior products to be plus, then wire all exterior \(s\) spins,
removing the region outside the retained boundary. In particular each finite wired product law
dominates the restriction of the limiting wired product law.

If the wired product mean vanishes, the two limiting product laws agree by stochastic order and
equality of every single-site mean. Their common law is sign symmetric.

For a given infinite product configuration the plus Ising magnetization on its plus induced
graph is the decreasing limit with wired plus boundary. Its expectation
at a specified vertex, set to zero off the graph, is at most the finite
wired two-layer spin mean. Indeed we may couple the infinite product
configuration below the finite wired one and enlarge its plus graph
by ferromagnetic Ising comparison. The minus graph has zero conditional
mean in the finite model. The upper bound tends to zero.

By symmetry the same holds on the infinite minus graph. The conditional Ising model thus has
unique law almost surely, by the ordered plus and minus limits and equality of one-site means.

Both two-layer spin limits have these conditional specifications by finite disintegration. They
agree, and sampling the equality terms given the spins identifies the bond limits as well. The
conditional Ising comparisons used here follow from the increasing one-site heat-bath
probabilities for ordinary ferromagnetic pair couplings, and monotonicity under adding edges in
plus fields follows from the duplicate inequality.

Consequently the original crossed bonds are unique, with neither layer percolating, since the
second layer is the planar dual of the second layer of \eqref{eq:V3}, and simultaneous duality
leaves its common limit unchanged. Coloring finite clusters now determines the original face
law uniquely. We finish the proof of the required zero product mean below.

\subsection{A spin and height comparison}\label{sec:V4}

In the self-dual Ashkin--Teller model, Aoun, Dober and Glazman \cite[Theorem~3]{ADG} identify
the transition points for the spin and product fields for \(J\ge U>0\). Here we need the value
of a wired mean at the transition. Pei~\cite[Theorem~1]{Pei} derives a power law for this mean using
a six-vertex scaling limit. We prove the vanishing needed here directly. We give the product-spin
expansion used in \cite[Appendix~A]{CK}. We use the black-bond marginal
of the coupling of Lis~\cite{Lis}, in the form of Glazman and Lammers
\cite[Section~4.3]{GL}. We adapt their triangular-circuit argument
\cite[Section~4.6]{GL}, following the square-ice comparison of Glazman
and Peled \cite[Section~9]{GP}. The limiting conditional laws will be
important because only one spin color is wired.

Consider a square primal disk with its boundary identified, so the dual
vertices are the interior plaquettes. For fixed \(\eta\) equal to \(+1\)
on the identified boundary we expand the Ising spins on the agreeing
edges. Since the boundary spin is fixed, the expansion forces even
degree at every other vertex, and hence also at the boundary vertex by
parity of the degree sum. The even subgraphs have weight
\(\tanh(2J)^{|F|}\). They are exactly
the disagreements of a dual spin \(\eta^*\), counted twice, because the even constraint gives
path independence on the sphere. Since \(e^{-2U}/\cosh(2J)=1/c_6\), the joint weights at a
crossing (both agree, one disagrees, both disagree) are \((c_6,1,0)\) up to scale. On the
incidence lattice the two spins determine an integer height \(h\) by
\[
 h(w)-h(b)=\eta(b)\eta^*(w)
\]
for black primal and white dual neighbors, fixing boundary height zero on primal sites. Indeed
the curl is a product of the two spin differences and vanishes. Black heights are even, white
odd, and equal spins on a diagonal are exactly equal heights there. Conversely the height with
unit increments determines the spins with the fixed boundary sign. Indeed the four successive
increments around a square consist of two \(+1\)'s and two \(-1\)'s, so the four black-to-white
differences have product \(+1\). Integration gives the two spin fields, and a fixed black
boundary spin chooses the common sign.

The finite height laws are symmetric under negation and have the FKG lattice condition. For two
height functions, neighboring vertices cannot have strictly opposite orders since differences
are even and change by at most two. Whenever the order crosses within a plaquette the crossed
sites are opposite corners and the other two heights are common. Those common values must
coincide, and the two crossed values lie one above and one below them. Minimum and maximum then
have equal heights on both diagonals and so gain weight since \(c_6\ge1\).

This lattice inequality gives stochastic boundary comparison, also
seen by monotone heat-bath updates. The allowed heights for fixed data
form a finite lattice connected by local extrema flips. Indeed, given
a smaller height function, a highest site among the positive discrepancies
can be lowered. Any higher neighbor would also have a discrepancy.

\paragraph{Conditional bonds, association and mixing.}
Only the black spins are wired, so we need to know how much freedom
the white spins retain conditional on the black ones. At each crossing
we introduce a black bond \(\xi\). It is absent on a black disagreement,
present on a white disagreement and otherwise present with probability
\(1/c_6\), independently given the spins. Write \(\xi^*\) for the dual
graph of closed \(\xi\)-edges. A closed edge forces the two white
spins to agree.

Conditional on black spins and \(\xi\), white spins are fair independent signs on dual
closed-edge components. To see this, the three allowed black edge weights after marking \(\xi\)
are 1 for open with black equality, \(c_6-1\) for closed with black equality, and 1 for closed
with black disagreement, with only the indicated white constraints.

After summing whites, Euler shows that given black spins the open bonds on each equal-sign
induced subgraph have cluster weight two and edge odds \(2/(c_6-1)\), wired at the positive
boundary. Call their restrictions \(\xi^+,\xi^-\). By the monotone one-edge odds, conditional
on black spins these two graphs are independent and each is increasing in its allowed vertex
set.

Thus \((\eta,\xi^+,-\xi^-)\) is associated. Here the lattice condition
used in conditioning on the spins is the one for the \(\eta\)-marginal
in Section~\ref{sec:V3}. For the conditional random-cluster laws,
monotone heat-bath resampling from a deterministic state with independent
uniforms preserves association and converges in finite volume.

We next check mixing under lattice translations, first for the limiting
black spins and then jointly with the two bond configurations. The wired
two-layer bonds of \eqref{eq:V3} decrease to a translation-invariant
limit. For an increasing local event \(A\) and any event \(B\) outside
an intermediate box \(\Lambda\), the finite one-edge comparison gives
\[
 \Pr(A\cap B)\le \Pr_\Lambda^{\mathrm{wired}}(A)\Pr(B).
\]
The same bound applied to \(B^c\) gives the matching lower bound up to
\(\Pr_\Lambda^{\mathrm{wired}}(A)-\Pr(A)\). This difference tends to zero, giving decorrelation
first for increasing events, then all local functions by linearity.

The limiting bonds have uniform insertion and deletion probabilities by the finite one-edge
bounds. For each layer the unique infinite cluster, if any, is assigned plus in the limit of
the wired spin law. In fact the limiting wired connection probability is at least the infinite
connection probability by domination, and at most that probability by first requiring
connection to a fixed distance and then increasing the distance.

Finite clusters have independent fair signs. This construction is a measurable
translation-covariant function of the mixing bond law and independent random marks (use the
sign at the vertex with least uniform mark on each finite cluster). It is mixing, since bounded
functions are approximable in mean by local functions. In particular its product \(\eta\) is
mixing.

The two induced graphs approach their limits from opposite directions.
Under a decreasing coupling of the finite wired product configurations,
the spins converge pointwise. Given them, the positive bond laws decrease
to the maximal wired cluster law on the limiting positive graph. Indeed
domain and graph comparison bound them below by that law. On each fixed
subbox, once its vertices have stabilized, the wired law in the subbox
bounds them above. On the growing negative graph the negative bond laws
instead increase to the minimal free law. The two limiting conditional
laws are independent.

To see that the joint limit with \(\xi^+,\xi^-\) is mixing, we
approximate a conditional local probability by its wired or free value
in a fixed surrounding box. The mean error tends to zero by bounded
convergence. For two widely separated boxes, the conditional joint
probability of increasing positive-bond events is at most the product
of the two wired probabilities and at least the product of the infinite
conditional probabilities by association. For the free negative bonds
the corresponding comparison uses decreasing events. The fixed-box
approximations and mixing of the spin marginal therefore give mixing
on products, which span all local tests.

\paragraph{From the wired product mean to percolation.}
Suppose the limiting wired product mean were positive. Then \(\xi^+\) percolates. Indeed given
white spins the black conditional law has forced agreements at white disagreements and ordinary
Ising edge equal/different weight ratio \(c_6\) elsewhere. Its usual equality expansion
connects agreeing spins with probability \(1-1/c_6\) on ordinary edges. Its boundary connection
probability is the black mean. This graph is contained in \(\xi\) in a common-uniform coupling
since \(c_6\le2\). Every boundary connection is positive, so taking first a fixed distance and
then the limit proves the claim.

\subsubsection*{Excluding a complementary infinite cluster}

The positive bond process is symmetric under square reflections and quarter turns and is
associated. It cannot percolate together with its complementary dual. We give the required
geometric facts also for later use. In the joint black and bond marginal every finite
compatible edit has positive probability conditional on the outside whenever incident
conflicting bonds are closed. This follows from the three strictly positive local weights above
and the cluster count factor, which changes by at most a factor two per changed edge.

For \(\xi^+\) one may join by setting all spins in a box positive and opening internal edges,
preserving incident positive entrances and closing conflicting negative ones. One may also
erase positive bonds. The complementary dual can be joined by erasure. The encounter-box
argument of Section~\ref{sec:V3} therefore gives uniqueness of the infinite cluster for both
graphs.

Deletion of the central box of positive bonds shows the positive infinite cluster has only one
infinite end, i.e. the exterior has at most one infinite component. More formally if two
infinite components survived outside a box, closing all incident edges would leave them
disjoint with positive probability, contradicting uniqueness.

If both graphs percolate, a large square is very likely to have an
exterior path to infinity from each prescribed side in either graph.
Indeed, an infinite simple path meeting a smaller square has a last
exit from the larger one. Thus the probability of no exit tends to
zero. For either graph the four side failures are positively associated
and have equal probabilities by square symmetry, so each of these
probabilities tends to zero.

For this argument we may take a continuous square centered at a common
rotation center for the individual lattice, or the diamond
\(|x|+|y|\le n+1/4\) centered at a primal vertex. The sides of the
diamond avoid all primal and dual vertices. We count crossings at the
intersection of the embedded bond with the boundary. Corner hits can
be assigned to adjacent sides by a symmetric convention. Alternatively,
omitting the bounded number of corner-crossing edges increases the
failure probabilities by at most a bounded factor, by association and
the positive chance that these edges are absent.

We would then have alternating disjoint rays of the two types with
positive probability. By one-endedness the two positive rays must
join outside the square. Indeed their tails beyond a still larger disk
belong to a single infinite component after deletion of that disk.
Joining the tails there and erasing loops gives an arc exterior to the
original square. Together with one of the boundary arcs it encloses
the start of a complementary ray on its interior side, cutting that
ray off from infinity. This contradicts planarity.

Thus there is no infinite complementary dual, and in particular every component of \(\xi^*\) is
finite. The conditional fair coloring of these components passes to the limit by looking for
finite enclosing neighborhoods. It makes the entire spin law mixing and invariant under the
white sign flip.

\subsection{The pinned height and the unit boundary shift}\label{sec:V5}

Suppose still that the wired product mean is \(m>0\). The infinite
positive cluster will then fix the additive constant of the height.
We shall compare this pinned field with a translate raised by one.
Two applications of the comparison would force an integer-valued
random variable to dominate its own translate by two.

The positive \emph{site} cluster on the black lattice is infinite by
the preceding percolation claim and unique by the encounter-box proof,
since the black marginal is a product of two finite-energy spins.
We first show that the finite heights converge to the height \(H\)
anchored at zero on this cluster. It suffices to find a zero-height
path from a large fixed box to the boundary with high probability.
This can be done without a uniform annular crossing estimate.

Let \(Y\) be the empirical black spin average in that box, and \(E\)
the event that the ordinary conditional Ising expansion given the
white spins has no connection from the box to the wired boundary.
On this event every cluster meeting the box has a fair sign. Thus
\[
 \mathbb E[Y 1_E]=0,\qquad m\Pr(E)\le\mathbb E|Y-m|.
\]
By mixing the right hand side becomes arbitrarily small when we take
first the domain limit and then the box limit. Off \(E\) a positive
site path at height zero joins the box to the boundary. Bounded
increments now give tightness of the heights on every fixed finite
set. In each joint limit, with probability tending to one as the box
grows, the box meets a zero-height positive path to every finite
distance and hence to infinity. Uniqueness of the infinite cluster
fixes the additive constant and gives the claimed unique limiting law.

Thus \(H\) is a measurable function of the limiting spins, mixing for even translations,
invariant under axis reflections through a site and symmetric under negation. It is associated
by the finite height argument, and has the finite height conditional laws by locality (the
increments and integer boundary data determine a finite set of fillings).
We use coordinates in which black sites have even coordinate sum and
white sites odd sum. The white triangulation has steps
\((\pm1,\pm1),(\pm2,0)\).

\paragraph{White heights on the triangulation.}
Neither sign of the white heights percolates on this triangulation.
First, any finite prescription of white signs can be realized by a
positive-probability modification leaving the other white signs unchanged.
For a requested positive white vertex \(w\) we take the maximum with
the hill \(1-\|v-w\|_1\), and for a negative one the minimum with its
negative. These operations preserve parity and unit increments. Among
white sites the hill is positive only at its center, and the valley
negative only at its center.

These changes have finite support almost surely. On a sequence of growing square contours we
have \(\sup|H|<n/2\) at radius \(n\), since this holds in probability by a fixed coarse mesh,
tightness at the two parities and the Lipschitz bound, and we can extract a summable
subsequence. Beyond one such contour the hills and valleys make no changes by that same bound.

The finite conditional law gives positive weight to each modified filling, using a countable
union over possible supports. Thus the encounter-box argument gives uniqueness and
one-endedness for either sign if present.

If either sign percolated, both would by symmetry and ergodicity.
The triangulation lacks quarter-turn symmetry, so exits through
horizontal and vertical arcs need not be equally likely. We shall
choose the arcs according to their exit probabilities.

Consider a large circle centered at a white vertex, avoiding vertices
and tangencies. A ray exits an arc if its last outward edge crosses
the arc and its continuation stays outside, with one sign throughout.
The probability of no positive exit tends to zero with the radius,
by considering infinite simple paths from inside. We divide the circle
into four arcs centered on the four axis directions, so that the
partition is invariant under both coordinate reflections. For either sign let \(p,q\) denote the
failure probabilities on horizontal and vertical arcs, respectively.
By association \(p^2q^2\) is at most the probability of no exit for
every split, and the probabilities agree for the two signs.

When the horizontal arcs are narrow enough to contain only axis hits,
\(p\) is bounded below by a fixed positive constant. Indeed the outside
endpoints of that bounded number of crossings are all negative with
probability at least \(2^{-C}\) by association. At the opposite extreme
the same holds for \(q\). As the dividing points pass successive
intersections in one quadrant and their reflections, adding one
crossing changes a failure probability by at most a factor two by
the same association argument.

At the first split where \(p\) falls below \(q\), the two probabilities
are therefore comparable and both tend to zero. The dividing points
can be taken off the crossings. With positive probability there are
then alternating positive and negative exterior rays. As in
Section~\ref{sec:V4}, one-endedness joins the two positive tails
outside a still larger disk. A simple connecting arc with its original
endpoints on the first circle cuts off one of the two negative exits
from infinity, a contradiction.

\paragraph{The outermost positive circuit.}
Almost surely there are therefore positive white circuits enclosing
any prescribed finite disk. Indeed, adjoining the vertices of a larger
disk to the negative set and filling the negative components touching
it adds only finite components. The exterior neighbor boundary consists
of positives. Tracing it through the triangles gives an enclosing
circuit, since successive exterior neighbors agree or are adjacent
and loops may be erased.

Fix a disk and consider only circuits enclosing it strictly. In a
larger finite disk let \(C\) be the outermost such circuit if one
exists. The probability of existence tends to one with the outer
radius. We can recognize \(C\) from the heights on it and in its exterior.

Indeed, two enclosing simple circuits have an exterior envelope which
is again an enclosing circuit on their union. Tracing the exterior
boundary and bypassing self-contacts on the side enclosing the common
disk gives this envelope. Thus any larger envelope than a candidate
is witnessed either by an exterior detour or by a disjoint circuit
surrounding it. Both witnesses are visible from the candidate and its
exterior. The outside exploration consequently imposes no additional
condition on the heights strictly inside \(C\).

\paragraph{Comparison with the shifted height.}
We seek a coupling of \(H\) with the law of \(H'=1-H(\cdot-e_1)\),
which has the same local height specification. The translation formula
will prescribe the coupling on the revealed exteriors only. Having
revealed \(H\) on and outside \(C\), we use the formula to give \(H'\)
on and outside \(C+e_1\). By exterior measurability the two remaining
conditional laws separately are the finite height laws inside the
respective circuits.

Let \(I\) be the intersection of their strict interiors on the incidence
lattice. We complete the two exteriors of \(I\) by sampling the still
unknown sites from the respective conditional marginals. Inside \(I\)
we are free to couple the two resulting conditional laws afresh.

Every site outside \(I\) at a nearest or diagonal step from \(I\) lies
on one of the two circuits, according to its color. For a white site
\(v\), a nearest step or white diagonal from the strict interior of
\(C\) cannot cross an embedded edge without ending at a vertex of
\(C\). If \(v\) were strictly inside, then \(v-e_1\) would be too,
since the only extra contact possible is the midpoint of a horizontal
edge having \(v\) as endpoint. This would put \(v\) in the intersection.
Hence a white boundary site belongs to \(C\).

For a black boundary site we apply the same argument to \(C+e_1\).
If the site were strictly inside this circuit, the step to the right
would stay strictly inside it, since contact with a horizontal midpoint
would again put the starting site on the circuit. Translating back
would put the site strictly inside the original circuit as well.
Thus the black site belongs to the translated circuit.

On the white boundary \(H\ge1\) and \(H'\le1\) by the right neighbor
on the shifted circuit. On the black boundary \(H'\le0\) and \(H\ge0\)
by the left neighbor. The finite height comparison therefore couples
the conditional laws with \(H\ge H'\) throughout \(I\), preserving
each marginal. If no circuit is found, we retain the original translated
coupling.

Taking a disk containing any given support with room for the shift and sending the outer radius
to infinity proves stochastic domination of the law of \(1+H(\cdot-e_1)\) by that of \(H\),
using sign symmetry. Iterating twice contradicts even translation invariance, since a
probability on the integers cannot dominate its translate by two. Indeed for any integer \(j\)
this would give \(\Pr(H(0)\ge j)\ge\Pr(H(0)\ge j-2)\). Iterating and then sending \(j\) to
infinity is impossible. This proves \(m=0\), completes Section~\ref{sec:V3} and establishes
critical uniqueness.

\subsection*{Completion of the proof}

The fair lift in Section~\ref{sec:III1} takes every arrow Gibbs law
to a face Gibbs law. When the arrow law is extreme, the compact fiber
argument of Section~\ref{sec:III4} also gives an extreme face lift.
Thus the classification of Section~\ref{sec:III} applies without any
restriction on the exterior beyond admissibility. Section~\ref{sec:IV}
gives the uniform buffered estimate below the transition and positive
boundary selection above it. The two comparisons in Section~\ref{sec:V}
exhaust the symmetric critical points, and the entropy argument in
Section~\ref{sec:III} transfers uniqueness to every anisotropic critical point.
Multiplication by the fixed legal patterns transports the conclusions to each of the four
choices of largest weight. Finally, in a uniqueness regime, failure of uniform convergence on a
fixed window would yield a subsequential box limit with a different marginal. Every such limit
satisfies the finite DLR equations by locality and closedness. This proves the asserted
convergence at equality and completes the proof of the theorem.\hfill\(\square\)

\section*{Finite checks}
\markboth{Finite checks and references}{}
\pdfbookmark[1]{Finite checks}{checks}
The accompanying program checks finite identities and gives numerical
examples. No infinite-volume step depends on a computation. We describe
what the checks measure since a finite row matrix element and a pinned
expectation need not agree at the same size.

\paragraph{Exact calculations.}
Integer and rational arithmetic test the four local gauges, the transform
on the four ports, the involution and polygon inequalities on a grid of
positive integer weights, and the dual sums with a marked internal edge
in a \(2\times2\) square. On the \(2\times4\) torus the two twists and
the face words produce \(2^9\) distinct legal configurations, each twice.
The program also checks the crossed and superimposed bond coefficients
at three rational points, Euler's formula on a square with a diagonal,
and the local height compatibility condition.

For \((a,b,c,d)=(1,2,c,1)\), \(c\in\{5,9/2,4\}\), the two computations
of the pinned contraction agree through side five. Direct face enumeration
is an additional check through side four. The outgoing marks at side two
are stubs. The interior tests start at side three. Horizontal and vertical
numerators agree for every tested square, including sides seven and nine.

For widths \(2,4,6\), let \(T\) be the staggered row, \(M_e\) the row
with one sign inserted, \(S\) the plain shift and \(\Pi\) a joint
projection onto fixed relative parity and reversal. The program forms
\[
 \operatorname{tr}(\Pi S^{-j}T^4),\qquad
 \operatorname{tr}(\Pi S^{-j}M_e^2T^2),\qquad j=0,1,
\]
with both orientations of \(e\). The marks are in consecutive rows.
The three weight choices, three widths, four seams, four projections
and two shifts give \(288\) records. The denominator is common to the
two orientations. The shift is an insertion. Only commutation with the
seam-adjusted regular shift is tested. A signed ratio need not be a
probability.

\paragraph{Numerical calculations.}
Floating-point tests cover the Jacobi identities, boundary unitarity,
crossing, Yang--Baxter, the logarithmic potential and its folded Green
function deficit, scalar reflections, the product, and the critical normal
variation. At widths two and four there are \(68\) tests of the
triangularization and the norm periods. Three further tests compare the
product on the decoupled-Ising line \(P=2\gamma\) (the free-fermion \(XY\) chain) with the
expression \((1-4/C_0^2)^{1/4}\) for \(J_0=1\).
For the two ordered examples below, real elliptic integrals recover the
parameters independently of the theta products used to reconstruct
the weights. Power iteration with a residual check in the two reversal
subspaces of even parity gives the displayed matrix element of a single
sign between the two normalized row vectors at the midpoint.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Weights & Pinned, side \(9\) & Row, width \(8\) & Limiting mean\\
\midrule
\((1,2,5,1)\)   & \(0.949972978\) & \(0.947461676\) & \(0.948138567\)\\
\((1,2,9/2,1)\) & \(0.906633783\) & \(0.894005046\) & \(0.894591032\)\\
\((1,2,4,1)\)   & \(0.801886217\) & \textemdash    & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
The last column uses the product in the ordered region and uniqueness
with reversal at equality. The positive finite value in the last row
illustrates why a finite pinned mean alone cannot establish selection.
These comparisons give no estimate of a convergence rate and do not
verify spectral separation, Schmidt limits, spatial mixing or the Gibbs
classification.

\subsection*{Formalization}
The Stage-1 archive \texttt{EightVertex-lean4-stage1.tar.gz} contains
a partial Lean~4 formalization with 134 named theorems in 18 modules.
Three explicit addition identities imply the local Yang--Baxter relations.
When both block determinants are nonzero, the library constructs the
inverse intertwiner and proves row commutation for all four seams in
both conventions. It also proves the two-to-one spin lifts on the plane
and on tori with twists, finite Gibbs resampling, marked-edge duality,
positivity for anchored networks in the principal region with positive
weights and plus stubs, and local critical bond and height identities,
including the plaquette FKG inequality. For \(0<q<x^2<1\) it proves
absolute summability of the logarithms and convergence of the
Baxter--Kelland product to a value in \((0,1)\).

The proofs of the nine numbered results and the introductory theorem
as a whole remain in the text. The formalization does not establish the
spectral gap, Schmidt limits, existence or classification of infinite-volume
DLR measures, the two periods, spatial mixing, or the identification of
the product with a Gibbs expectation. The field limits, the estimates at fixed field, the asymptotics of the
zeros and the exponential estimate for reference stubs are also analytic results only.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\pdfbookmark[1]{References}{refs}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{.3em}
\bibitem{ADG}
Y.~Aoun, M.~Dober and A.~Glazman.
Phase diagram of the Ashkin--Teller model.
\emph{Commun. Math. Phys.} \textbf{405} (2024), no.~2, article~37.
\doi{10.1007/s00220-023-04925-0}.

\bibitem{BMNS}
S.~Bachmann, S.~Michalakis, B.~Nachtergaele and R.~Sims.
Automorphic equivalence within gapped phases of quantum lattice systems.
\emph{Commun. Math. Phys.} \textbf{309} (2012), no.~3, 835--871.
\doi{10.1007/s00220-011-1380-0}.

\bibitem{Bai}
X.~Bai.
Baxter--Kelland polarization: spectral-parameter independence and a
low-temperature product theorem.
\href{https://github.com/wwwbxy123/physics-commons-solutions/tree/e9117226fb39615d1e397a47bf22fa7951d7502d/pc-90701}{Manuscript with pressure and field supplements}
(2026).
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/6354}{Physics Commons, contribution 6354}.

\bibitem{BaiP}
X.~Bai. The principal-regime pressure of the zero-field eight-vertex model.
\href{https://github.com/wwwbxy123/physics-commons-solutions/tree/e9117226fb39615d1e397a47bf22fa7951d7502d/pc-90717}{Manuscript} (2026).

\bibitem{BB73}
M.~N. Barber and R.~J. Baxter.
On the spontaneous order of the eight-vertex model.
\emph{J. Phys. C: Solid State Phys.} \textbf{6} (1973), no.~20, 2913--2921.
\doi{10.1088/0022-3719/6/20/004}.

\bibitem{BBCKK}
M.~Biskup, C.~Borgs, J.~T. Chayes, L.~J. Kleinwaks and R.~Koteck\'y.
Partition function zeros at first-order phase transitions: a general analysis.
\emph{Commun. Math. Phys.} \textbf{251} (2004), no.~1, 79--131.
\doi{10.1007/s00220-004-1169-5}.

\bibitem{BK90}
C.~Borgs and R.~Koteck\'y.
A rigorous theory of finite-size scaling at first-order phase transitions.
\emph{J. Stat. Phys.} \textbf{61} (1990), nos.~1--2, 79--119.
\doi{10.1007/BF01013955}.

\bibitem{B71}
R.~J. Baxter. Eight-vertex model in lattice statistics.
\emph{Phys. Rev. Lett.} \textbf{26} (1971), no.~14, 832--833.
\doi{10.1103/PhysRevLett.26.832}.

\bibitem{B72}
R.~J. Baxter. Partition function of the eight-vertex lattice model.
\emph{Ann. Phys.} \textbf{70} (1972), no.~1, 193--228.
\doi{10.1016/0003-4916(72)90335-1}.

\bibitem{B73}
R.~J. Baxter.
Asymptotically degenerate maximum eigenvalues of the eight-vertex
model transfer matrix and interfacial tension.
\emph{J. Stat. Phys.} \textbf{8} (1973), no.~1, 25--55.
\doi{10.1007/BF01008441}.

\bibitem{Beig}
R.~J. Baxter.
Eight-vertex model in lattice statistics and one-dimensional anisotropic
Heisenberg chain. I. Some fundamental eigenvectors.
\emph{Ann. Phys.} \textbf{76} (1973), no.~1, 1--24.
\doi{10.1016/0003-4916(73)90439-9}.

\bibitem{B82}
R.~J. Baxter.
\emph{Exactly Solved Models in Statistical Mechanics}.
Academic Press, London, 1982.

\bibitem{BK74}
R.~J. Baxter and S.~B. Kelland.
Spontaneous polarization of the eight-vertex model.
\emph{J. Phys. C: Solid State Phys.} \textbf{7} (1974), no.~22, L403--L406.
\doi{10.1088/0022-3719/7/22/003}.

\bibitem{CK}
H.-B. Chen and F.~Kong.
The Ashkin--Teller polarization field at the parafermionic point.
Preprint (2026). \arxiv{2612.21598}.

\bibitem{FR}
J.~Fr\"ohlich and P.-F. Rodriguez.
Some applications of the Lee--Yang theorem.
\emph{J. Math. Phys.} \textbf{53} (2012), no.~9, 095218.
\doi{10.1063/1.4749391}.

\bibitem{GL}
A.~Glazman and P.~Lammers.
Delocalisation and continuity in 2D: loop \(O(2)\), six-vertex, and
random-cluster models.
\emph{Commun. Math. Phys.} \textbf{406} (2025), no.~5, article~108.
\doi{10.1007/s00220-025-05259-9}.

\bibitem{GP}
A.~Glazman and R.~Peled.
On the transition between the disordered and antiferroelectric phases
of the 6-vertex model.
\emph{Electron. J. Probab.} \textbf{28} (2023), 1--53.
\doi{10.1214/23-EJP980}.

\bibitem{HW}
M.~B. Hastings and X.-G. Wen.
Quasiadiabatic continuation of quantum states: the stability of topological
ground-state degeneracy and emergent gauge invariance.
\emph{Phys. Rev. B} \textbf{72} (2005), no.~4, 045141.
\doi{10.1103/PhysRevB.72.045141}.

\bibitem{JMN}
M.~Jimbo, T.~Miwa and A.~Nakayashiki.
Difference equations for the correlation functions of the eight-vertex model.
\emph{J. Phys. A: Math. Gen.} \textbf{26} (1993), no.~9, 2199--2209.
\doi{10.1088/0305-4470/26/9/015}.

\bibitem{Lis}
M.~Lis.
Spins, percolation and height functions.
\emph{Electron. J. Probab.} \textbf{27} (2022), no.~35, 1--21.
\doi{10.1214/22-EJP761}.

\bibitem{LP}
M.~Lashkevich and Y.~Pugai.
Free field construction for correlation functions of the eight-vertex model.
\emph{Nucl. Phys. B} \textbf{516} (1998), no.~3, 623--651.
\doi{10.1016/S0550-3213(98)00086-8}.

\bibitem{Ma}
Y.~Ma.
The Baxter--Kelland conjecture: the spontaneous staggered polarization
of the eight-vertex model.
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/5696}{Physics Commons, problem 90701} (2026).

\bibitem{Pei}
Y.~R. Pei.
The polarization exponent on the critical Ashkin--Teller line.
Preprint (2026). \doi{10.5281/zenodo.25636410}.

\bibitem{PW}
Q.~Peng and P.~Wu.
Gibbs measures for the hard-hexagon model at all activities.
\href{https://github.com/zxcipo753/exact-critical-fugacity-phase-transition-hard-hexagon-model}{Manuscript and companion calculations} (2026).

\bibitem{Quano}
Y.-H. Quano. Spontaneous polarization of the \(\mathbb Z_n\)-Baxter model.
\emph{Mod. Phys. Lett. A} \textbf{8} (1993), no.~35, 3363--3375.
\doi{10.1142/S0217732393003792}.

\bibitem{SA}
F.~T. Sant'Ana.
\(XY\)-anisotropy dependence of the spontaneous staggered magnetization of
the gapped \(XYZ\) spin-\(1/2\) chain.
Preprint (2026). \arxiv{2610.12798}.

\bibitem{Weg}
F.~J. Wegner. Duality relation between the Ashkin--Teller and the eight-vertex model.
\emph{J. Phys. C: Solid State Phys.} \textbf{5} (1972), no.~11, L131--L132.
\doi{10.1088/0022-3719/5/11/004}.
\end{thebibliography}
\end{document}